\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[left=25mm,right=25mm,top=27mm,bottom=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,booktabs,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns}
\usepackage{xcolor}
\definecolor{ink}{HTML}{15445A}
\definecolor{accent}{HTML}{9B421F}
\definecolor{sea}{HTML}{00736C}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Sharp bounds for critical periods of classical Lienard centers},pdfauthor={Haibo Lu}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\Li}{Li\'enard}
\newcommand{\dd}{\,d}

\newcommand{\D}{\mathcal D}

\newcommand{\Sf}{\mathfrak S}
\newcommand{\Qf}{\mathcal Q}
\newcommand{\wgt}{\omega}
\newcommand{\en}{\mathcal R}

\newcommand{\E}{\mathcal E}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\ }
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\title[Critical periods of classical Li\'enard centers]{Sharp bounds for critical periods of classical Li\'enard centers}
\author{Haibo Lu}
\address{Shanghai Institute of Technology, Shanghai, China}
\date{December 23, 2026}
\begin{document}
\begin{abstract}
How many critical periods can a classical \Li\ center have?
We count zeros of the period derivative with multiplicity on the maximal
period annulus of $\dot x=y-G(x)$, $\dot y=-\eps x$, where $\eps>0$
and $G$ is even. For a quartic $G=a_2x^2+a_4x^4$ we prove there
are two simple zeros if $a_2a_4<0$ and none otherwise. For sextics
we prove the sharp bound four and classify the counts by two
analytic curves of double zeros in the normalized parameter plane.
Both results hold for every $\eps>0$ and rely on interval certificates.
For each fixed polynomial $G$ of degree $2N$ we prove analytically
that, for all sufficiently small positive $\eps$, the count is at most
twice the number of local extrema of $G$ on $(0,\infty)$, even when
critical values coincide. The bound $2N-2$ is sharp.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
We seek a sharp bound in terms of the degree for the number of
critical periods of the reversible system
\begin{equation}\label{eq:sys}
 \dot x=y-G(x),\qquad \dot y=-\eps x,\qquad
 G(x)=F(x^2/2),\qquad \eps>0 ,
\end{equation}
where $F$ is a real polynomial of degree $N\ge1$ with $F(0)=0$.
Write $P=F'$. We denote the amplitude parameter and the number of
critical periods counted with multiplicity by
\[
 L=\tfrac12\max x^2,\qquad
 \nu(F,\eps)=\sum_{\substack{0<L<\infty\\T'(L)=0}}
                      \operatorname{ord}_{L}T'.
\]
Here $T$ denotes the least period measured in the time of \eqref{eq:sys}.
In Section~\ref{sec:clock} we prove that $L$ is an analytic transverse
coordinate. We count distinct critical orbits separately even if their
periods agree, and exclude the center and the outer boundary.
The substitution
$Y=y/\sqrt\eps$, $\tau=\sqrt\eps\,t_{\rm phys}$ replaces $F$ by
$F/\sqrt\eps$ and sets the restoring coefficient to one. Reflection
in $y$ followed by time reversal replaces $F$ by $-F$.
Neither operation changes $\nu$. Thus varying $\eps>0$ at fixed $F$
amounts to varying the positive multiplier of $F$ at $\eps=1$.

For each odd damping degree $n=\deg G'=2N-1$, De Maesschalck
and Dumortier~\cite[abstract, p.~380]{DD} give slow--fast examples
with $n-1$ critical periods. Equivalently, for some even polynomial
of degree $2N$ at $\eps=1$ the period function has at least $2N-2$
critical points \cite[p.~7, (2.7)]{Li}. The conjectured upper bound
is the same number \cite[Conjecture~2]{Li}. With our multiplicity
convention, a bound for $\nu$ must account for degenerate critical
points at positive amplitudes as the coefficients vary. For quartics
the signs of the two coefficients suffice to determine the count.

\begin{theorem}[Quartic classification]\label{thm:quartic}
Let $G(x)=a_2x^2+a_4x^4$ with $a_4\ne0$. For every $\eps>0$ the
following alternatives hold.
\begin{enumerate}
\item If $a_2a_4\ge0$, then $T'(L)>0$ for every $L>0$.
\item If $a_2a_4<0$, there are exactly two critical periods. Both
are simple. The maximum precedes the minimum, and the orbit with
$\max x^2=-2a_2/(3a_4)$ lies strictly between them.
\end{enumerate}
\end{theorem}

For sextics the number and relative positions of the positive roots
of $P$ already determine the count in several regions.
\begin{theorem}[Sextic bound]\label{thm:sextic}
Let $G(x)=a_2x^2+a_4x^4+a_6x^6$ with $a_6\ne0$. For every $\eps>0$
one has $\nu(F,\eps)\le4$. Each critical period is simple or double.
\begin{enumerate}
\item If $P$ has fewer than two distinct positive roots, the upper
bound is two. If its only positive root is simple, there are exactly
two simple critical periods.
\item If the two positive roots $d_-<d_+$ satisfy
$d_-\le d_+/10$, there are four simple critical periods.
\end{enumerate}
In particular four is sharp. Theorem~\ref{thm:phase} gives the
classification by two curves of double critical periods in the
plane of strength and shape defined in \eqref{eq:oldshape}.
\end{theorem}

In the proofs of Theorems~\ref{thm:quartic} and~\ref{thm:sextic}
we verify finitely many inequalities by interval arithmetic. For
general degree we give an analytic proof in the small-parameter
regime. We call a local maximum $d$ of $F$ with $d>0$ a
\emph{strict record} if $F(d)>F(u)$ for all $0\le u<d$. It is a
\emph{tie} if $F(d)$ is the maximum on $[0,d]$ and was attained
earlier. For minima we reverse the inequalities. Both comparisons
include $u=0$.

\begin{theorem}[Fixed profiles and compact families]\label{thm:small}
For a fixed $F$ let $m$ be the number of distinct positive roots of
$P$ of odd multiplicity. There exists $\eps_0(F)>0$ such that for
$0<\eps<\eps_0(F)$
\[
                  \nu(F,\eps)\le2m\le 2N-2
\]
and all critical periods are simple or double. The first conclusion,
including the multiplicity restriction, is uniform on any compact
set in coefficient space with constant degree, constant order of
$P$ at zero and constant ordered list of multiplicities of the
distinct positive roots of $P$.

If a fixed profile has no ties, then for all sufficiently small
$\eps>0$ it has exactly $2k$ simple critical periods, where $k$ is the
number of strict records. For every $N$ there are fixed profiles for
which $k=N-1$.
\end{theorem}

Where $P$ is nonzero, its order is zero.
Passage near a root of even multiplicity can be very slow, although
such a root contributes nothing to $m$. Within the stated families,
the critical \emph{values} may change order. The threshold may depend
on the family, so the theorem gives no common threshold on a sphere
of coefficients across root collisions. By the time change above,
a threshold valid for unrestricted coefficients would settle the
problem for every strength in the corresponding degrees.

\subsection{Related results}
The reduction in \cite[Theorem~5]{DD}, as stated in
\cite[p.~3]{HR}, concerns a degree-dependent finite bound. It
requires a common small-parameter range on the sphere of lower
coefficients of a monic polynomial. On compact subsets where
$G'(x)/x>0$ and the quadratic coefficient has a fixed positive
lower bound, Huzak and Rojas~\cite[Theorem~1.2]{HR} prove monotonicity
for small $\eps$. In their discussion following that theorem they
recall the conjectured bound two for $G=x^4-x^2$.
Theorem~\ref{thm:quartic} covers this polynomial for every $\eps>0$.
Theorem~\ref{thm:small} allows $P$ to change sign and distinct
extrema to have equal heights.

Shao and A~\cite{SA} and Wang, Li and Wu~\cite{WLW} study local
bifurcations of critical periods near a center. Our count must also
exclude additional pairs away from the center. De Maesschalck and
Torregrosa~\cite[Theorem~2]{DT} construct critical periods in a
different slow--fast family. A position-dependent change of speed
can change the critical periods. In the coordinate $u=x^2/2$ we
therefore retain the physical time weight $u^{-1/2}$ throughout
each passage.

Two ideas from other counting problems enter the comparisons.
The common projective coordinate used for isolated limit cycles
in \cite[Section~4]{OQ} suggests comparing transitions at a fixed
section. Here $du/dy=(F(u)-y)/\eps$ is cubic in $u$ for a sextic.
The Schwarzian derivative of the map from the turn to the ordinate
at a fixed section then contains an integral of the third derivative
of the cubic, as in \eqref{eq:schwform}. Like
Zhu~\cite[Lemma~4, (4.1), Proposition~7]{Zhu}, we count zeros of
$T'$ by crossing direction. In \eqref{eq:out4} we eliminate a term
using $T'=0$ before bounding the slope.

\subsection{How the count is obtained}
On each of the two arcs in $x>0$ we differentiate $|y-F(u)|=|\dot x|$
with respect to $L$ at fixed $u$. Both variations are positive.
In \eqref{eq:D} we express the period derivative in terms of a linear
functional of each variation. In the integral we subtract the value
of the variation at the axis. At a critical orbit exactly one contribution
is positive. By Lemma~\ref{lem:gap} it comes from the arc with the
larger variation at the axis. On that arc we use the velocity at a
fixed section as a coordinate to compare derivatives.

In the sextic case with two positive roots we translate and rescale
the roots to $0,H$ with slopes $-1,1$. The axis is then at $-b$.
As $b$ increases, a trajectory from a fixed turn stays the same up to
its former endpoint, but both the length and the weight of the time
integral change. For intermediate $H$ we prove that $D_b,D_{rr}$ have
the same strict sign whenever $D=D_r=0$, where $r$ is the turn and
$D$ is a positive multiple of the period derivative. Two zeros
disappear at each such fold as the axis moves to the left. We can
thus treat a noncompact parameter range by combining comparisons on
short intervals with sign estimates valid over arbitrarily long ones.

\noindent\textbf{Organization.}
In Section~\ref{sec:clock} we derive the time identities in the
amplitude coordinate. We use them in Sections~\ref{sec:small}
and~\ref{sec:quartic} to prove the small-parameter and quartic
results. In Section~\ref{sec:red} we reduce the sextic count
to Theorem~\ref{thm:fold}. Sections~\ref{sec:entrance}--\ref{sec:outer}
prove the comparisons and Section~\ref{sec:cert} specifies their
finite tests. Section~\ref{sec:phase} gives the resulting classification.
Section~\ref{sec:scope} illustrates the dependence on the fixed
polynomial. Appendices~\ref{app:support} and~\ref{app:legacy} supply
the endpoint and boundary estimates. Appendix~\ref{app:loweraxis}
proves the additional transversality used in the classification.

\noindent\textbf{Conventions and notation.}
Subscripts denote partial derivatives. In a spatial integral we often
write just the spatial argument, suppressing the parameter of the
orbit. A prime on the period denotes differentiation in the increasing
amplitude coordinate currently in use. We write $g\asymp h$ for
two positive quantities whose ratio and reciprocal ratio are bounded.
All terminating decimals used in inequalities denote exact rationals.

\section{The two branches of the physical time integral}\label{sec:geom}
To compare the two contributions to the period derivative we use a
common coordinate on the arcs in $x>0$. Let $u=x^2/2$ and $L=\max u$
on the orbit. We allow arbitrary $\eps>0$ and differentiate with
respect to $L$ at fixed $u$ unless stated otherwise.

\subsection{The transverse coordinate and the clock}\label{sec:clock}
In $x>0$ the coordinate $y$ decreases and
$du/dy=(F(u)-y)/\eps$. At a stationary point of $u$ the second
derivative is $-1/\eps$. Starting at $(u,y)=(L,F(L))$, we write
$y=F(u)+\sigma j_\sigma$ on the two arcs, with $\sigma=+1,-1$.
At spatial distance $t=L-u$ from the turn we have
\begin{equation}\label{eq:branches}
 (j_\sigma)_t=\eps/j_\sigma+\sigma P(L-t),\quad
 (Z_\sigma)_t=-\eps Z_\sigma/j_\sigma^2,\quad
 Z_\sigma=\left.\partial_L j_\sigma\right|_u.
\end{equation}
Analytic inversion at the nondegenerate maximum gives
$j_\sigma=\sqrt{2\eps t}+O(t)$ and
$Z_\sigma\sim\sqrt{\eps/(2t)}$. In particular the variations are
positive. By comparison with constant upper and lower forcings,
the velocities remain positive and finite on every finite segment
after the turn. If the forcing has absolute value at most $M$, then
\[
 j_\sigma\le\sqrt{2\eps t}+Mt,\qquad
 Z_\sigma\le M+\sqrt{\eps/(2t)}.
\]
For the latter inequality compare the logarithmic derivatives in
\eqref{eq:branches}. With constant forcing $M$ the variation is the
velocity derivative $j_t$ and $j\ge\sqrt{2\eps t}$.
For constant forcing $-M$, $j_t>0$ satisfies
$j_{tt}=-(j_t+M)^2j_t/\eps\le-j_t^3/\eps$.
Consequently for forcing bounded below by $-M$ we have
$\eps/j\le M+\sqrt{\eps/(2t)}$.

Each arc reaches $u=0$ transversely in the original plane.
Reversibility under $(x,y,t_{\rm phys})\mapsto(-x,y,-t_{\rm phys})$
completes the orbit. Conversely, the right half of an orbit surrounding
the origin has exactly one such maximum. The upper axis intercept has
derivative $Z_+(0,L)>0$ in the $u$ coordinate. This proves that
$0<L<\infty$ parametrizes the maximal open period annulus and that
multiplicities agree with those in the usual intercept coordinate.
Analyticity of the period follows from analytic flow between transverse
sections. No assertion that both intercepts are unbounded is needed.

Write $a=j_+$, $f=j_-$ and $X=Z_+$, $Y=Z_-$. Use the notation
$K(u)=u^{-1/2}$, $w(u)=-K'(u)=1/(2u^{3/2})$ and
\[
 \D_L[Z]=K(L)Z(0)-\int_0^L w(u)(Z(u)-Z(0))\dd u
\]
in spatial coordinates $u$. The physical time and its derivative satisfy
\begin{equation}\label{eq:D}
 T=\sqrt2\int_0^L K(u)(1/a+1/f)\dd u,\qquad
 D=\frac{\eps T'}{\sqrt2}
       =\underbrace{\D_L[X]}_{D_+}+\underbrace{\D_L[Y]}_{D_-}.
\end{equation}
The first identity follows from $\dot x=\sigma j_\sigma$ and reflection.
For the second we use $\eps(1/a+1/f)=-(a+f)_u$.
On either branch we subtract the axis value and integrate by parts to obtain
\[
 \int_0^L K(-j_u)\dd u
 =K(L)j(0)+\int_0^L w(u)(j(0)-j(u))\dd u .
\]
When we differentiate at fixed $u$, the two upper endpoint terms cancel.
Near zero the difference of variations is $O(u)$, and at the turn
the singularity is of integrable square-root type. Both estimates are
uniform on compact $L$ intervals, so truncation justifies differentiation.
On a single arc let $J_\sigma=\int_0^L K(u)/j_\sigma(u)\dd u$.
Since $-(j_\sigma)_u=\eps/j_\sigma+\sigma P$, we obtain
\[
 \eps J_\sigma'=D_\sigma-\sigma K(L)P(L).
\]
The two corrections cancel on summing over the arcs.

\subsection{A sign test}
It suffices to take $\eps=1$ here, since a positive constant change of
time preserves the sign. Let $q=(a+f)/2$, $R=X/(X+Y)$,
$h=P+2uP'$, and put
\[
 J(u)=\int_u^L q_L(s)s^{-3/2}\dd s,\qquad
 V(u)=\int_u^L h(s)(1/X(s)+1/Y(s))\dd s.
\]
Then
\begin{equation}\label{eq:scale}
 \begin{gathered}
 \frac{q(0)}{q_L(0)}T'(L)=\sqrt2\int_0^L J(-R_u)V\dd u,\\
 -R_u=\frac{XY(a^2-f^2)}{(X+Y)^2 a^2 f^2},\quad
 a^2-f^2=4\int_u^L qP .
 \end{gathered}
\end{equation}
To prove these identities we vary $P$ through $\xi P(\xi^2 u)$ and
use a dot for differentiation at one. Variation of constants gives
$\dot a/X=\int_u^L h/X$ and $\dot f/Y=-\int_u^L h/Y$.
Thus $M=\dot q/q_L$ satisfies $M_u=R_uV$. The scaled velocity is
$\xi^{-1}j(\xi^2u,\xi^2L)$, so
$\dot T=2LT'$ and $\dot q(0)=2Lq_L(0)-q(0)$.
We apply the functional in \eqref{eq:D} to
$\dot q-M(0)q_L$, which vanishes at $u=0$.
Reversing the order of integration and using $2L-M(0)=q(0)/q_L(0)$,
we obtain the first identity. The remaining identities follow by direct
differentiation. The change of order is legitimate since $J=O(u^{-1/2})$
near zero and near the turn $J=O(\sqrt{L-u})$,
$R_u=O((L-u)^{-1/2})$, $V=O((L-u)^{3/2})$.

In particular $T'>0$ when $P,h$ have the same weak sign throughout
the orbit and $P$ is a nonzero polynomial. This holds uniformly
near $L=0$ under the compactness conditions of Theorem~\ref{thm:small}.

\subsection{Separation of the contributions at a critical orbit}
To choose the branch for the comparison at a critical orbit, we need
only compare the variations at the axis. We use $t$ as the coordinate
and the subscript $e$ for values at $t=L$.

\begin{lemma}\label{lem:gap}
For $\eps=1$ and a nonzero analytic $P$,
\[
 \frac{D_+}{X_e}+\frac{D_-}{Y_e}<0 .
\]
If $D=0$, exactly one contribution is positive, and it is the one
with the larger terminal variation.
\end{lemma}

\begin{proof}
Put $k=(a-f)^2/(4af)$, $M=t^{-1}\int_0^t k(s)\dd s$,
$g_\sigma=\sqrt{t/L}\,Z_\sigma(t)/Z_{\sigma,e}$ and
\[
 d\mu=\frac{dt}{\sqrt{t(L-t)}},\qquad
 d\nu=\sqrt{L/t}\,w(L-t)\dd t,\qquad B(x)=x-1-\log x.
\]
Let $\E=-\sqrt L(D_+/X_e+D_-/Y_e)$. Subtracting the unforced
variation ratios $\sqrt{L/t}$, we obtain
$\E=\sqrt L\int(g_++g_--2)\dd\nu$.
By \eqref{eq:branches},
\[
 ((a+f)^2/8)'=1+k,\qquad (a+f)^2/8=t(1+M),
\]
\[
 1/a^2+1/f^2=\frac{(1+k)(1+2k)}{t(1+M)} .
\]
Since $\log(g_+g_-)=\int_t^L (1/a^2+1/f^2-1/s)\dd s$,
integration gives
\[
 \sqrt L\int\log(g_+g_-)\dd\nu=\int(3k+2k^2-M)/(1+M)\dd\mu .
\]
Here $\int_0^s d\nu=L^{-1/2}\sqrt{s/(L-s)}$.
Reversing the order of integration once more gives
$\int M\dd\mu=2\int(1-t/L)k\dd\mu$. Substitution yields
\begin{align*}
 \E={}&\sqrt L\int \big(B(g_+)+B(g_-)\big)\dd\nu\\
 &+\int\left[\left(\frac34+\frac{9t}{4L}\right)k+
        \frac{M}{8(1+M)}+\frac{2(k-3M/4)^2}{1+M}\right]\dd\mu .
\end{align*}
The integrals converge since $k=O(t)$ at zero and $B(g_\sigma)$
vanishes to at least second order at the axis. Equality would imply
$a=f$ identically and hence $P=0$ on the segment. At a zero of the
sum we substitute $D_-=-D_+$ to obtain the last assertion.
\end{proof}

\subsection{An entrance function}
We split the integral at a fixed section $0<c<L$. On either branch
we follow the trajectory through $0\le u\le c$ with entry velocity
$j(c)=y>0$ and fixed forcing. With the integration variable understood, let
\begin{equation}\label{eq:entr}
 \begin{aligned}
  R(u)&=j_y(u)=\exp\left(-\int_u^c \eps/j^2\right),\\
  \mathcal L(y)&=K(c)R(0)-\int_0^c w(u)(R(u)-R(0))\dd u\\
    &=K(c)-\int_0^c K(u)\eps R(u)/j(u)^2\dd u .
 \end{aligned}
\end{equation}
Since $Z(u)=Z(c)R(u)$, one has the exact splitting
\begin{equation}\label{eq:shortD}
 \D_L[Z]=Z(c)\mathcal L(j(c))-\int_c^L w(u)Z(u)\dd u .
\end{equation}
In this way we retain the contribution from the part of the trajectory
that may pass other extrema of equal height. We need the following
properties of the entrance function as the entry velocity varies.

\begin{lemma}\label{lem:convex}
Where $\mathcal L>0$, one has $\mathcal L'>0$ and
$(\mathcal L^{-1/2})''>0$. The positivity set is an upper interval.
If $c$ is fixed, the forcing bounded and $y,\mathcal L,K(c)-\mathcal L$
bounded below by positive constants, then as $\eps\downarrow0$ one has
$\mathcal L'\ge C/\sqrt\eps$ for some $C>0$ independent of the data
subject to these bounds.
\end{lemma}

\begin{proof}
Write $\mu=2\eps R/j^3$ and $g=(\log R)_y=\int_u^c\mu$.
Differentiating the subtracted form of \eqref{eq:entr} gives
\[
 \mathcal L'=g(0)\mathcal L+H_1,\qquad
 H_1=\int_0^c w(u)R(u)\int_0^u\mu(v)\dd v\dd u>0.
\]
Thus $\mathcal L/R(0)$ increases. Moreover
$\mu_y=\mu(g-3R/j)$, so $H_1'\le2g(0)H_1$ and
$g_y(0)=g(0)^2/2-3\int_0^c\mu R/j<g(0)^2/2$.
For $l=\mathcal L'/\mathcal L$ this implies
$l'\le g(0)^2/2+(2g(0)-l)(l-g(0))=l^2/2-3(l-g(0))^2/2<l^2/2$ on the positivity set.
This is the desired convexity.

For the quantitative estimate, first note that $R(0)\ge\mathcal L/K(c)>0$.
On a fixed short interval $[c-\delta,c]$, the velocity $j$ stays
away from zero by the entry bound. By \eqref{eq:entr},
$\eps\int_0^{c-\delta} K/j^2$ has a positive lower bound. Now
\[
 H_1\ge2\eps R(0)^2\int_0^c (K(v)-K(c))j(v)^{-3}\dd v .
\]
On $[0,c-\delta]$ use $K-K(c)\ge C_1K$ and H\"older's inequality
for the finite measure $K\dd v$ to conclude.
\end{proof}

For later use, if $y$ is at least a fixed multiple of $\eps$ and the
forcing is bounded, $\mathcal L$ and its first two derivatives grow
at most polynomially in $1/\eps$. Indeed a constant lower barrier
gives $j\ge\min(y,\eps/(1+\sup|P|))$, and one can differentiate the
last integral in \eqref{eq:entr} twice with $R\le1$.

\section{Several turning points at a fixed polynomial profile}\label{sec:small}
To prove Theorem~\ref{thm:small} we count downward crossings and
tangencies of the period derivative. A section just to the left of the turn
separates the local passage from earlier extrema. Both entrance
functions enter the decomposition. We show that the upper entrance
term and its first two derivatives are exponentially small. We can
then compare $\mathcal L_-$ with the local contribution without
dividing by differences of critical values.

\subsection{A local comparison}\label{sec:local}
Consider a convergent sequence of coefficient vectors in the compact
set of Theorem~\ref{thm:small}, with $\eps\downarrow0$ and $L$ tending
to a finite positive limit. Our local estimates refer to such sequences.
If the limit is a root, let $d$ denote the corresponding moving root
and $k$ its multiplicity. At a regular point take $d=\lim L$, $k=0$.
After an overall change of sign if necessary, we can write on a fixed
neighborhood
\begin{equation}\label{eq:localP}
 P(u)=(-1)^{k+1}(u-d)^k p(u),\qquad
              0<p_*\le p(u)\le p^* .
\end{equation}
Here $p$ has uniformly bounded derivatives of each prescribed order.
By compactness and the fixed degree and order at zero, the positive
roots stay bounded and bounded away from zero. Along a convergent
subsequence of the ordered roots, each limit point has multiplicity at
least the sum of the multiplicities of the roots converging to it.
Since the total positive multiplicity is constant, there is no extra
root. The number of distinct roots is also constant, so no roots
merge. Polynomial division now gives \eqref{eq:localP}.
Fix $c$ slightly to the left of the limiting point with $d-c$
bounded away from zero and $[c,L]$ in this neighborhood.
The entrance coordinate is $y=f(c,L)$, with $y_L=Y(c,L)>0$.
Set
\begin{equation}\label{eq:ratio}
 C_0=K(c)-K(d),\quad
 R_*=\frac{\int_c^L w(X+Y)\dd u-X(c)\mathcal L_+(a(c))}{Y(c)}.
\end{equation}
By \eqref{eq:shortD},
$D=Y(c)(\mathcal L_-(y)-R_*)$.
We hold $c,d,P,\eps$ fixed when differentiating this identity.
The next lemma gives the estimates needed to compare the two terms.

\begin{lemma}\label{lem:loc}
We have $y\asymp1$. At a root set $\delta=\eps^{1/(2k+1)}$
and $h=\max(\delta,|L-d|)$. Pass to a subsequence on which
$|L-d|/\delta$ has a limit in $[0,\infty]$ and, if it tends to
infinity, $L-d$ has constant sign. Then the alternatives are as follows.
\begin{enumerate}
\item At a regular point, $Y(c)\asymp1$,
$R_*=C_0+o(1)$ and $(R_*)_L=O(1)$.
\item At a root, if $|L-d|/\delta$ stays bounded, or if it tends to
infinity with $P(L)<0$, then
\[
 Y(c)\asymp h^k,\qquad R_*=C_0+O(h),\qquad (R_*)_L=O(1).
\]
\item If $|L-d|/\delta\to\infty$ with $P(L)>0$, then $k$ is odd
and $L-d=h>0$. Eventually $R_*>0$ and
\begin{equation}\label{eq:concave}
                  \frac{d^2}{dy^2}(R_*^{-1/2})<0 .
\end{equation}
\end{enumerate}
\end{lemma}

At a zero in cases (1) and (2), Lemma~\ref{lem:convex} applies since
$C_0$ and $K(c)-C_0$ are bounded below by positive constants.
Thus
\[
 D_L/Y(c)=\mathcal L_-'(y)Y(c)-(R_*)_L>0
\]
eventually, using $h^k/\sqrt\eps\ge\delta^{-1/2}$ at a root.
In the third case, on the interval where $\mathcal L_->0$,
the expression
\begin{equation}\label{eq:concavecomparison}
               R_*^{-1/2}-\mathcal L_-^{-1/2}
\end{equation}
has the sign and zero multiplicities of $D$.
Suppose two sequences of zeros with $D_L\le0$ approach the same
ordered root. On a common subsequence we use the same section for
both. By the slope estimate both must satisfy (3). If their amplitudes
are $L_1<L_2$, every intermediate amplitude satisfies
\[
 (L-d)/\delta\ge (L_1-d)/\delta\longrightarrow+\infty,\qquad L\le L_2 .
\]
It approaches the same limiting root. Thus $R_*>0$ and
\eqref{eq:concave} hold eventually on the whole interval, since a
sequence of exceptions would itself satisfy (3). Also $\mathcal L_-$
stays positive by Lemma~\ref{lem:convex}. Hence \eqref{eq:concavecomparison}
has negative second derivative in the increasing coordinate $y$.
It cannot have two zeros with nonpositive slope. The strict second derivative
bound also rules out multiplicity above two without assuming
transversality in the coefficients.

\subsection{Uniform estimates near the turn}
We first derive estimates near the turn and use them to prove
Lemma~\ref{lem:loc} at regular points. For $k\ge1$ we hold $h$ at
its current value when differentiating and set
\begin{equation}\label{eq:blow}
 \begin{gathered}
 L=d+h\lambda,\qquad u=d+hs,\qquad t=\lambda-s,\\
 \eta=\eps/h^{2k+1},\qquad j=h^{k+1}l,\qquad Z=h^k Z_0 .
 \end{gathered}
\end{equation}
Put $Q(s)=\sigma h^{-k}P(d+hs)$. Then $\partial_L=h^{-1}\partial_\lambda$ and
\begin{equation}\label{eq:lscaled}
 l_t=\eta/l+Q(\lambda-t),\quad
 (Z_0)_t=-\eta Z_0/l^2,\quad Z_0=l_t+l_\lambda.
\end{equation}
Here the last subscript on $l$ in $l_t+l_\lambda$ holds $t$ fixed.
The sum is the derivative at fixed $s$. Initially $l=0$ and
$Z_0\sim\sqrt{\eta/(2t)}$. On bounded $s$ intervals the scaled
polynomials and their derivatives are uniformly bounded.

\step{The initial layer}
Put $t=\eta v$, $l=\eta l_1$. On $0<v\le1$,
\begin{equation}\label{eq:initial}
 l_1\asymp\sqrt v,\quad Z_0\asymp v^{-1/2},\quad
 |\partial_\lambda^i l_1|\le C v,\qquad
 |\partial_\lambda^i Z_0|\le C v^{-1/2}\quad(i=1,2).
\end{equation}
Indeed $(l_1)_v=1/l_1+Q(\lambda-\eta v)$.
Near zero we solve $dv/dl_1=l_1/(1+l_1Q)$ and invert analytically
in the square root of the independent variable. The leading term
$\sqrt{2v}$ is independent of $\lambda$. On the rest of $[0,1]$ we
use continuous dependence on a compact set with a positive lower
barrier. The estimates are uniform for $0<\eta\le1$. If $\eta$ stays
away from zero, the argument works on any bounded time interval.

\step{Bounds after the initial layer}
For $\eta\le t\le T$ with $T$ fixed, constant comparison gives
$c_1\eta\le l\le C$, $Z_0\le C$. The equation for $l_\lambda$
has nonpositive linear coefficient $-\eta/l^2$ and bounded source
$Q'$. Hence $l_\lambda=O(1)$. The additional source for
$l_{\lambda\lambda}$ is $2\eta l_\lambda^2/l^3$, bounded by
$(C/\eta)\eta/l^2$, so $l_{\lambda\lambda}=O(1/\eta)$.
Putting $I(t)=\int_\eta^t\eta/l^2$ and differentiating
$Z_0(\eta)e^{-I}$ gives
\begin{equation}\label{eq:scaledjet}
 |\partial_\lambda^i Z_0|\le C\eta^{-i}(1+I)^i e^{-I},
                     \qquad 0\le i\le2 .
\end{equation}
In particular the same bounds before multiplication by $e^{-I}$
hold for the corresponding logarithmic derivatives, with the
constant term $Z_0(\eta)$ bounded away from zero.

If $Q\ge c_1>0$ on an initial segment $0\le t\le t_0$, then
$l\ge c_1 t$ there. For $\eta\le t\le t_0$,
$l_\lambda,l_{\lambda\lambda}=O(t)$, $Z_0\asymp1$, and the
first two $\lambda$ derivatives of $Z_0$ are bounded. For the second
velocity derivative we use the sharper source estimate $O(\eta/t)$.
For the variation we use $\int_\eta^{t_0}\eta/t^2\le1$ and the bounded
ratios of the two velocity derivatives to $l$. The estimates continue
over fixed intervals where $l$ remains uniformly positive. At times
bounded away from zero in such intervals,
\begin{equation}\label{eq:fast}
 l=\int_0^t Q(\lambda-v)\dd v+O(\eta(1+|\log\eta|)),
 \qquad Z_0=Q(\lambda)+o(1)\quad(\eta\to0).
\end{equation}
For the second formula integrate the equation for $l_\lambda$,
using $\int_\eta^{t_0}(\eta/l^2)|l_\lambda|=O(\eta|\log\eta|)$,
and add $l_t$.

If $Q\le-c_1<0$ on an initial segment then
$l\asymp\eta$ for $\eta\le t\le t_0$.
The two velocity derivatives there are $O(\eta)$, by the damping
coefficient of size $1/\eta$ in their equations. Thus
$|\partial_\lambda^i Z_0|\le C(1+t/\eta)^i e^{-c_2t/\eta}$ for
$i=0,1,2$. Away from zero, $l_t=O(\eta)$ follows from
$(l_t)_t=-(\eta/l^2)l_t-Q'$.

\noindent\textbf{Lemma~\ref{lem:loc}(1).} We take $h=1$, $\eta=\eps$ on $[c,L]$.
The lower branch has positive forcing, so $Y(u)$ tends to
$-P_{\rm lim}(d)>0$ for $u<d$ fixed, including $c$.
The integral of the upper variation tends to zero, and
$X(c)\mathcal L_+$ is exponentially small through two derivatives.
Indeed, in the estimates for negative forcing, changing from fixed
$t$ to fixed $c$ introduces at most powers of $1/\eps$ by
\eqref{eq:branches}. We then use $a(c)\asymp\eps$ and the polynomial
bound after Lemma~\ref{lem:convex}. To differentiate the integrals
we use $t=L-u$ and \eqref{eq:initial}. Since the data at the moving
endpoint $u=c$ are bounded, we obtain the stated bound on $(R_*)_L$.

\subsection{The extended interval}
For $k\ge1$ we must extend the estimates to the section. We fix a
sufficiently large $S$ and consider $s_c=(c-d)/h\le s\le-S$. Denote
the scaled velocities and variations by $l_\pm,Z_\pm^0$. Derivatives
here hold $s$ fixed. We claim that throughout this interval
\begin{equation}\label{eq:long}
 l_-\asymp |s|^{k+1},\qquad l_+\asymp\eta |s|^{-k},\qquad
 Z_+^0\le C\exp(-c_2|s|^{2k+1}/\eta).
\end{equation}
The positive force of order $|s|^k$ gives the first lower bound by
integration. For the upper bound we add the unforced square-root increment. On the other branch the velocity
when the force becomes negative is bounded, and thereafter it can
grow by at most $O(\sqrt{\eta |s|})$. On the segment from
$-|s|/2$ to $-3|s|/4$, until it falls below $C\eta |s|^{-k}$
its derivative in the direction of travel is at most $-c_3|s|^k$.
It reaches this constant upper barrier for large $S$ and stays
below it. The reverse bound follows by comparison from the turn
with constant force $-C|s|^k$. Integration of \eqref{eq:lscaled}
on the last quarter of the segment gives the exponential estimate.

To control derivatives on this growing interval, note that
\begin{equation}\label{eq:logtransport}
 \partial_\lambda\log Z_0(s)=\partial_\lambda\log Z_0(s_0)
             +\int_s^{s_0} 2\eta Z_0(v)/l(v)^3\dd v .
\end{equation}
For the next derivative multiply the integrand by
$\partial_\lambda\log Z_0(v)-3Z_0(v)/l(v)$.
At $s_0=-S$ the two logarithmic derivatives have polynomial bounds
in $1/\eta$ by \eqref{eq:initial}--\eqref{eq:scaledjet} and the
change from fixed $t$ to fixed $s$. Equations \eqref{eq:long}
and \eqref{eq:logtransport} preserve the exponential bound for the
first two derivatives of $Z_+^0$ after reducing $c_2$. In particular
$X(c)$ and its first two $L$ derivatives are $O(e^{-c_4/\eps})$,
and $a(c)\asymp\eps$. On the lower branch,
\begin{equation}\label{eq:ratioZ}
 \frac{Z_-^0(s)}{Z_-^0(s_c)}=
 \exp\left(\int_{s_c}^s\frac{\eta}{l_-^2}\right)
      =1+O(\eta |s|^{-2k-1}).
\end{equation}
The first two derivatives of the ratio have the same integrable
decay in $|s|$ with coefficients at most polynomial in $1/\eta$.
If the first two derivatives of $Z_-^0(-S)$ are bounded, the
coefficients are $O(\eta)$. Indeed on this branch $l_-$ is bounded
away from zero on the extended interval, and successive fixed-section
derivatives of $l_-$ are $Z_-^0,\partial_\lambda Z_-^0$.
One may use the exponential propagation from $-S$ without dividing
by $Z_-^0(-S)$ for these absolute bounds. We also obtain $y\asymp1$.

\noindent\textbf{Lemma~\ref{lem:loc}(2).}
When $\eta$ is bounded away from zero the bounded-interval estimates
apply directly. If $\eta\to0$ with $P(L)<0$, the lower branch has
strictly positive forcing on a fixed initial scaled segment, and
nonnegative forcing thereafter up to $-S$. A zero of even order is
allowed. The upper variation is already exponentially small after
the initial segment. In both cases $Z_-^0(s_c)\asymp1$ with bounded
first derivative. Hence
\[
 \int_c^L w(X+Y)\dd u-C_0Y(c)=O(h^{k+1})
\]
also after one fixed-$h$ derivative in $\lambda$.
On $s\le-S$ this follows by integrating \eqref{eq:long} and
\eqref{eq:ratioZ} after subtracting the constant lower variation.
On the remaining fixed interval we use $t=\lambda-s$ and subtract
$Y(c)\int_{d-Sh}^d w$. The estimates follow on dividing by $Y(c)$
and using $\partial_L=h^{-1}\partial_\lambda$.

\subsection{After a sign change}
\noindent\textbf{Lemma~\ref{lem:loc}(3).} Here $k$ is odd,
$\lambda=1$ at the point of evaluation, and $\eta\to0$. We still
vary $\lambda$ at fixed $h$. Put $b_*=Y(c)$, $\beta=\partial_\lambda\log b_*$, and
\[
 M=\int_c^L w(X+Y)\dd u-C_0 b_*-X(c)\mathcal L_+ .
\]
We prove
\begin{align}
 -C/\eta\le\beta\le-c_5/\eta,\qquad
 \partial_\lambda\beta=O(1/\eta),\label{eq:betasm}\\
 M\asymp h^{k+1},\qquad
 \partial_\lambda^i M=o(h^{k+1}\eta^{-i}),\quad i=1,2 .
 \label{eq:Msm}
\end{align}
\step{The logarithmic derivative}
From the turn to $s_0=1/2$ the forcing on the lower branch is
strictly negative. At this fixed section we have
\[
 \partial_\lambda\log Z_-^0(s_0)=
 -\frac{\eta}{l_-(\lambda-s_0)^2}
 +\int_0^{\lambda-s_0}\frac{2\eta(l_-)_\lambda(t)}{l_-(t)^3}\dd t ,
\]
where the integrand is differentiated at fixed $t$. There is no
boundary constant at zero because the leading variation there is
independent of $\lambda$. Since $P'>0$ on the indicated segment,
$(l_-)_\lambda\le0$. The first term has magnitude comparable to
$1/\eta$, and the integral is $O(1/\eta)$ by the negative-forcing
bounds. The derivative of the displayed expression is $O(1/\eta)$
as well. We use $(l_-)_t=O(\eta)$ at the upper endpoint. On
$t\ge\eta$ we have $(l_-)_\lambda,(l_-)_{\lambda\lambda}=O(\eta)$,
and on $t<\eta$ we use \eqref{eq:initial}. From $s_0$ to $s_c$ the
additional terms in \eqref{eq:logtransport} and its derivative are
exponentially small. Indeed, $Z_-^0\le C e^{-c_6/\eta}$ and
$l_-\ge c_1\eta$ down to $-S$, after which \eqref{eq:long}
applies. This proves \eqref{eq:betasm}.

\step{The integral near the turn}
For \eqref{eq:Msm} we first note that the upper entrance term and
its first two derivatives are exponentially small in $1/\eps$ and
that $h\ge\delta$. After subtracting
the constant on $s\le-S$, the remaining integral divided by $h^{k+1}$
is exponentially small in $1/\eta$ with both derivatives, by
\eqref{eq:ratioZ} and the small factor $Z_-^0(s_c)$.
On the bounded interval the lower variation contributes $O(\eta)$
with its first two derivatives by the negative initial forcing and
\eqref{eq:scaledjet}. The only contribution still to be estimated is
\[
 \int_0^{\lambda+S} w(d+h(\lambda-t)) Z_+^0(t,\lambda)\dd t .
\]
At $\lambda=1$ the limiting upper forcing is
$p_{\rm lim}(d_{\rm lim})(1-t)^k$. Its integral from zero to $t$ is
\[
 \frac{p_{\rm lim}(d_{\rm lim})}{k+1}\big[1-(1-t)^{k+1}\big],
\]
positive on $0<t<2$, zero at $2$ and negative for $t>2$. For each fixed
$0<t<2$, \eqref{eq:fast} gives $Z_+^0\to p_{\rm lim}(d_{\rm lim})$
with bounded derivatives, using $l_+\ge\int_0^t Q(1-v)\dd v$
after the initial positive segment. For fixed $t>2$ the variation
and both derivatives tend to zero. Indeed, at a time sufficiently close
to two from below, $l_+$ is arbitrarily small by \eqref{eq:fast}.
The forcing is then strictly negative, so the solution reaches
$l_+\le C_t\eta$ with a fixed distance still to travel.
The decay follows from \eqref{eq:scaledjet}. On $t\ge\eta$ the same
estimate dominates $\eta^i\partial_\lambda^i Z_+^0$ for $i=0,1,2$.
On $t<\eta$ we use \eqref{eq:initial}. The upper endpoint terms are
exponentially small by \eqref{eq:long}. Dominated convergence gives the positive
limit $2w(d_{\rm lim})p_{\rm lim}(d_{\rm lim})$ and the derivative
bounds in \eqref{eq:Msm}.

\step{Concavity in the entrance coordinate}
We have $E=M/b_*>0$, $R_*=C_0+E$ and $y_\lambda=hb_*$.
By \eqref{eq:betasm}--\eqref{eq:Msm},
\begin{align*}
 (R_*)_\lambda&=(-\beta+o(|\beta|))E,\\
 (R_*)_{\lambda\lambda}&=(\beta^2+o(\beta^2))E,\\
 2R_*((R_*)_{\lambda\lambda}-\beta(R_*)_\lambda)-3(R_*)_\lambda^2
 &=\beta^2 E\big((4+o(1))C_0+(1+o(1))E\big)>0 .
\end{align*}
The last sign is equivalent to \eqref{eq:concave}. It is uniform
even if $E$ tends to zero. This completes Lemma~\ref{lem:loc}.

\subsection{Counting and sharpness}\label{sec:ends}
We complete the proof by controlling the two ends and determining
which extrema contribute when no running extremum is tied.

\begin{proof}[Proof of Theorem~\ref{thm:small}]
\step{The ends}
The sign at small $L$ follows uniformly from \eqref{eq:scale}, since
$P(u)=u^j(c_j+O(u))$ with fixed $j$ and $|c_j|$ bounded away from
zero. If $L\to\infty$, we replace $u$ by $L s$, the profile by
$F(Ls)/L^N$, and $\eps$ by $\eps/L^{2N-1}$. This amounts to scaling
the velocity by $L^{-N}$ in \eqref{eq:branches}. At each amplitude
we hold the scaling factor fixed during differentiation, so the sign
is unchanged. The limiting profile is a nonzero monomial. We choose
its sign so that its derivative at one is negative. Applying the
regular-point argument of Lemma~\ref{lem:loc} near the rescaled turn
at one gives $R_*=K(c)-1+o(1)$. On $[0,c]$ the lower velocity is at least
the scaled difference $F_{\rm sc}(s)-F_{\rm sc}(1)$, uniformly
positive there. Hence $\mathcal L_-\to K(c)$ and $D>0$.
The rescaling uses only local regularity at one and the positive
difference on $[0,c]$. Since $\eps/L^{2N-1}\to0$ also at fixed
$\eps>0$, both endpoint signs hold uniformly at fixed $\eps$ on
compact families with fixed degree and order of $P$ at zero,
even when positive roots coalesce.

\step{Multiplicity}
Thus along the original sequences all zeros lie in a common compact
subinterval of $(0,\infty)$, and analyticity gives finiteness for each
system. By Lemma~\ref{lem:loc} and \eqref{eq:concavecomparison},
any sequence of zeros with nonpositive derivative of $D$ has a
subsequence associated with an odd-order root. If $m+1$ such zeros
existed along a sequence of systems, we could pass to a common
subsequence for their ordered amplitudes. Two would approach the same
ordered root, contrary to the comparison in Section~\ref{sec:local}.
At any nonsimple zero the negative second derivative in
\eqref{eq:concavecomparison} gives order two. This proves the uniform
restrictions by contradiction.

Since the signs at both ends are positive, there are as many simple
upward crossings as simple downward crossings. Counting a double
zero once in each direction gives at most $2m$ in total.

\step{Strict records}
Fix a regular point $L_0$ with $P(L_0)<0$. If
$F(L_0)<F(u)$ for $0\le u<L_0$, choose $c<L_0$ sufficiently close.
The preceding argument gives $\mathcal L_-\to K(c)$ and $D(L_0)>0$.
If some $v<c$ has $F(v)<F(L_0)$, then
$f(c)\to F(c)-F(L_0)$ by \eqref{eq:fast}.
Integrating the lower velocity equation down to $v$ and using
$f(v)>0$ shows that $\int_v^c\eps/f$ has positive lower limit.
Cauchy--Schwarz implies
\[
 \int_v^c\eps/f^2\ge\frac{(\int_v^c\eps/f)^2}{\eps(c-v)}
              \longrightarrow\infty .
\]
Thus $\mathcal L_-\le K(c)Y(0)/Y(c)\to0$, where the limit refers to
the upper bound. Hence $D(L_0)<0$. We reverse the sign of the profile
when $P(L_0)>0$.

For a strict record minimum at $d$, choose fixed regular points
$L_-<d<L_+$ sufficiently close to $d$. Then $F(L_-)<F(u)$ for all
$0\le u<L_-$, by strictness on a compact interval away from $d$
and monotonicity near $d$. Hence $D(L_-)>0$ for small $\eps$.
Choose $v<d$ with $F(v)>F(L_+)$ and apply the second test to $-F$
at $L_+$ to get $D(L_+)<0$. The intervening downward crossing
approaches $d$ by Lemma~\ref{lem:loc}, since this neighborhood
contains no other root. It is simple and unique by the multiplicity
argument. The same reasoning applies to record maxima upon reversing
the sign.

Suppose an earlier value lies below a minimum at $d$. Choose
$v<c<d$ with $F(v)<F(d)$ and $c$ close to $d$. For $L\to d$ we still have
$f(c)\to F(c)-F(d)$. Indeed the segment from $L$ to $d$ when $L>d$
ends with speed $O(|L-d|^{k+1}+\sqrt{\eps|L-d|})$, and on the
remaining interval $-P\ge0$. Its integral bounds the speed increment
from below, and adding the unforced square-root increment bounds
it from above. For $L<d$ apply this directly from $L$.
The same Cauchy--Schwarz argument gives $\mathcal L_-\le o(1)$,
whereas $R_*\ge C_0$ in the only case allowing nonpositive slope.
Thus no zero with $D_L\le0$ can approach such a minimum. The sign reversal treats
maxima. With no ties at a running extreme, this accounts for every
possible nonpositive slope and proves the exact count.

\step{Attainment}
Starting with $P=1$, we multiply successively by $1-u/R$, choosing $R$
sufficiently large at each step. On every fixed interval used earlier
the new primitive converges uniformly to the old one.
The old critical points are unchanged and their strict record
inequalities persist by comparison of their finitely many heights.
If the old leading term is $a_j u^j$, the new extremal value is
\[
 \int_0^R P(u)(1-u/R)\dd u
    =\frac{a_jR^{j+1}}{(j+1)(j+2)}+O(R^j).
\]
It extends the range of the earlier values in the required direction.
After $N-1$ steps all $N-1$ positive roots are simple and all extrema
are strict records. This proves attainment.
\end{proof}

\section{The exact quartic count}\label{sec:quartic}
For quartics we can count the critical orbits at every strength.
We use \eqref{eq:scale} in the monotone case. In the other case
an explicit amplitude separates the two critical orbits.

\noindent\textbf{Theorem~\ref{thm:quartic}(1).}
If $a_2a_4\ge0$, then $P=2a_2+8a_4u$ and $P+2uP'=2a_2+24a_4u$
have the same weak sign, so $T'>0$ by \eqref{eq:scale}.

\noindent\textbf{Theorem~\ref{thm:quartic}(2).}
By the time normalization we may take $\eps=1$. Suppose $a_2a_4<0$.
After reversing the sign if necessary, we scale $(x,y)$ by a common
positive factor $\xi$. The new polynomial derivative is
$2a_2\xi+8a_4\xi^3u$, so we can arrange that
\[
 P(u)=u-d,\qquad d>0,\qquad \eps=1,\qquad
 s=L-d,\qquad b_0=d/L .
\]
Equation \eqref{eq:scale} excludes zeros for $b_0\ge3$. We show that $D<0$ at
$b_0=3/4$, and that all zeros with $b_0>3/4$ are simple downward
crossings and all with $b_0<3/4$ simple upward crossings.
The two unbounded amplitude ranges admit different comparisons.
The remaining inequalities use a compact interval certificate.

\subsection{Formulas for the affine forcing}
We first express the velocities and their variations in the coordinate $t=L-u$.
\[
 a_t=1/a+s-t,\quad f_t=1/f-s+t,\quad
 X=a_t+a_s,\qquad Y=f_t+f_s .
\]
The subscript $s$ holds $t$ fixed. Both $a_s$ and $-f_s$ solve
$q_t=1-q/j^2$ from zero for their respective velocities, so
$0<q\le t$. Consequently
\[
 U=(\log X)_s=\int_0^t 2a_s/a^3,\qquad
 V=-(\log Y)_s=\int_0^t 2(-f_s)/f^3
\]
are increasing in $t$. Write $k(t)=(1-t/L)^{-1/2}$ and
$W=k^3/(2L)$. For $Z=X,Y$ and corresponding velocity $j$, put
\begin{align}
 I_Z&= Z(L)-\int_0^L W(t)(Z(t)-Z(L))\dd t\notag\\
    &= Z(L)-\int_0^L (k(t)-1) Z(t)/j(t)^2\dd t .\label{eq:qI}
\end{align}
The equality follows by changing the order of integration.
We have $T'=\sqrt{2/L}(I_X+I_Y)$.
Splitting at distance $T_0$ from the turn with $c=L-T_0$ gives
\begin{equation}\label{eq:qsplit}
 I_Z=\sqrt L\,Z(T_0)\mathcal L_j(j(T_0))-\int_0^{T_0}W Z .
\end{equation}
If $1/j\le2M$ on the remaining segment, $M\ge1$, then from
\eqref{eq:entr}, using $R\le1$, $g\le16cM^3$,
\begin{equation}\label{eq:qentry}
 |\mathcal L_j|\le c^{-1/2}+8M^2\sqrt c,\qquad
 |\mathcal L_j'|\le2\sqrt c(64cM^5+16M^3).
\end{equation}
A convenient barrier under either force of absolute value at most $M$
is $j\ge\min(\sqrt t/2,1/(2M))$, verified directly.
Below primes on functions of $L$ hold $d$ fixed.

\subsection{Large amplitude on the left of the separating orbit}
We assume $L\ge192$ and $-2L\le s\le L/4$.
Here the upper variation becomes small before the axis. Put $T_0=3L/4$,
$M_X=\int_0^{T_0}W X$. We first show
\begin{equation}\label{eq:qsmall}
 |I_X+M_X|<L^{-6},\qquad I_X'\le5.5M_X/L+L^{-6}.
\end{equation}
For this derivative alone we hold $T_0$ fixed at its value at the
point of evaluation. The term omitted from \eqref{eq:qsplit} is
\[
 k(T_0)X(L)-\int_{T_0}^L W(t)(X(t)-X(L))\dd t .
\]
The inequality $a\le\sqrt{2t}+\int_0^t(s-v)_+\dd v$ gives
$a(L/4)\le\sqrt{L/2}+L^2/32$. At $5L/8$ one has $a\le1$.
Indeed after $L/4+1$ the barrier one cannot be crossed upwards,
and integrating $a_t\le1+L/4-t$ while $a\ge1$ gives a contradiction
if it has not been reached. If $a$ was smaller than one during the
preceding unit interval its endpoint speed is at most two.
When $a>8/L$ after $5L/8$, $a_t\le-L/4$. Thus by $2L/3$
the solution has reached the barrier $8/L$. Consequently
\[
 X(t)\le(L+1)e^{-L^3/768},\qquad 1/(6L)\le a(t)\le8/L
                         \quad(T_0\le t\le L).
\]
For $s\le0$ the same estimates hold with $T_0=L/2$, using
$a(L/4)\le1$ from comparison on $[L/8,L/4]$ and $a(L/3)\le8/L$.

To estimate the derivative we split the integral for $U$ at $1/(9L^2)$. Using $a_s\le t$ and the barrier with
$M=3L$ gives $U\le300L^5$. By $X_s=XU$ and $X_t=-X/a^2$,
the absolute values of $X,X_t,X_s,X_{tt},X_{ts}$ on the terminal
interval are at most $10^6 L^{10}e^{-L^3/768}$.
In the omitted integral let $t=T_0+(L-T_0)v$.
The difference of variations and its total derivative are bounded
by the last estimate times $4L(1-v)$, by the mean value theorem.
The omitted term and its derivative are therefore each at most
$10^9L^{13}e^{-L^3/768}<L^{-6}$. On $[0,T_0]$ we have $X_s\ge0$
and $\partial_L\log W=-1/L-3t/(2L(L-t))\ge-5.5/L$.
This proves \eqref{eq:qsmall}.

\step{Nonpositive $s$}
Set $m=-s$. Since $f\ge\max(\sqrt{2t},t^2/2)$,
\[
 Y(L)\ge e^{-4/3}Y(1)\ge e^{-4/3}/\sqrt2>0.18,
       \qquad Y(L)\ge m
\]
by $f_s\ge-t$ for the second bound. The loss in \eqref{eq:qI} up
to one is at most $0.51(m+2)/L$. Indeed $k-1\le0.51t/L$ and
$\int_0^1 t(-Y_t)\le\int_0^1Y\le m+2$ by
$Y\le m+t+1/\sqrt{2t}$. On $[1,L]$ we have $Y\le3.8Y(L)$.
Using $k-1\le t/L$ up to $L/2$ and $\int_0^L k=2L$ for the rest,
we bound the additional loss by
$(7.6/L+487/L^3)Y(L)$. Hence $I_Y>0.9Y(L)$.
For the other branch, \eqref{eq:qsmall} with $T_0=L/2$ and
$X\le1/\sqrt{2t}$ gives $I_X\ge-1.42/\sqrt L-L^{-6}$. The sum is positive.

\step{Positive $s$ up to $L/4$}
One has
\begin{equation}\label{eq:quarticloss}
 M_X\ge0.43/L,\qquad M_X\ge\sqrt{2s}/(2L)\quad(s\ge1).
\end{equation}
Indeed on $[0,1]$ compare with $s=0$ to get
$a\ge\sqrt{2t}-t^2/2$. Integrating $a^{-2}-(2t)^{-1}$ using
$(1-r)^{-2}-1\le4r$ for $0\le r\le1/(2\sqrt2)$ gives the upper
bound $2/(3\sqrt2)$. Thus $X\ge0.62/\sqrt{2t}$. On $[0,s]$ use
$a\ge\sqrt{2t}$ for the second inequality.
Also $V(L)>0.24$. On $[0,1/2]$,
$f\le\sqrt{2t}+t^2/2\le(9/8)\sqrt{2t}\le9/8$.
Then $q=-f_s$ satisfies $q_t\le1-32q/(81t)$, so $q\le81t/113$ and
\[
 V(L)\ge(16/9)\int_0^{1/2}q/f^2
        =(16/9)(1/2-q(1/2))\ge(8/9)(1-81/113)>0.24 .
\]
Differentiating the first expression of \eqref{eq:qI} at fixed
$t/L$ gives
\begin{align*}
 I_Y'={}&(-V(L)-1/f(L)^2)I_Y\\
 &+\int_0^L W Y
   \left(V(t)-V(L)+\frac{t}{L f(t)^2}-\frac1{f(L)^2}\right)\dd t .
\end{align*}
The bracket vanishes at the axis. Up to $L/2$ the integral is at most
$1.42L^{-2}\int_0^{L/2}t(-Y_t)\dd t$. The last unweighted moment
is at most $7.8$ for $s\le1$ and $4.6\sqrt s$ for $s\ge1$.
To see this, we split the moment as follows.
\[
 \int_0^{L/2}t(-Y_t)\dd t\le
 \int_0^{s+1}Y\dd t+\int_{s+1}^{L/2}(t-s-1)(-Y_t)\dd t .
\]
The second term is at most $2Y(s+1)/3$ since
$f\ge(t-s)^2/2$ there. For $s\le1$ use
$Y\le t+1/\sqrt{2t}$ until one and then $Y\le1.71$.
For $s\ge1$ use $Y\le1/\sqrt{2t}$ until $s$ and $Y\le1/\sqrt{2s}$
thereafter. On $[L/2,L]$ the bound
$|\partial_t f^{-2}|\le20/(t-s)^5\le20480/L^5$,
$Y\le1.71$, $V(t)\le V(L)$ and
$\int_0^L W(t)(L-t)\dd t=L$ give at most $36000/L^4$.
Together these errors are less than $0.15M_X$ by
\eqref{eq:quarticloss}. At a zero, $|I_Y-M_X|\le L^{-6}$,
so \eqref{eq:qsmall} implies $I_X'+I_Y'<0$.
At $s=L/4$, monotonicity and the initial estimate in
Section~\ref{sec:qright} give $Y(L)\le Y(L/8)\le3L e^{-7L^3/1536}$.
Thus $I_X+I_Y<0$ there.

\subsection{Large amplitude on the right of the separating orbit}\label{sec:qright}
Now suppose $L\ge24$ and $L/4\le s\le L$. At the point of evaluation
we choose $T_0=L/8$, $c=7L/8$. Here we differentiate at fixed $c$,
so $T_0'=1$. Removing the common factor $\sqrt L$ in \eqref{eq:qsplit},
we see that the period derivative has the sign of
\[
 D_*=X(T_0)\mathcal L_+(a(T_0))+Y(T_0)\mathcal L_-(f(T_0))-N,
 \qquad N=\int_0^{T_0}\frac{X+Y}{2(L-t)^{3/2}}\dd t .
\]
The increasing supersolution $1/(s-t)$ bounds $f$ up to $T_0$.
Use $Y(1/s^2)\le s/\sqrt2$ and integrate $(s-t)^2$ from $1/s^2$
to $T_0$ to obtain $Y(T_0)\le3L e^{-7L^3/1536}$.
On $[T_0,L]$, $f\ge1/(2L)$, and splitting the integral for $V$
at $1/L^2$ gives $V(T_0)\le10L^5$.
By $Y(T_0)'=(-V(T_0)-f(T_0)^{-2})Y(T_0)$, $f(T_0)'=Y(T_0)$
and \eqref{eq:qentry},
\[
 |Y(T_0)\mathcal L_-|+|(Y(T_0)\mathcal L_-)'|
           \le1000L^9 e^{-7L^3/1536}<10^{-9}.
\]
For $t\le T_0\le s/2$, direct integration and comparison give
$a\ge\max(\sqrt{2t},3st/4)$ and $a_s\ge2t/3$.
Hence $5s/6\le X\le s+1/\sqrt{2t}$ and $U\le4/s$, by splitting
the integral at $2/(3s/4)^2$. We get
\[
 \frac{5s}{96\sqrt L}\le N\le\frac{sT_0+2\sqrt{2T_0}}{2c^{3/2}}
      \le\frac{0.10s}{\sqrt L},\qquad
 N'\le\frac{1.1s}{2c^{3/2}}+\frac{4N}{s}.
\]
For the derivative use $X(T_0)+Y(T_0)\le1.1s$ and $Y_s\le0$.
At $D_*=0$ these inequalities give $0.04\le R=\sqrt c\,\mathcal L_+
\le0.15$. Apply \eqref{eq:holder} with $d=c$ to this positive
entrance value. Since $R_y=\sqrt c\,\mathcal L_+'$ and the
function $R^{5/8}(1-R)^{3/2}$ increases for $0<R<5/17$, we have
\[
 c\mathcal L_+'\ge\sqrt2\,R^{5/8}(1-R)^{3/2}>0.16 .
\]
Finally $X(T_0)'\ge-X(T_0)/a(T_0)^2$ and $a(T_0)\ge3sT_0/4$ yield
\[
 D_*'\ge\frac{0.16}{c}(5s/6)^2-
 \frac{N+10^{-9}}{(3sT_0/4)^2}-10^{-9}
       -\frac{1.1s}{2c^{3/2}}-\frac{4N}{s}>0 .
\]
After division by $s^2/L$ the positive term exceeds $0.126$.
The upper bounds for the magnitudes of the negative terms sum to less
than $0.084$ at $L=24$, $s/L=1/4$ and decrease thereafter.

\subsection{The compact quartic tests}\label{sec:qcompact}
For the remaining amplitudes we introduce the scaled variables
$C=\sqrt2 L^{3/2}$, $r=\sqrt{t/L}$,
$F=j/\sqrt{2t}$, $g=\sqrt{2t}Z$, $p=1-r^2-b_0$ and
$q=3(1-r^2)/2-b_0/2$. A dot means $L\partial_L$ at fixed $r,d$.
For either sign $\sigma$,
\[
 rF_r=1/F-F+r\sigma C p,\qquad r(\log g)_r=1-1/F^2=:H,
\]
with $F(0)=g(0)=1$ and $\dot{(Cp)}=Cq$.
From \eqref{eq:qI} and integration by parts,
\begin{equation}\label{eq:Icompact}
 \mathcal I=\sqrt{2L}(I_X+I_Y)
 =\sum_\sigma\int_0^1\frac{g(1)-g(r)}{(1-r^2)^{3/2}}\dd r
 =\sum_\sigma\int_0^1\frac{Hg}{\sqrt{1-r^2}}\dd r .
\end{equation}
Here $\int_0^1(1-r)(1-r^2)^{-3/2}\dd r=1$ and $\mathcal I=LT'$.
For Table~\ref{tab:quartic} define the value $I$ and slope $J$ by
\[
 (I,J)=
 \begin{cases}
 (\mathcal I/C^2,\dot{\mathcal I}/C^2),&0\le C\le1/2,\\
 (\mathcal I,\dot{\mathcal I}),&C>1/2 .
 \end{cases}
\]
We differentiate before dividing and use continuous extensions
at $C=0$. Either normalization gives the same signs at $C=1/2$.
Every box meeting $b_0=3/4$ passes with $I<0$, including those
that meet $C=0$.

\begin{table}
\caption{Quartic boxes by test. For $0\le C\le1/2$ use
$(I,J)=(\mathcal I,\dot{\mathcal I})/C^2$ extended to zero.}\label{tab:quartic}
\centering
\begin{tabular}{@{}cccrr@{}}
\toprule
$b_0$&$C$&slope test&$I\ne0$&slope test passed\\ \midrule
$[0,3/4]$&$[0,192]$&$J>0$&5,028&2,301\\
$[3/4,3]$&$[0,4096]$&$J<0$&1,765&1,098\\ \bottomrule
\end{tabular}
\end{table}

For reproducibility we derive the variables in
\file{verify/src/quartic.cpp}. Put
\[
 u=\frac{F-1}{\sigma Cr},\quad v=\frac{\dot F}{\sigma Cr},\quad
 m=\frac{\log g}{\sigma C},\qquad n=\frac{\dot{(\log g)}}{\sigma C}.
\]
Their initial values are $p(0)/3,q(0)/3,0,0$. They satisfy
\begin{equation}\label{eq:qvars}
 \begin{aligned}
 r u_r&=p-(2+1/F)u,&r v_r&=q-(2+1/F^2)v,\\
 m_r&=u(1/F+1/F^2),& n_r&=2v/F^3.
 \end{aligned}
\end{equation}
For $C>1/2$ the code stores $\sigma C m,\sigma C n$ in the last
two variables. It integrates $Hg$ and $g(\dot H+H\sigma C n)$,
where $H=r\sigma C m_r$ and $\dot H=r\sigma C n_r$.
The constant-force bound on $Z$ after \eqref{eq:branches} gives
$g(r)\le1+r\max(0,\sup_{[0,r]}\sigma Cp)$.

For $C\le1/2$ define
\[
 E=\frac{u_+-u_-}{2Cr},\quad E_1=\frac{v_+-v_-}{2Cr},\qquad
 G=\frac{g-1}{\sigma C}=m\operatorname{exprel}(\sigma C m),
\]
where $\operatorname{exprel}(x)=(e^x-1)/x$ with value one at zero.
Subtracting \eqref{eq:qvars} gives
\[
 rE_r=\tfrac12\sum_\sigma u^2/F-4E,\qquad
 r(E_1)_r=\tfrac12\sum_\sigma v m_r-4E_1 .
\]
The initial values are a quarter of the respective source at zero.
After cancellation the two integrands against
$dr/\sqrt{1-r^2}$ are
\begin{equation}\label{eq:qpair}
 \begin{aligned}
 &4r^2 E+\sum_\sigma\big[-r^2u^2(2/F+1/F^2)+r m_rG\big],\\
 &4r^2 E_1+\sum_\sigma\big[-2r^2uv(1/F+1/F^2+1/F^3)
                                   +r(n_r G+m_r g n)\big].
 \end{aligned}
\end{equation}
Indeed $m_r=2u-\sigma Cr u^2(2/F+1/F^2)$ and
$n_r=2v-2\sigma Cr uv(1/F+1/F^2+1/F^3)$.
These expressions have continuous limits on both rectangles for $C\le1/2$.

For larger $C$ we also enclose each partial integral by integration
by parts. For $0<R<1$, $k_1=(1-r^2)^{-3/2}$, the integral in the
last expression of \eqref{eq:Icompact} for one sign up to $R$ equals
\[
 \frac{R g(R)}{\sqrt{1-R^2}}-\int_0^R k_1 g\dd r .
\]
The same identity holds for the dot derivative with $g$ replaced
by $\dot g$. Since $\sigma(\dot g-rg_r/2)\ge0$ by $X_s\ge0$ and
$Y_s\le0$, integration by parts gives
\[
 \sigma\int_0^R k_1\dot g\dd r\ge
 \frac{\sigma}{2}\left(R k_1(R)g(R)-
   \int_0^R k_1 g(1+3r^2/(1-r^2))\dd r\right).
\]
We intersect the enclosures at intermediate mesh points. At $R=1$
we use the integrable expression in \eqref{eq:Icompact}.

Sections~\ref{sec:steps} and~\ref{sec:round} give the scalar
enclosures and arithmetic assumptions. For $C\le1/2$ we intersect with
$F=1+\sigma Cr u$ after enclosing $u$, using the previous enclosure
of $F$ each time.

For $N_j=64\cdot2^j$, $j=0,\ldots,6$, we use the nodes
\[
 \xi_i=\frac{i}{N_j},\qquad
 x_i=\begin{cases}
  1-2\xi_i^2,&0\le\xi_i\le1/2,\\
  1-\xi_i,&1/2<\xi_i\le1,
 \end{cases}
 \qquad r_i=1-x_i^2,\qquad 0\le i\le N_j .
\]
As $x_i$ decreases from one to zero, $r_i$ increases from zero to one.
To enclose the integral of $\dd r/\sqrt{1-r^2}$ over $[r_{i-1},r_i]$,
we multiply $x_{i-1}-x_i$ by the range of $2/\sqrt{2-x^2}$ on
$[x_i,x_{i-1}]$. Section~\ref{sec:rows} uses the same nodes.

To enclose
$\operatorname{exprel}$ we use monotonicity and a Taylor estimate
near zero. On $|x|<1/8$ we use the polynomial
$\sum_{j=0}^9 x^j/(j+1)!$, with a remainder less than
$e^{1/8}8^{-10}/11!$ by the integral $\int_0^1 e^{sx}\dd s$.
Exact rectangle coverage and strict signs are checked by
\file{verify/src/check_cover.py}. The saved leaves can be replayed by
\file{verify/replay.sh} with hardware directed rounding.

\begin{proof}[Conclusion of Theorem~\ref{thm:quartic}(2)]
The compact rectangles overlap the two unbounded ranges since
$\sqrt2\,24^{3/2}<192$ and $\sqrt2\,192^{3/2}<4096$. At every
zero the sign of $\dot{\mathcal I}$ is that of $D_L$. Hence the
three sign assertions at the beginning of this section hold.
Positivity at both ends (Section~\ref{sec:ends}) gives
one simple maximum followed by one simple minimum. Returning from
$L=4d/3$ to the original coordinate gives the separating value in
the statement.
\end{proof}

\section{The sextic problem in two spatial coordinates}\label{sec:red}
For a sextic center $P$ is quadratic. We set $\eps=1$ and choose the
sign so that the leading coefficient is positive. We first normalize
the strength and shape, then vary the position of the axis. This
reduces Theorem~\ref{thm:sextic} to the study of multiple zeros at
intermediate separations of two positive roots.

\subsection{Parameter changes and boundary results}
Write $P(u)=\kappa(u^2+d_1u+d_2)$, with $\kappa>0$.
If $d_1<0$ and $d_2>0$, put
\begin{equation}\label{eq:oldshape}
 d=-d_1/2,\qquad \alpha=d_2/d^2,\qquad
 \rho=\sqrt2\,\kappa d^{5/2},\qquad z=L/d,\qquad
 B_0=2^{9/5}.
\end{equation}
Here $L$ is the original squared amplitude divided by two.
In this chart $\rho$ measures the strength and $\alpha$ the shape.
Replacing the spatial variable $u$ by $u/c$ changes $P$ to
$\sqrt c\,P(c\,\cdot)$ and the velocities to $j/\sqrt c$.
This leaves physical time unchanged. In particular $c=d$ gives
$(\rho/\sqrt2)(u^2-2u+\alpha)$ in the new coordinate. We can also
take $c=\kappa^{-2/5}$ and translate the vertex to zero. In this
coordinate the polynomial and the axis are
\[
 v^2-A,\qquad v=-B,\qquad
 B=(\rho/\sqrt2)^{2/5},\qquad A=(1-\alpha)B^2 .
\]
For two distinct positive roots let
\begin{equation}\label{eq:Hb}
 s=\sqrt A,\quad \ell=(2s)^{-2/3},\quad H=2s/\ell,\quad
 b=(B-s)/\ell,\quad r=(B(z-1)+s)/\ell .
\end{equation}
We shift the smaller root to zero and divide lengths by $\ell$.
Reusing $v$ for this last coordinate, we obtain
\begin{equation}\label{eq:finalP}
 \begin{gathered}
 P(v)=v(v/H-1),\qquad -b\le v\le r,\qquad L=b+r,\\
 z=\frac{b+r}{b+H/2},\qquad B=H^{-2/5}(b+H/2).
 \end{gathered}
\end{equation}
All the amplitude changes for one fixed system have positive constant
derivative. A derivative with respect to $b$ in \eqref{eq:finalP} holds
$r,H$ fixed. This choice lets us vary the axis without varying the
solutions from the turning point.

We need initial bounds on $\nu$ before moving the axis.
In Appendix~\ref{app:legacy} we prove them using the estimates in
Appendix~\ref{app:support} and finite interval tests.

\begin{proposition}[Boundary estimates]\label{prop:boundary}
In each parameter range for which (1) or (2) gives a count or
an upper bound, all zeros of the period derivative are simple or double.
\begin{enumerate}
\item If $P$ has fewer than two distinct positive roots, the count is at
most two. If its only positive root is simple, there are exactly
two simple zeros. With two distinct positive roots there are four
simple zeros for $b\le H/9$. In \eqref{eq:oldshape} the count is at
most four for $0<\rho\le32$. At every multiple zero in the two-root
case one has $1/2<z<2$.
\item For $B\ge B_0$ and $0\le A\le9/4$ the count is at most two.
For $H\ge48$ the count is at most four.
\item For $H\ge6$, $b\ge1$, there is no multiple zero with
$0\le r\le H$ and $r(1-r/H)\ge8$. When the positive sign in
\eqref{eq:branches} gives the larger terminal variation, the same holds
with $4$ in place of $8$. A zero with $r\ge3b/13$ and
$2r+b\le H$ is simple.
\end{enumerate}
\end{proposition}

Section~\ref{sec:apply} gives the exact counts in (1) by crossing
directions and separating signs, including the case of a second
root at zero. Section~\ref{sec:finite} treats the remaining shapes
at finite strength and excludes zeros for $\alpha\ge1$, $\rho\ge32$.
The second derivatives at multiple zeros are nonzero by
\eqref{eq:p3} in (1), by Section~\ref{sec:axis} for close roots
and by Sections~\ref{sec:wlow}--\ref{sec:match} for large separations
in (2). These arguments for the bound do not require
Appendix~\ref{app:loweraxis}.

Section~\ref{sec:int} proves (3). For its last assertion, reverse
the sign and scale the turn to one. Row U of \eqref{eq:four} applies
with $s=r/(b+r)\ge3/16$ and $h=-(b+r)/(H-r)\in[-1,0]$.

Figure~\ref{fig:partition} uses the root ratio
$\vartheta=b/(b+H)$. Its solid curved edge is part of $\rho=32$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.178cm,y=4.9cm,font=\small,>=Latex]
\pgfmathsetmacro{\Ho}{3^(5/3)}
\pgfmathsetmacro{\Hc}{(2^(9/5)*18/11)^(5/3)}
\fill[ink!7] (0,0) rectangle (59,1);
\fill[sea!12] (\Ho,.1) -- plot[domain=\Ho:\Hc,samples=80]
  (\x,{1-1/(0.5+2^(9/5)*\x^(-.6))}) -- (\Hc,.1) -- cycle;
\fill[accent!10] (\Ho,1) -- (\Ho,{1-1/(.5+2^(9/5)*\Ho^(-.6))})
  -- plot[domain=\Ho:\Hc,samples=80]
  (\x,{1-1/(.5+2^(9/5)*\x^(-.6))}) -- (48,.1) -- (48,1) -- cycle;
\draw[ink,line width=.65pt,dashed] (0,1) -- (59,1);
\draw[ink,line width=.65pt] (0,.1) -- (59,.1);
\draw[ink,densely dashed] (\Ho,.1) -- (\Ho,1) (48,.1) -- (48,1);
\draw[accent,very thick] plot[domain=\Ho:\Hc,samples=80]
 (\x,{1-1/(.5+2^(9/5)*\x^(-.6))});
\draw[->] (0,0) -- (61,0) node[right] {$H$};
\draw[->] (0,0) -- (0,1.12) node[above] {$\vartheta$};
\foreach \xx/\lab in {0/0,\Ho/3^{5/3},48/48}
 {\draw (\xx,0) -- ++(0,-.015) node[below] {$\lab$};}
\foreach \y/\lab in {.1/{1/10},1/1}
 {\draw (0,\y) -- ++(-.45,0) node[left] {$\lab$};}
\node[rotate=90] at (3.1,.56) {Close roots};
\node at (53.5,.58) {Large};
\node at (53.5,.49) {separation};
\node[accent] at (27,.69) {Theorem~\ref{thm:fold}};
\node at (27,.57) {$D_bD_{rr}>0$ at $D=D_r=0$};
\draw[->,ink,thick] (32,.19) -- (32,.45) node[midway,right] {increasing $b$};
\node at (33,.05) {\footnotesize Four simple zeros};
\draw[sea,->] (16,.37) node[above right] {$\rho=32$} -- (11,{1-1/(.5+2^(9/5)*11^(-.6))});
\end{tikzpicture}
\caption{Parameter ranges for two positive roots. The right strip
extends to $H=\infty$.}\label{fig:partition}
\end{figure}

\subsection{Counting by motion of the axis}\label{sec:motion}
To follow zeros as the axis moves, let $D=T_L/\sqrt2$ and denote the
contributions in \eqref{eq:D} by $D_+,D_-$. We call a zero an
\emph{upper contact} if $D=0$ with $D_+>0$, and a \emph{lower contact}
if $D=0$ with $D_->0$. By Lemma~\ref{lem:gap} these cases are mutually
exclusive and exhaustive. The larger terminal variation determines
which of the two arcs $y=F\pm j$ contributes positively.

\begin{theorem}[Direction at a multiple zero]\label{thm:fold}
Suppose that
\begin{equation}\label{eq:window}
 3^{5/3}<H<48,\qquad b\ge\max\{H/9,B_0 H^{2/5}-H/2\}.
\end{equation}
If $D=D_r=0$, then
\[
 \begin{array}{c|cc}
 &D_b&D_{rr}\\ \hline
 \text{upper contact}&>0&>0\\
 \text{lower contact}&<0&<0 .
 \end{array}
\]
\end{theorem}

The last column gives the order of the zero. Together the two columns
determine whether a pair of zeros appears or disappears.

\begin{proof}[Deduction of the sextic bound from Theorem~\ref{thm:fold}]
\textbf{(1) and (2).} Both assertions of Theorem~\ref{thm:sextic}
follow from Proposition~\ref{prop:boundary}(1).

\step{The remaining parameters}
For the bound and multiplicities we may now assume two positive roots,
$b>H/9$ and $\rho>32$. Part (2) leaves $A>9/4$, hence $H>3^{5/3}$,
and $H<48$. Since $\rho\ge32$ is equivalent to $B\ge B_0$, we
obtain \eqref{eq:window} on including the initial edge.
Here $b>2$ since the concave function $B_0H^{2/5}-H/2$ exceeds
two at both ends of $[3^{5/3},18]$ and $H/9>2$ for $H>18$.

In Figure~\ref{fig:partition} the strip $0<\vartheta\le1/10$
has four simple zeros. The region
above this strip and below the solid curve has $\rho<32$. For each
intermediate $H$, increasing $b$ from the higher of the two edges
traces a vertical line towards $\vartheta=1$. At the starting point
the count is at most four by part~(1) of
Proposition~\ref{prop:boundary}. On each compact $b$ interval no new
zero can enter through either end of the annulus. Near $r=-b$ the
sign test in \eqref{eq:scale} applies uniformly since $P(-b)>0$.
For $r\ge
2H+8$ we use Lemma~\ref{lem:endpoints} below.

\step{Change in the count}
Simple zeros continue uniquely. At a multiple zero, the implicit
function $b=b(r)$ satisfies $b'=0$ and $b''=-D_{rr}/D_b<0$. Thus
two simple zeros disappear as $b$ increases. At the fold their total
multiplicity is still two. The Jacobian of $(D,D_r)$ in $(b,r)$ is
invertible there, so the multiple zeros form a discrete, finite set
in the compact region under consideration. Several may occur at the same parameter.
The count therefore never increases and each nonsimple zero is
double. The four simple zeros at $b=H/9$ give sharpness.
\end{proof}

\subsection{Localization}
It remains to locate the possible multiple zeros and determine the
two signs at each. Write $\lambda=r-H$, $q(v)=v(1-v/H)$ and $t=r-v$.
Denote the velocities and their variations at fixed $v$ by $a,f$ and
$X,Y$, respectively. Thus $a_t=1/a+P(r-t)$ and $f_t=1/f-P(r-t)$.
The comparison at the left root, when $r>0$, uses the forcing
\[
 p(s)=s+s^2/H,\qquad J(s)=\int_0^s p(\tau)\dd\tau
       =s^2/2+s^3/(3H),\qquad s=-v\ge0.
\]
Use a subscript $e$ for a terminal value at the axis.
For either single branch $Z$ with velocity $j$, nonnegativity of
$\D_L[Z]$ implies
\begin{equation}\label{eq:pressure}
 \frac{Z(t)}{Z_e}\le\frac1{1-\sqrt{1-t/L}}\le\frac{2L}t,\qquad
 \left(\int_0^t\frac{ds}{j(s)}\right)^2\le (t+2L)Z_e/Z(t).
\end{equation}
In fact the integral of $(Z/Z_e-1)/(2(L-t)^{3/2})$ is at most
$L^{-1/2}$. The first inequality follows by monotonicity on the
initial segment. For the second we combine $\int_0^t Z/Z_e\le t+2L$
and $(Z_e/Z)'=Z_e/(Zj^2)$ with Cauchy--Schwarz.
These bounds restrict the possible locations of a multiple zero.

\begin{lemma}\label{lem:window}
In \eqref{eq:window} a multiple zero satisfies
\[
 -4<r<2H+8,\qquad H/4-b/2<r<H+b.
\]
If this multiple zero is of lower type it also satisfies
\begin{gather}
 b<H/2+13/H,\quad r>\max\{3b/13,(H-b)/2\},
                  \quad -38<\lambda<3.\label{eq:ywindow}
\end{gather}
\end{lemma}

\step{A necessary area bound}
For any $H,b>0$ and $r>-b$ in \eqref{eq:finalP}, the sole sign
condition $D_-\ge0$ implies
\begin{equation}\label{eq:yarea}
 \frac{b^2-r^2}{2}+\frac{b^3+r^3}{3H}
 =\int_{-b}^r P(v)\dd v
 =\int_0^L\frac{\dd t}{f(t)}-f(L)<\sqrt{3L}.
\end{equation}
Indeed, integrate $f_t=1/f-P(r-t)$ from the turn, use $f(L)>0$
and apply \eqref{eq:pressure} at $t=L$. This bound also applies
to simple lower contacts at arbitrarily large separations.

\begin{proof}[Proof of Lemma~\ref{lem:window}]
The two bounds for both types follow from Lemma~\ref{lem:endpoints}
and $1/2<z<2$. At a lower contact $r>0$ by comparison with the
unforced branch.
Lemma~\ref{lem:endpoints} gives the bound on $b$ in \eqref{eq:ywindow}.
If $r\le3b/13$, then by \eqref{eq:yarea}
$(1-(3/13)^2)b^2/2<\sqrt{3(1+3/13)b}$, whence $b<13/5$.
Consequently $H<38b/13<38/5$, whereas $b>B_0\cdot2-19/5>13/5$,
a contradiction. Applying Proposition~\ref{prop:boundary}(3), we
obtain the lower bound on $r$ and hence $\lambda>-3H/4-13/(2H)>-38$.
For any lower contact with $\lambda\ge3$, the increasing
supersolution $1/P(r-t)$ gives
$f\le1/P(r-t)$ before the right root. Integration from
$\lambda^{-2}$ to $\lambda$ and \eqref{eq:pressure} yield
\[
 e^{\lambda^3/3-1}
 \le \exp\left(\int_{\lambda^{-2}}^\lambda f^{-2}\dd t\right)
 \le Y(\lambda^{-2})/Y_e\le2L\lambda^2 .
\]
Indeed $P(r-t)\ge\lambda-t$ up to $t=\lambda$.
In \eqref{eq:window}, $H\le48$ and $b<H/2+13/H$ give
$2L\lambda^2\le2(75+\lambda)\lambda^2$. But $e^{\lambda^3/3-1}/[2(75+\lambda)\lambda^2]$ exceeds one
at three and increases thereafter.
\end{proof}

\section{Comparison at a fixed section}\label{sec:entrance}
At a fixed section we can separate the moving singularity at the
turn from the endpoint singularity in the time integral. We then use
the velocity at the section as initial data for a scalar equation on
the remaining interval. We can thus treat an unbounded range of $b$.

\subsection{The two pieces of the derivative}
Choose a section fixed in space, reached at $t=T_0$, at distance
$d=L-T_0>0$ from the axis. In a derivative with respect to $r$ we have
$T_0'=1$ and $d'=0$. In a derivative with respect to $b$ these rules
are reversed. Write $X_c,Y_c$ for the variations on the section and put
\begin{equation}\label{eq:prefix}
 U=\int_0^{T_0}\left(1+\frac{T_0-t}{d}\right)^{-3/2}(X+Y)\dd t,
 \qquad V=U_r,\quad W=U_{rr}.
\end{equation}
Denote the individual integrals by $U_+$ and $U_-$. From the section,
write $s$ for distance travelled. For a branch with velocity $j(0)=y$
and forcing $p_*(s)$, set
\begin{align}
 &j'=1/j+p_*,\quad \en=j_y=\exp\left(-\int_0^s j^{-2}\right),
 \notag\\
 &g=(\log\en)_y=\int_0^s 2\en/j^3,\quad h=\en/j^2,\notag\\
 &K_d(s)=(1-s/d)^{-1/2},\qquad
 R=1-\int_0^d K_d h\dd s
   =\Phi_d[\en],\label{eq:R}\\
 &\Phi_d[q]=q(d)-\int_0^d K_d'(s)(q(s)-q(d))\dd s.\notag
\end{align}
Here $R$ equals $\sqrt d$ times the entrance function in
\eqref{eq:entr}. The two terminal functions are denoted by $R_+,R_-$.
Splitting \eqref{eq:D} gives
\begin{equation}\label{eq:split}
 \sqrt d\,D=X_cR_++Y_cR_--U/(2d).
\end{equation}
In particular $R_i>0$ whenever $D_i\ge0$. In
Figure~\ref{fig:cut} the section is $v=0$, so $T_0=r$ and $d=b$.
At fixed $r,H$, moving the axis leaves $X_c,Y_c$ unchanged but
changes the weight in \eqref{eq:prefix}.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.72cm,y=.5cm,font=\small,>=Latex]
\fill[ink!7] (-4,-2.15) rectangle (0,6.15);
\fill[sea!6] (0,-2.15) rectangle (9.5,6.15);
\draw[->] (-4.6,0) -- (10.5,0) node[right] {$v$};
\draw[ink,line width=.9pt] (-4,-2.15) -- (-4,6.15);
\draw[ink,dashed] (0,-2.15) -- (0,6.15) (9.5,-2.15) -- (9.5,6.15);
\draw[accent,very thick] plot[domain=-4:9.5,samples=100] (\x,{\x*(\x/8-1)});
\draw[->,ink,line width=.85pt] (9.4,5.4) -- (.12,5.4)
 node[midway,below] {$t=r-v$};
\draw[->,ink,line width=.85pt] (-.12,3.9) -- (-3.9,3.9)
 node[pos=.36,below] {$s=-v$};
\foreach \x/\lab in {-4/{-b},0/0,8/H,9.5/r}
 {\draw (\x,.10)--(\x,-.10);}
\node[below left] at (-4,0) {$-b$};
\node[below left] at (0,0) {$0$};
\node[below right] at (8,0) {$H$};
\node[below right] at (9.5,0) {$r$};
\node[accent] at (4,1.6) {$P(v)=v(v/H-1)$};
\node[above] at (-4,6.15) {axis};
\node[above] at (0,6.15) {section};
\node[above] at (9.5,6.15) {turn};
\end{tikzpicture}
\caption{Passage through $v=0$ for $H=8$, $b=4$, $r=19/2$.}
\label{fig:cut}
\end{figure}

For a differentiable scalar function $m$,
\begin{equation}\label{eq:order}
 \Phi_d[\en m]=m(d)R+\int_0^d K_d'\en\big(m(d)-m(s)\big)\dd s.
\end{equation}
Thus $R_y\ge g(d)R$, with a strict inequality for $d>0$.
More quantitatively, when $R>0$,
\begin{equation}\label{eq:holder}
 R_y\ge\sqrt{2/d}\,R^{5/8}(1-R)^{3/2}.
\end{equation}
To see this, let $m_0=K_d h$. We substitute $g'=2\en/j^3$ in
\eqref{eq:order} and interchange the integrals. Since $\en$ decreases,
\[
 R_y\ge2\int_0^d m_0^{3/2}D_0\dd s,\qquad
 D_0=\frac{R+(K_d-1)\en}{K_d^{3/2}\sqrt{\en}}.
\]
With $v=K_d-1$ one has
\[
 \int_0^d D_0^{-2}\dd s=2d\int_0^\infty
 \frac{\en}{(R+v\en)^2}\dd v
 \le\frac{2d}{R}\left(1+\frac14\log(1/R)\right)\le2dR^{-5/4}.
\]
Indeed $R\le\en\le1$, and the maximizing values are
$1,R/v,R$ on $[0,R],[R,1],[1,\infty)$, respectively. The result
follows by H\"older's inequality since $\int m_0=1-R$.

\subsection{Two comparisons for an opposing force}
The following lemma controls the effect of moving the endpoint and the
curvature of an integral that continues past a region of rapid contraction.
In both parts the force is prescribed as a function of distance.

\begin{lemma}\label{lem:tail}
Let $j'=1/j-p(s)$ on $[0,d]$, $j(0)=y>0$.
\begin{enumerate}
\item If $p+2sp'\ge0$ and $R>0$, then
\begin{equation}\label{eq:motion}
             -d R_d\ge (y/2)R_y .
\end{equation}
\item Suppose $p\ge0$ and $p(s)>0$ for $s>0$. Let $w>0$ be smooth,
independent of $y$, with $w/p$ nonincreasing on $(0,c]$, $c\le d$.
For $I(y)=\int_0^c w\en\dd s$ one has $I_y>0$ and $I_{yy}\le0$,
provided $(w/p)\partial_y^3(j^2/2)\to0$ at zero. This endpoint
condition holds for $p$ with a simple zero at zero.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{(1)} Change variables to $s/d$ in $\Phi_d$. Then
$-dR_d=\Phi_d[\en s/j^2]$.
The function $m=s/j^2-yg/2$ starts at zero and satisfies
\[
 m'=\frac{j-2sj'-y\en}{j^3},\qquad
 \left(\frac{j-2sj'}{\en}\right)'=\frac{p+2sp'}{\en}.
\]
The ratio starts at $y$. Hence $m$ is nonnegative and nondecreasing,
and \eqref{eq:order} proves \eqref{eq:motion}.

\textbf{(2)} Write $Q=j^2/2$ and $E=Q_{yyy}$. Since $Q'=1-pj$,
\[
 E'=-p\en_{yy},\qquad E=3\en\en_y+j\en_{yy},\qquad
 E'+(p/j)E=3(p/j)\en\en_y .
\]
Here $\en_y=\en g$ is positive for $s>0$. Thus $E(0)=0$ gives
$E\ge0$. For a simple zero of $p$, $E=O(s^3)$.
Integrating $-(w/p)E'$ gives
\[
 I_{yy}=-(w/p)(c)E(c)+\int_0^c (w/p)'E\dd s\le0.
\]
The argument on truncated intervals followed by a limit also covers
the stated endpoint assumption.
\end{proof}

\subsection{Bounds on the two terminal functions}
We now estimate the terminal functions for the section $v=0$, so
$d=b$. Until stated otherwise, $a,y,X,Y$ denote $a,f,X,Y$ at this
section. We restore the argument $t$ inside integrals. The forces
are $\pm p(s)$ as in Section~\ref{sec:red}. Subscripts $a,y$ denote
derivatives with respect to the entrance data.

\begin{lemma}\label{lem:plusR}
For $p=s+s^2/H$,
\begin{align}
 &0<R_+\le1,\quad 0<(R_+)_a\le2/a,\quad
 |(R_+)_{aa}|\le32/a^2,\quad b(R_+)_b\le13/2,\label{eq:plusR}\\
 &R_+\ge 1/8\quad\text{if } b\ge79,\ a\ge1/2.\label{eq:plus8}
\end{align}
For $0<l<b$ with $1>2/[p(l)(a+J(l))]$ we also have
\begin{equation}\label{eq:shortplus}
 R_+\ge 1-K_b(l)+e^{-l/a^2}K_b(l)
       \left(1-\frac2{p(l)(a+J(l))}\right).
\end{equation}
\end{lemma}

\begin{proof}
Since $j\ge\sqrt{a^2+2s}$, the ratios $\en(s)/\en(b)$ are bounded
above by the unforced ratios. For the unforced equation
$R=a^2/(a^2+2b)$. Positivity follows on dividing the last expression
in \eqref{eq:R} by $\en(b)$. For any nonnegative decreasing $\varphi$ on
$[0,\infty)$, the substitution $s=b(1-u^2)$ gives
\begin{equation*}\tag{6.9a}\label{eq:decrease}
 \int_0^b K_b\varphi\dd s
 \le 2b\int_0^1\varphi(b(1-u))\dd u
 \le 2\int_0^\infty\varphi\dd s .
\end{equation*}
Put
$J_k^*=\int_0^b K_b\en j^{-k}\dd s$.
We have $J_2^*<1$, $J_3^*\le1/a$ and $J_4^*\le1/a^2$.
For the middle estimate use the exact integral of
$K_b(a^2+2s)^{-3/2}$, equal to $2b/[a(a^2+2b)]$.
Now $0\le g\le2/a$ and $|g_a|\le10/a^2$ by differentiation.
As $h_a=h(g-2\en/j)$ and
\[
 h_{aa}=h(g^2+g_a-6g\en/j+6\en^2/j^2),
\]
\eqref{eq:order} and integration give the entrance derivative bounds.
For $b(R_+)_b$ the integrand against $K_b h$ is
$3s/j^2+2sp/j-1\le13/2$, since $sp\le3J(s)\le3j$.

The loss up to $l$ is at most $K_b(l)(1-\en(l))$. Beyond $l$ we
have $j\ge a+J(l)+p(l)(s-l)$. Taking out the factor $K_b(l)\en(l)$
and applying \eqref{eq:decrease} with length $b-l$, we obtain
\[
 R_+\ge 1-K_b(l)+\en(l)K_b(l)
       \left(1-\frac2{p(l)(a+J(l))}\right).
\]
Since $\en(l)\ge e^{-l/a^2}$, we obtain \eqref{eq:shortplus}.
For \eqref{eq:plus8} we take $l=4$. Then $K_b(l)<1.027$,
$\en(l)\ge a/\sqrt{a^2+8}\ge1/\sqrt{33}$ and
$p(l)(a+J(l))\ge34$.
\end{proof}

For the opposing force, a crude reciprocal speed bound sufficient on a
finite interval is
\begin{equation}\label{eq:mmin}
 m^{-1}=\max\{\min(y,1/p(b)),\,y-J(b)\},\qquad j\ge1/m .
\end{equation}
Consequently
\begin{equation}\label{eq:minusR}
 \begin{gathered}
 1-2bm^2\le R_-\le\en(b)\le Z_*:=\exp\big(-[(J(b)-y)_+]^2/b\big),\\
 (R_-)_y\le 2m(1-R_-).
 \end{gathered}
\end{equation}
Here $x_+=\max(x,0)$. Use $j(b)=y-J(b)+\int j^{-1}>0$ and
Cauchy--Schwarz for the exponential. The derivative bound follows from
$h_y=h(g-2\en/j)$.

We will also need a bound independent of the length of the terminal
interval. Set
\begin{equation}\label{eq:mstar}
 c_*=2\sqrt y+2,\qquad
 M_*=\min\big\{\max(1/y,p(b)),\,1/y+p(c_*)+1\big\}.
\end{equation}
For $H\ge6$,
\begin{equation}\label{eq:capstar}
 g(b)\le 2M_*,\qquad h\le M_*^2,\qquad R_-\ge1-2bM_*^2 .
\end{equation}
Indeed $1/j(s)\le\max(1/y,p(s))$. Integrating
$g'=2(-\en')/j$ proves the first estimate with the first choice in
\eqref{eq:mstar}. For $s\ge c_*$, $J(s)-y\ge s^2/4$ and hence
$\en(s)\le e^{-s^3/16}$. In fact
$y=(c_*-2)^2/4$, so $J(s)-y\ge s^2/4+s-1$ and
\[
 \en(s)\le\exp(-s^3/16-s^2/4)\quad(s\ge c_*\ge2).
\]
It follows that $p(s)\sqrt{\en(s)}\le p(c_*)+1$ for $s\ge c_*$.
For example, $p(s)/p(c_*)\le(s/c_*)^2$ and
$(s/2)^2e^{-s^3/32-s^2/8}\le1$ for $s\ge2$.
To prove the bound on $g$ with the second choice, integrate by parts
against $-\en'$ using $1/j(s)\le 1/y+p(\max(s,c_*))$.
The remaining integral is bounded by
\[
 \int_2^\infty(1+s/3)e^{-s^3/16-s^2/4}\dd s
 \le e^{-3/2}\int_0^\infty(5/3+u/3)e^{-7u/4}\dd u<1 .
\]
These estimates give \eqref{eq:capstar} also when $b<c_*$.

\subsection{A second derivative comparison}
At a multiple zero we must compare two terms that agree to first
order. For a positive function $Z=Z(r)$ let
\[
 \beta[Z]=Z'/Z,\qquad \Sf[Z]=Z''/Z-\tfrac32\beta[Z]^2.
\]
Thus $\Sf[Z]$ is the Schwarzian derivative of any primitive of $Z$.
For real numbers $C,S$ use the linear expression
\begin{equation}\label{eq:Q}
 \Qf_{C,S}[Z]=Z''-3CZ'+(\tfrac32 C^2-S)Z
           =Z\{\Sf[Z]-S+\tfrac32(\beta[Z]-C)^2\}.
\end{equation}
For $y'=Z>0$ and a positive function $R(y)$,
\begin{equation}\label{eq:chain}
 \Sf[ZR(y)]=\Sf[Z]+Z^2
       \left(\frac{R_{yy}}R-\frac32\frac{R_y^2}{R^2}\right).
\end{equation}
These identities follow by differentiation. At a comparison point suppose $E=cN>0$ and $E'=cN'$ for
a constant $c>0$. The logarithmic derivatives agree there, so
\begin{equation}\label{eq:diffscale}
              (E-cN)''=E\big(\Sf[E]-\Sf[N]\big).
\end{equation}
On the positive set of an entrance function the last parenthesis in
\eqref{eq:chain} is strictly negative by Lemma~\ref{lem:convex}.
We exploit this sign for a lower contact. For an upper contact we
will bound the same parenthesis from below.

\section{The lower contact}\label{sec:lower}
We prove $D_b<0$ and $D_{rr}<0$ at a lower multiple zero in
\eqref{eq:window}. Since $r>0$, we use the section $v=0$.
Denote the logarithmic derivatives and Schwarzians
of the two variations at the section by
\[
 B_1=\beta[X],\quad C_1=\beta[Y],\quad S_1=\Sf[X],\quad S_2=\Sf[Y].
\]
At this fixed section $a_r=X$ and $y_r=Y$.
Set $N=U-2bX R_+$ and $M=N/(2bY)$.
From \eqref{eq:split},
\[
 \sqrt b\,D=Y(R_- - M).
\]
At $D=D_r=0$ of lower type, write $\gamma=(R_-)_y$. Then
\begin{equation}\label{eq:lowerconstraint}
 \begin{gathered}
 0<M=R_-<1,\qquad 0<\gamma=\frac{N_r-C_1N}{2bY^2},\\
 N_r-C_1N=V-C_1U-2bX\big((B_1-C_1)R_++X(R_+)_a\big).
 \end{gathered}
\end{equation}
In particular $N>0$. It suffices to verify the next two inequalities
on any set containing the possible contacts. We use
\eqref{eq:lowerconstraint} and the entrance bounds to restrict that set.

\begin{lemma}[Lower contact test]\label{lem:negcert}
Assume \eqref{eq:window}, \eqref{eq:ywindow}, \eqref{eq:yarea} and
$r(1-r/H)<8$ when $r\le H$. For any lower multiple zero,
\begin{equation}\label{eq:negtest}
 \frac12 y\gamma>M+\frac{15X}{2Y},\qquad
 N\,\Qf_{C_0,S_2}[N]>\tfrac32 (N_r-C_0N)^2
\end{equation}
for a real $C_0$ which may be chosen separately on each enclosing
interval.
\end{lemma}

\begin{proof}[Finite verification]
We use \file{proof/negative.cpp} and the propagation described in
Section~\ref{sec:cert}. The outer ranges are $99/16\le H\le48$ and
$-38\le\lambda\le3$. On each leaf we first exclude parameters
that violate the hypotheses. By \eqref{eq:minusR} and
\eqref{eq:lowerconstraint} all remaining candidates must satisfy
\begin{align*}
 &Y>Xa/\sqrt{a^2+2b},\qquad U<2b(X+Y),\\
 & M\in[1-2bm^2,1]\cap(0,1),\qquad
 \sqrt{2/b}\, M^{5/8}(1-M)^{3/2}\le\gamma\le2m(1-M).
\end{align*}
The first inequality uses $Y_e>X_e$ and the unforced comparison
for the upper branch. The lower bound for $\gamma$ is \eqref{eq:holder}.
We use $0\le R_+\le1$, $0\le X(R_+)_a\le e_0=2X/a$ in
\eqref{eq:lowerconstraint} and intersect the enclosure of $N$ with
that of $2bYM$. Taking $C_0$ to be the midpoint of the interval
computed for $C_1$, we evaluate the second test using
\begin{align*}
 \Qf_{C_0,S_2}[N]
 &=W-3C_0 V+(\tfrac32C_0^2-S_2)U\\
 &\quad-2bX\big[(S_1+\tfrac32(B_1-C_0)^2-S_2)R_+\\
 &\qquad\quad+3(B_1-C_0)X(R_+)_a+X^2(R_+)_{aa}\big].
\end{align*}
The last term inside brackets belongs to $[-8e_0^2,8e_0^2]$.
To enclose $N_r-C_0N$, intersect the enclosure of $N_r-C_1N$
in \eqref{eq:lowerconstraint} with that of $2bY^2\gamma$ before
adding $(C_1-C_0)N$.
The 97,666 outer leaves of \file{negative.tree} all discard the
candidate or verify both tests. Subdivision in $b$ concerns algebraic
bounds and the weights in \eqref{eq:prefix} only.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fold} for the lower contact]
Since $U_b\ge0$, we have $bM_b\ge-M-15X/(2Y)$ by \eqref{eq:plusR}.
By Lemma~\ref{lem:tail}(1) and the first test,
$b(R_-)_b\le-y\gamma/2<bM_b$. Thus $D_b<0$.

For the curvature, the second test in \eqref{eq:negtest} is equivalent
to $\Sf[N]>S_2$, while $\Sf[Y R_-]<S_2$ by \eqref{eq:chain}. At a multiple zero
$Y R_-$ and $N/(2b)$ have the same value and first derivative.
Since $b$ is fixed in these derivatives, \eqref{eq:diffscale}
with $c=1/(2b)$ gives
$\sqrt b\,D_{rr}=YR_-(\Sf[YR_-]-\Sf[N])<0$.
\end{proof}

\section{The upper contact}\label{sec:upper}
Near the second root the upper variation can be exponentially small.
We can still estimate its logarithmic derivatives at a fixed section.
We first treat turns near the first root and then use these derivatives
to compare the two contributions according to the distance of the axis.

\subsection{Turns near the first root}
In \eqref{eq:window} we use the left root as origin for $r\le4$ and
for $4<r\le8$ with $H-r>8$. On $H-r=8$ we have $\lambda=-8$ and
$q(r)-4=4(r-8)/(r+8)$. Thus \eqref{eq:boxup} holds on this boundary
exactly for $4<r<8$. On the part with $r\ge8$ we have $q(r)\ge4$,
so Proposition~\ref{prop:boundary}(3) excludes upper multiple zeros.

A section at $v=-c$ has $d=b-c$. In the formulas of this
subsection $a,y,X,Y,B_1,C_1$ are taken at this section, and $U,V$
use $T_0=r+c$. The new positive forcing is $p(c+s)$.

\begin{lemma}[Left section test]\label{lem:left}
There is no upper multiple zero in \eqref{eq:window} with $-4\le r\le4$
or with $4<r\le8$ and $H-r>8$.
\end{lemma}

\begin{proof}
We can discard $q(r)\ge4$ for $0\le r\le H$.
The rows below specify the outer boxes in \file{proof/left.cpp}.
At $r=4$ the closed leaves approaching from below include the endpoint.
The last column bounds $1/d$ for $c>0$, and bounds $b$ for $c=0$.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$r$&$H$&$c$&upper bound\\ \midrule
$[-4,-2]$&$[99/16,48]$&6&1\\
$[-2,2]$&$[99/16,10]$&$7/2$&8\\
$[-2,3/2]$&$[10,13]$&$13/4$&8\\
$[-2,3/2]$&$[13,48]$&4&4\\
$[3/2,2]$&$[10,48]$&$11/2$&2\\
$[2,9/4]$&$[99/16,48]$&0&5\\
$[2,9/4]$&$[99/16,48]$&$9/2$&2\\
$[9/4,8]$&$[99/16,48]$&0&9\\
$[9/4,8]$&$[99/16,48]$&8&1\\ \bottomrule
\end{tabular}
\end{center}
We check coverage row by row. On the first row $b>H/2-2r$,
and on the second $b>29/8$ by \eqref{eq:window}. On the third
and fourth rows either
$r<3b/13$, which gives $b>13H/38$, or $b>H-2r\ge H-3$ by
Proposition~\ref{prop:boundary}. On the fifth row the alternatives
give $b>13r/3\ge13/2$ or $b>H-4\ge6$. The last two pairs cover the
whole half-line $b\ge2$.

\step{Section at the root}
When $c=0$, the test gives $U_+/(2b)>X$ for $2\le b\le b_{\max}$.
For each step in the integral, the minimum of
$\sqrt b/[2(b+T_0-t)^{3/2}]$ in $b$ is at one of the two endpoints,
as follows by differentiation. This test contradicts $D_+>0$.

\step{Section to the left of the root}
When $c>0$, let $p_c=p(c)$, $M=\max(p_c,1/y)$ and
$m=\min(p_c,1/y)$. We use the bounds
\[
 J_k^-=\frac{2M^k}{m^2-2k/c}\quad(k=2,3).
\]
The test requires $m^2>6/c$. On the lower branch,
$m\le1/j\le M(1+s/c)^2$ by constant barriers up to each $s$.
Thus $\en\le e^{-m^2s}$ and $\int_0^d K_d\en j^{-k}\le J_k^-$.
On the upper branch, $j\ge a+p_cs$ gives bounds $2/(p_ca)$
and $1/(p_ca^2)$ for these integrals with $k=2,3$.
Consequently, with $R_-\in[1-J_2^-,1]$, form
\[
 L_0=X(1-2/(p_ca))+YR_-,\qquad
 M_0=2X^2/(p_ca^2)+2Y^2J_3^-+Y(C_1-B_1)R_- .
\]
The first quantity bounds $X R_++Y R_-$ from below and the second
bounds its $r$ derivative minus $B_1$ times its value from above.
The latter follows by differentiating \eqref{eq:R} and discarding
$-\int K_d h g$. The finite checks give $L_0>0$ and at least one of
\begin{equation}\label{eq:leftcheck}
 L_0>U/(2d),\qquad X+Y<U/(2d),\qquad
 V>\big(B_1+(M_0/L_0)_+\big)U .
\end{equation}
In the last case \eqref{eq:split} gives $D_r<0$ whenever $D=0$.
The other cases exclude a zero. The nine rows together have 11,668
outer leaves, certified by \file{left.tree} using Section~\ref{sec:cert}.
\end{proof}

\subsection{Return to the section at the first root}
If $r>4$ and $H-r>8$, then $r\ge8$ would give $q(r)\ge4$.
Consequently Lemma~\ref{lem:left} and Proposition~\ref{prop:boundary}
leave, apart from the exterior treated in Section~\ref{sec:outer},
only
\begin{equation}\label{eq:boxup}
 4<r,\qquad -8\le\lambda\le4,\qquad
 q(r)<4\ \text{if } r\le H .
\end{equation}
We return to the section $v=0$ and write $n=1+r$, $\Delta=B_1-C_1$.
We derive the tests for \eqref{eq:boxup} here and verify them
together at the end of this section.

First let $b\le20n$. At an upper contact, one must have
\begin{align}
 &U_+<2bX,\quad U<2b(X+Y),\quad U\le2b(X+YZ_*),\notag\\
 &\frac{U/(2b)-YZ_*}{X}\le R_+\le
     \frac{U/(2b)+2bYM_*^2}{X},\qquad 0<R_+<1.\label{eq:medineq}
\end{align}
These follow from \eqref{eq:split}, \eqref{eq:minusR} and
\eqref{eq:capstar}. A further lower bound on $R_+$ is
\eqref{eq:shortplus} with $l=2$. For $\Delta\ge2M_*Y$,
\begin{equation}\label{eq:medium}
 2b\sqrt b\,D_r\ \ge\
 B_1U-V+2b\left[X^2\sqrt{2/b}\,R_+^{5/8}(1-R_+)^{3/2}
                    -Y\Delta Z_*\right].
\end{equation}
Indeed, we differentiate \eqref{eq:split} and subtract $B_1$ times
the same identity at the zero. We then use
\eqref{eq:holder} on the upper branch and
\[
 Y(R_-)_y-\Delta R_-\ge (Yg(b)-\Delta)R_-\ge-\Delta Z_*
\]
on the lower branch, which works for both signs of $R_-$.
The first test on the remaining candidates is strict positivity of
the right hand side of \eqref{eq:medium}.

\subsection{The distant axis}
For $b\ge20n$ we choose $c=8n$ at the point of evaluation.
We hold the section $v=-c$ fixed during differentiation, so
no term in $c'$ occurs. Define
\begin{equation}\label{eq:EY}
 \begin{aligned}
 E&=X R_+,\qquad N=U+Y I-\mathcal B,\\
 I&=\int_0^c (1-s/b)^{-3/2}\en_-(s)\dd s,\\
 \mathcal B&=2b\sqrt{\frac{b}{b-c}}\,Y\en_-(c)R_{-,c}.
 \end{aligned}
\end{equation}
The last entrance function starts at $v=-c$ and ends at the axis.
Splitting the lower branch alone at the second section gives
\begin{equation}\label{eq:farG}
 \sqrt b\,D=E-N/(2b).
\end{equation}
All derivatives of $I$ below are with respect to $y$.

\begin{lemma}\label{lem:I}
Let $b\ge20n$. Then $I_{yy}\le0$ and $I_y>0$. For $0<t\le 3b/8$
with $t<c$ and $y>J(t)$ set $\eta=(1-t/b)^{-3/2}$. Then
\begin{align}
 t\left(1-\frac{t}{y(y-J(t))}\right)&\le I
         \le\eta\left(t+\frac{y}{p(t)}\right),\label{eq:Ibd}\\
 I_y&\le\eta\left(\frac{t^2}{(y-J(t))^3}+\frac1{p(t)}\right).
 \label{eq:Iybd}
\end{align}
\end{lemma}

\begin{proof}
For $w=(1-s/b)^{-3/2}$ one has
$w'/w=3/(2(b-s))\le1/s\le p'/p$ up to $c$, since $c\le2b/5$.
Lemma~\ref{lem:tail}(2) gives the curvature. Up to $t$,
$j\ge y-sJ(t)/t$, by convexity of $J$. Hence
$\int_0^t j^{-2}\le t/[y(y-J(t))]$, giving the lower bound.
On the same interval $\en\le1$ and
$\en_y\le 2s/(y-J(t))^3$. On the remaining interval, bound $w/p$
by its value at $t$ and use
\[
 \int_0^c p\en\dd s=y-j(c)\en(c)\le y,\quad
 \int_0^c p\en_y\dd s=1-\en(c)^2-j(c)\en_y(c)\le1 .
\]
These identities follow from $(j\en)'=-p\en$.
\end{proof}

We also need the sign of the derivative with respect to the axis
position and an estimate for the error. In Appendix~\ref{app:support},
Lemma~\ref{lem:remote}, we prove both by scalar barriers.
Under \eqref{eq:window} and \eqref{eq:boxup}, if $b\ge20n$ and $D=0$,
then $D_b>0$ and
\begin{equation}\label{eq:tiny}
 |\mathcal B|+|\mathcal B_r|+|\mathcal B_{rr}|<10^{-50}.
\end{equation}
This is an estimate for a finite axis distance. Sending the axis to
infinity before differentiating would lose a term in the zero equation.

By Lemma~\ref{lem:plusR}, when $a\ge1/2$ and $b\ge79$,
\[
 B_1\le\beta[E]\le B_1+e_1,\qquad \Sf[E]\ge S_*,
\]
where $e_1=16X/a$ and $S_*=S_1-640(X/a)^2$.
Here \eqref{eq:chain} gives the last estimate. For the comparison at a multiple zero, define
\begin{align}
 L_1&=V-(B_1+e_1)U+(-\Delta-e_1)YI,\notag\\
 L_2&=V-B_1U-\Delta YI+Y^2 I_y,\notag\\
 L_3&=W-3C_1V+(\tfrac32 C_1^2-S_*)U+(S_2-S_*)YI .
 \label{eq:triple}
\end{align}
Up to errors of absolute value at most $10^{-10}$,
$L_1$ bounds $N_r-\beta[E]N$ from below, $L_2$ bounds it from above
and $L_3$ bounds $\Qf_{C_1,S_*}[N]$ from above.
For the first two bounds expand $(Y I)'=C_1Y I+Y^2 I_y$.
For the third, cancellation of the terms in $I_y$ gives
\[
 \Qf_{C_1,S_*}[YI]=(S_2-S_*)Y I+Y^3 I_{yy}.
\]
The last term is nonpositive by Lemma~\ref{lem:I}. For the error we use $|C_1|+|B_1|+e_1\le10^{12}$ and $|S_*|\le10^{25}$
from Lemma~\ref{lem:remote}. We can now state the tests for the
two ranges of axis distances.

\begin{lemma}[Upper contact test]\label{lem:poscert}
Under \eqref{eq:window}, \eqref{eq:boxup} and $z>1/2$, the following
statements hold at an upper contact.
\begin{enumerate}
\item If $b\le20n$, $\Delta\ge 2M_*Y$ and the right hand side of
\eqref{eq:medium} is positive.
\item If $b\ge20n$, $a,y>1/2$ and at least one of
$L_1>10^{-10}$, $L_2<-10^{-10}$, $L_3<-10^{-10}$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}[Finite verification]
The 6,611 outer leaves of \file{proof/positive.tree} cover
$99/16\le H\le48$, $-8\le\lambda\le4$ before exclusions.
Use $z>1/2$ in the form $r+b/2>H/4$.

\noindent\textbf{(1)} The check in \file{proof/positive.cpp} uses
\eqref{eq:medineq} and \eqref{eq:shortplus} to discard impossible
contacts. It first tries \eqref{eq:medium} without its positive
entrance term.

\noindent\textbf{(2)} The weights use $1/b\in[0,1/(20n)]$. In addition to
\eqref{eq:triple} the test can discard
$X/8>(U+YI+10^{-10})/(2b)$ by \eqref{eq:farG}.
We start with $I\le18n$ and $I_y\le10^{12}$, since
$w\le(5/3)^{3/2}$ and $g\le2\max(1/y,p(c))$ up to $c$.
We intersect these bounds with \eqref{eq:Ibd}--\eqref{eq:Iybd} for
admissible values $t=i\sqrt y/8$, $4\le i\le11$. These satisfy $t<c$ since
$y\le\sqrt{2r}+r^2/2\le n^2$ by comparison with the unforced velocity
and integration of the positive part of the force. The algorithm
for the contributions before the section is in Section~\ref{sec:cert}.
\end{proof}

\begin{proof}[Conclusion for \eqref{eq:boxup}]
Lemma~\ref{lem:poscert}(1) and \eqref{eq:medium} give $D_r>0$
at an upper contact for $b\le20n$. At a multiple zero with $b\ge20n$,
$N_r-\beta[E]N=0$, so the first two alternatives of
Lemma~\ref{lem:poscert}(2) are impossible. Thus $L_3<-10^{-10}$
and hence $\Sf[N]<S_*\le\Sf[E]$ by \eqref{eq:Q}.
Applying \eqref{eq:diffscale} to \eqref{eq:farG} with factor $1/(2b)$,
we obtain $D_{rr}>0$. Lemma~\ref{lem:remote} gives $D_b>0$.
\end{proof}

\section{The exterior of the second root}\label{sec:outer}
For turns beyond the second root we choose a section halfway back
to that root. The increase in the logarithmic derivative after this
section allows us to treat the remaining amplitudes analytically,
even near the large outer orbit.

\begin{lemma}\label{lem:outer}
For $H\ge6$, $b\ge1$, any upper contact with $\lambda\ge4$ satisfies
$D_r>0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:endpoints} we may impose $r<2H+8$. Thus
$4\le\lambda<H+8$, $n=1+r$ and
$d=b+H+\lambda/2\ge\lambda$. Set $t_0=\lambda/2$, keeping the
corresponding spatial section fixed when differentiating.
Subscript zero denotes a value at $t_0$, and
$B_1=\beta[X_0]$, $C_1=\beta[Y_0]$ in this proof.

\step{Initial segment}
Throughout this segment $P(r-t)\ge\lambda/2$ and $0<P'(r-t)\le6$.
We need the following bounds.
\begin{equation}\label{eq:out1}
 \begin{gathered}
 X_0\ge5\lambda/6,\qquad a_0\ge3\lambda^2/8,\qquad
 Y_0\le\lambda e^{1-7\lambda^3/24},\\
 X(t)/X_0\le1+2/(\lambda\sqrt{2t}),\qquad
 Y(t)\le1/\sqrt{2t}\qquad(0<t\le t_0).
 \end{gathered}
\end{equation}
Indeed, $a$ is at least $\sqrt{2t}$. The difference $X-a_t$
satisfies the linear variational equation with additional source $P'$,
and its ratio to $X$ tends to zero at the turn. Thus
\[
 X_0\ge\lambda/2+\int_0^{t_0}\sqrt{t/t_0}\dd t=5\lambda/6.
\]
Integrating the forcing gives the estimate on $a_0$. For $Y_0$, use
$f\le1/P(r-t)$ and integrate from $1/\lambda^2$ to $t_0$,
as in Lemma~\ref{lem:window}. The ratio estimate follows by comparison
with the constant forcing $\lambda/2$ from zero. The constant-force
variation is the time derivative of its velocity.

Write $n_i(t)=\partial_r\log Z_i(t)|_t$, where $Z_i=X,Y$. The
fixed-time velocity derivative $v_i$ solves
$v_i'=\sigma_i P'-v_i/j_i^2$, $v_i(0)=0$, and
$n_i'=2v_i/j_i^3$. Hence $n_+\ge0$ is increasing and $n_-\le0$
on this segment. Since $B_1=n_+(t_0)-1/a_0^2$,
\begin{equation}\label{eq:out2}
 \frac{U}{X_0}\le\lambda/2+3.2/\sqrt\lambda,\qquad
 \frac{V-B_1 U}{X_0}\le1+Y_0/X_0+U/(X_0a_0^2)<1.11.
\end{equation}
Here we differentiated \eqref{eq:prefix} at fixed $t$ and included the
upper limit. The derivative of the weight is nonpositive. Moreover
\begin{equation}\label{eq:out3}
 \lambda^2-1\le B_1-C_1\le 16\lambda^2 .
\end{equation}
For clarity, $0\le n_+(t_0)\le6\sqrt{\lambda}$ follows by integrating
$2(6t)/(2t)^{3/2}$. Formula \eqref{eq:schwform} below gives
\[
 C_1=-P(r)^2-\int_0^{t_0} P'(r-t)Y(t)\dd t
             -(P(r-t_0)+1/f_0)Y_0 .
\]
The bounds follow from $P(r)\le(1+1+8/6)\lambda$,
$1/f_0\le P(r)+1/\sqrt\lambda$ by comparison with constant forcing,
and \eqref{eq:out1}.

\step{Reduction to entrance derivatives}
Write $\Delta=B_1-C_1$ and put
\[
 \mathcal L_-=\frac{2d}{X_0}
       \left(Y_0^2(R_-)_y-\Delta Y_0R_-\right).
\]
By \eqref{eq:split} we have at the zero
\begin{equation}\label{eq:out4}
 \frac{2d\sqrt d}{X_0}D_r=
       2dX_0(R_+)_a+\mathcal L_--(V-B_1U)/X_0.
\end{equation}
For both ranges of axis distances we shall prove
$\mathcal L_->-.04$ and $2dX_0(R_+)_a>1.4$. In either range
$R_+> U_+/(2dX_0)\ge1-\sqrt{d/L}$ because $D_+>0$.

For later use, when $H\ge48$ and $H\ge4\lambda$ the net opposing
area up to $v=0$ is at least
\[
 H^2/6-\lambda^2/2-\lambda^3/(3H)\ge H^2/6-7\lambda^2/12>H^2/8 .
\]
Since $D_+>0$, \eqref{eq:pressure} gives $L>H^4/192$ and thus
$b>20n$, using $r\le5H/4$.

\step{Moderate axis distance}
Suppose $b\le20n$. On the tail from $t_0$ put $z_-=Y(t)/Y_0$,
$h_-=z_-/f^2$. We bound $h_-\le M^2$. If $H\le48$, use $M=400$.
Up to $v=0$ one has $1/f\le P(r)+1/\sqrt\lambda$ by constant
comparison. At $v=0$ the speed $y$ is at least $\sqrt{2H}$
and at most $\sqrt{2r}+H^2/6<400$.
Equations~\eqref{eq:mstar}--\eqref{eq:capstar} apply with
$c_*\le42$, $p(c_*)\le42+42^2/6$ and initial variation at most one.
In this case $d<2200$, $d/\lambda\le320$.
For $H>48$ we must have $H<4\lambda$, hence $\lambda>12$.
Here $d\le110\lambda$ and $|v|\le110\lambda$ on the full interval.
Take $M=1000\lambda^2$ by constant comparison from zero.

Now $g_-(d)\le2M\int_0^d(-z_-')/\sqrt{z_-}\dd s\le4M$,
where $s=t-t_0$. Since $4M Y_0<\Delta$, \eqref{eq:order} gives
\[
      \mathcal L_-\ge-2d\Delta Y_e/X_0>-.04 .
\]
Also $\int h_-\le1$ and $h_-\le M^2$ give
$\int K_d h_-\le2M\sqrt d$ by placing the mass at the right end.
Consequently $|Y_0 R_-/X_0|<.0011$.
For both numerical bounds we evaluate \eqref{eq:out1}--\eqref{eq:out3}
at $\lambda=4,12$ in the respective cases, since
$\lambda^j e^{1-7\lambda^3/24}$ decreases for $0\le j\le6$ here.
In \eqref{eq:prefix} we integrate the constant $X_0$ exactly and
apply \eqref{eq:out1} to the excess. This gives
\[
 1-\sqrt{d/L}<R_+\le
 1-\sqrt{d/L}+\frac{1.6}{d\sqrt\lambda}+0.0011.
\]
Writing $k=d/\lambda$, we have $1\le k\le320$ and
$1-\sqrt{d/L}\ge0.18/k$. Also $1-R_+>0.60$.
Use \eqref{eq:holder} to obtain
\[
 2dX_0(R_+)_a\ge
 2\sqrt2\,\frac56\lambda^{3/2}(0.18)^{5/8}(0.60)^{3/2}k^{-1/8}
 >1.4 .
\]

\step{Large axis distance}
Suppose $b\ge20n$ and let $T_1=r+8n$, $d_1=b-8n$. We hold the
second section at $-8n$ fixed in all derivatives. As in
\eqref{eq:EY}, we split only the lower branch at this section. With
\[
 I_-=\int_{t_0}^{T_1}\left(\frac{d}{L-t}\right)^{3/2}Y(t)\dd t,
 \quad B_-=2d\sqrt{d/d_1}\,Y(T_1)R_{-,8n},
\]
we have $2dY_0R_-=B_--I_-$.
Here $d/d_1<2$ and $d<2b$. By \eqref{eq:tinyuniv} the absolute
contribution of $(B_-'-B_1 B_-)/X_0$ is less than $10^{-20}$,
using $|B_1|\le6\sqrt\lambda+1$ and $\lambda<n$.
In the derivative of $I_-$ both endpoints and the weight are fixed
in space. The integrand multiplier in $I_-'-B_1 I_-$ is
$-\Delta+Y_0g_-$ by \eqref{eq:fixed}. Up to $v=-H/4$,
$1/f\le4\lambda$ by comparison up to the right root, increase of
$f$ between the roots and the integrated lower bound
$(5H/4)^2/12$ between $0$ and $-H/4$. Thus
$g_-\le8\lambda$ so far, and $8\lambda Y_0<\Delta$.

Thereafter $P\ge5H/16$ and is increasing along the trajectory.
For a new entrance variation $\en$ and its logarithmic derivative
$g$ on this part, $(f\en)'=-P\en$ gives
$\int_s^{s_{\rm end}}\en\le16 f(s)\en(s)/(5H)$.
Reversing the integrals for $g$ shows that
\begin{equation}\label{eq:restart}
             \int\en g\le\frac{32}{5H}\int\en^2/f^2\le16/(5H).
\end{equation}
The initial multiplier of $\en$ and the multiplier of the new
increment of $g_-$ are both at most one. The weight is less than
three. Hence $I_-'-B_1 I_-\le48Y_0^2/(5H)$, which proves
$\mathcal L_->-.04$ in this case as well.

We next estimate the decrease of the upper variation. By
Lemma~\ref{lem:remote}, the sum of the two entrance terms in
\eqref{eq:split} at the second section is at least $0.95X(T_1)$.
For $t\ge r+2$ up to $T_1$ we have
$X(t)\le e^{1/6} X(T_1)$ by $a(r+s)\ge s^2/2$.
The zero equation there therefore gives
\[
 1.9(12n)X(T_1)
 \le X_0(r+2+2/\sqrt\lambda)+\sqrt\lambda+T_1Y_0
                       +8n e^{1/6}X(T_1).
\]
Since $n\ge11$, it follows that $X(r+2)<0.13X_0$.
If $H\le48$ or $H<4\lambda$, the fall to $.13X_0$ takes place
within $13\lambda$ of $t_0$. In the other case it occurs by $4\lambda$.
Indeed $a(\lambda)\le\sqrt{2\lambda}+\lambda^2/2+\lambda^3/(3H)$
and $a(\lambda+2)\le a(\lambda)+2$. As long as $a>1$ for
$u=t-\lambda\in[2,2\lambda]$, its derivative is at most
$1-\gamma u$ with $\gamma=2/3$ for $\lambda\le8$ and $\gamma=1/2$
otherwise, since in the first case $H\ge6\lambda$. The bound
\[
 \sqrt{2\lambda}+\eta\lambda^2+2+
              \int_2^{2\lambda}(1-\gamma u)\dd u<1
\]
holds with $\eta=5/9,7/12$ respectively, by evaluation at $4,8$
and differentiation. Thus $a\le1$ by $u=2\lambda$ and up to
$3\lambda$ by comparison, so $X(4\lambda)\le e^{-\lambda}X_0$.

Let $z_+=X/X_0$ from $t_0$ onwards. We apply H\"older's inequality to
$\int z_+/a^2$ up to the first time the ratio reaches $.13$.
Since $\int z_+\le13\lambda$ on this interval,
\[
                 g_+(d)\ge2(.87)^{3/2}/\sqrt{13\lambda}.
\]
As $2d(1-\sqrt{d/L})\ge0.98\,t_0$ for $d\ge20n$, we obtain
\[
 2dX_0(R_+)_a\ge 2dX_0g_+(d)R_+
       \ge0.98\,\frac{\lambda}{2}\frac{5\lambda}{6}
                  \frac{2(0.87)^{3/2}}{\sqrt{13\lambda}}>1.4 .
\]
Substituting both estimates into \eqref{eq:out4} proves the assertion.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:fold}]
Section~\ref{sec:lower} gives the assertion for the lower contact.
For the upper contact, Lemma~\ref{lem:left}, the exclusion
$q(r)\ge4$ in Proposition~\ref{prop:boundary}, \eqref{eq:boxup} and
Lemma~\ref{lem:outer} cover the entire range in Lemma~\ref{lem:window}.
Only the distant axis case of Section~\ref{sec:upper} allows a
multiple zero. Both derivatives there are positive.
\end{proof}

\section{Enclosing the section data}\label{sec:cert}
In Lemmas~\ref{lem:negcert}, \ref{lem:left} and~\ref{lem:poscert}
we use the same flow calculation for different positions of the axis.
On each outer box we first enclose the flow to a fixed section. We
then vary the weights, enclosing each weight over a whole integration step.

\subsection{Regularization and differentiation}
The choice of test determines the origin of the local coordinate $w$
and the section $w_{\rm cut}$. In these coordinates $P(w)=\eta w+h w^2$,
$h=1/H$. With turn $x$ and $T_0=x-w_{\rm cut}$ the choices are
\[
\begin{array}{lccccc}
 &w&\eta&x&w_{\rm cut}&T_0\\ \hline
 \text{Lemma~\ref{lem:left}} &v&-1&r&-c&r+c\\
 \text{Lemmas~\ref{lem:negcert}, \ref{lem:poscert}}
     &v-H&1&\lambda&-H&\lambda+H
\end{array}
\]
Set $C=\sqrt{2T_0}$,
$t=T_0 q^2$, $0\le q\le1$, and $w=x-t$.
For one sign $\sigma=\pm1$ define
\[
 j=CqF,\quad Z=e^m/(Cq),\quad k=\sigma C,\quad
 V_0=F_x/(kq),\quad H_0=F_{xx}/(kq).
\]
Here we differentiate in $x$ at fixed $t$, using $T_0$ only as a
numerical scale. We recover the derivative at a fixed spatial
section below. With primes for $q$ derivatives and $p=P(w)$, we get
\begin{equation}\label{eq:field}
 \begin{aligned}
 qF'&=1/F-F+kqp,& qm'&=1-F^{-2},\\
 qV_0'&=P'(w)-(2+F^{-2})V_0,& m_x'&=2kV_0/F^3,\\
 qH_0'&=2h+2kqV_0^2/F^3-(2+F^{-2})H_0,&
 m_{xx}'&=2kH_0/F^3-6k^2qV_0^2/F^4.
 \end{aligned}
\end{equation}
The equations follow by substitution and two differentiations of
the first row. The initial values of $F,V_0,H_0$ are
$1,P'(x)/3,2h/3$, while $m,m_x,m_{xx}$ start at zero.
On the initial step use $D_0=(F-1)/(kq)$, satisfying
$qD_0'=p-(2+1/F)D_0$ with initial value $P(x)/3$, and
$m'=k D_0(1/F+1/F^2)$. For the cut at $-H$, $hT_0=1+hx$, so the checker
intersects the quadratic evaluation with $P(w)=w(1+hx)(1-q^2)$.
For a general right cut at $-c$, as in Section~\ref{sec:wide},
the factorization is $P(w)=w[1+hx-h(x+c)q^2]$. In the three contact tests $|p|\le20$, $T_0\le52$ on
the portions propagated. In the left chart $-8\le w\le8$ and
in the right chart $-H\le w\le4$. Thus $m\le7$ follows from
$Z\le20+1/\sqrt{2t}$.

At fixed spatial position write $\beta=Z_x/Z$ and
$\dot\beta=\partial_x\beta$. Since $dt/dx=1$ at that position,
\begin{equation}\label{eq:fixed}
 \beta=m_x-1/j^2,\qquad
 \dot\beta=m_{xx}+2(kCq^2 V_0+Z)/j^3,\qquad
 \Sf[Z]=\dot\beta-\beta^2/2 .
\end{equation}
For $q\ge1/2$ the checker also uses
$\beta_t=2Z/j^3$ and $\dot\beta_t=2Z(\beta-3Z/j)/j^3$
along successive fixed sections. These follow by differentiating
$Z_t=-Z/j^2$ with respect to the turn at fixed spatial argument.

\subsection{A second expression for the derivatives}
For quadratic $P$ we can also compute the derivatives from the scalar
equation for the orbit. Denote $P(x)$ by $p_0$. Then
\begin{equation}\label{eq:schwform}
\begin{aligned}
 \beta={}&-p_0^2+\sigma\int_0^t P'(x-s)Z(s)\dd s
             +(\sigma p-1/j)Z,\\
 \Sf[Z]={}&-\tfrac12p_0^4-3p_0P'(x)+
                   2\sigma h\int_0^t j(s)Z(s)^2\dd s\\
 &+\big(\tfrac12p^2-\sigma p/j+3/(2j^2)+\sigma jP'(w)\big)Z^2 .
\end{aligned}
\end{equation}
To verify these identities, let $A'=P$ and consider the scalar
equation $v_Y=A(v)-Y$ with $v(A(x),x)=x$.
Put $M=v_x$ at fixed $Y$. Then $M_Y=PM$ and at $Y=A(x)$
\[
 M=1,\quad M_x=-p_0^2,\quad M_{xx}=p_0^4-3p_0P'(x).
\]
These values follow by differentiating the identity at $A(x)$ three
times. Moreover $(M_x/M)_Y=P'M$ and
$(\Sf[M])_Y=2hM^2$. For the fixed section $v(e(x),x)=w$ let
$W_0=A(w)-e=-\sigma j$. We have $M=-W_0e'$, $v_{YY}=PW_0-1$.
Two further derivatives of the section equation give
\begin{align*}
 e''/e'&=M_x/M+(P+1/W_0)e',\\
 e'''/e'-\tfrac32(e''/e')^2
   &=\Sf[M]+(P^2/2+P/W_0+3/(2W_0^2)-W_0 P')(e')^2.
\end{align*}
Using $e'=\sigma Z$, $M=jZ$ and $dY=\sigma\dd t/j$ gives
\eqref{eq:schwform}. The two integration measures in the $q$ coordinate
are $Z\dd t=C e^m\dd q$ and $jZ^2\dd t=C F e^{2m}\dd q$.
The last integral in \eqref{eq:schwform} accounts for the cubic
primitive. A fractional linear transfer would omit this source.

\subsection{Integration before the section}\label{sec:jump}
To differentiate the integral before the section we use a different
coordinate on each of two subintervals. Let $\nu=1/d$,
$\wgt=(1+\nu(T_0-t))^{-3/2}$ and $Q=\nu/(1+\nu(T_0-t))$.
Up to $t_*=T_0/4$ we differentiate \eqref{eq:prefix} at fixed $t$,
then at fixed $w$. The spatial position of $t_*$ stays fixed. Thus the upper limit of the
first integral has derivative one. For each branch the integrands
for $V,W$ are $\wgt Z$ times
\[
 \begin{array}{c|cc}
   &V&W\\ \hline
  t<t_* & m_x-3Q/2 & m_x^2+m_{xx}-3Qm_x+15Q^2/4\\
  t>t_* & \beta & \beta^2+\dot\beta .
 \end{array}
\]
In addition the moving upper limit contributes $\wgt Z$ to $V$ and
$\wgt Z(m_x+\beta-3Q/2)$ to $W$, both at $t_*$. This computation
allows $\nu=0$ by continuity and accounts for the terms labelled
\file{jump} in \file{short.hpp}.

\subsection{Validated steps}\label{sec:steps}
The programs use the same scalar enclosure on each dyadic interval
$[q_0,q_1]$. For $qv'=a-\ell v$, $\ell\ge1$, let
$\delta=(q_1-q_0)/q_1$ and
$E(\ell)=[1-(1-\delta)^\ell]/\ell$.
Starting at either endpoint $v_0$ of the input interval, we use
variation of constants to enclose the increment in
$(a-v_0 \ell)E(\ell)$, with source and coefficient intervals taken
over the whole step. Indeed, the kernel is positive and its integral
lies between the values of $E$ at the extreme coefficients.
Order preservation allows one to use the lower starting value for
the lower result and the upper one for the upper result. The hull
with the starting enclosure bounds intermediate values by the same
comparison, since the maximum possible kernel integral increases with
the terminal argument. At the singular origin $E=1/\ell$.
Bernoulli's inequality gives
\[
 \frac{\delta}{1+(\ell-1)\delta}\le E(\ell)\le\min(\delta,1/\ell).
\]
When $\ell\delta<0.4$, $\delta<0.4$, intersect with the integral Taylor
bound
\[
 E(\ell)\in\delta\left(1-\tfrac12(\ell-1)\delta+
 \tfrac16(\ell-1)(\ell-2)\delta^2
 [\max(0,1-\ell\delta),(1-\delta)^{-2}]\right).
\]
This uses the range of $(1-\theta)^{\ell-3}$ for $0\le\theta\le\delta$.
For $F$ the signed factor $k=\sigma C$ in \eqref{eq:field} occurs
in the forcing. We enclose the positive equilibrium of $1/F-F+kqp=0$
over the forcing interval and take the hull with each starting value
$F_0$. Subtracting $F_0$ gives the linear coefficient $1+1/(F_0F)$,
so the enclosure requires no implicit interval iteration.
The nonsingular equations and integrals use ranges on each entire step.
At $q=0$ the bounded solution of the linear equation is understood by
passing to the limit in the integral formula.

\subsection{Outer and inner subdivisions}
In the right chart we initially divide $\lambda$ into intervals of
length $1/2$ and take $H\in[99/16,48]$. The upper test uses 24 such
intervals and the lower test 82. In the left chart we subdivide the
rows of Lemma~\ref{lem:left} in $r$ in increments of $1/2$ with a
possible shortened last interval. In each tree the letters
\file{x}, \file{h} require subdivision in the turn coordinate or $H$
at the common midpoint. A digit $j$ requests a proof on the whole box
using $64\cdot2^j$ equal steps in $q$.

We use one weight interval per step. On a step $J$ of width
$\Delta q$ we enclose each unweighted contribution by multiplying
the range of its density by $\Delta q$. We may add the two signs
at the same $q$. We apply the enclosures of $\omega,Q$ for $q\in J$
to these contributions, including the derivative factors, before
summing over steps. Thus for a signed density $F$ we use
$\sum_J \Delta q\,\omega(J)F(J)$.
Multiplying an integral accumulated over several cells by the range
of a weight on their union would require extra control of cancellation.
The trees specify subdivisions and mesh sizes. The checker recomputes
each sign.

In the two right-root tests let $b_{\min}$ be the larger of the
lower endpoint of $H/9$ and the first applicable entry of the table
\[
 \begin{array}{c|rrrrrr}
  H_{\rm high}\text{ at most}&7.5&10&13&16&18&48\\\hline
  \text{lower bound}&4&29/8&25/8&5/2&2&1 .
 \end{array}
\]
Here $H_{\rm high}$ is the upper endpoint of the box. The bounds
follow from concavity of $B_0 H^{2/5}-H/2$ and $b>2$ on
\eqref{eq:window}. Write $\sup$ for an upper interval endpoint in
the following list of inner subdivisions.

\begin{itemize}
\item In Lemma~\ref{lem:negcert} we bisect
$b\in[b_{\min},\sup(H/2+13/H)]$ to depth at most seven. Before
propagation and on each subinterval we test the necessary conditions
$r>0$, $r>3b/13$, $2r+b>H$, \eqref{eq:yarea} and, for $r\le H$,
$q(r)<8$. A failed condition excludes the box.
The remaining tests use \eqref{eq:lowerconstraint} and
\eqref{eq:negtest}.
\item In Lemma~\ref{lem:poscert} the initial exclusions are $r\le4$,
$r+b/2\le H/4$ or $r\le H$ with $q(r)\ge4$. For this preliminary
test the upper endpoint $\sup(20(5+H))$ of the finite range suffices
since $r\le H+4$ and at this endpoint $r+b/2>H/4$ for $r>4$.
We check (2) in one interval $1/b\in[0,\sup(1/(20n))]$, $n=1+r$.
For (1) we bisect $[b_{\min},\sup(20n)]$ in $b$ to depth at most
ten, repeating the geometric exclusions on each subinterval.
\item In Lemma~\ref{lem:left} we first restrict the turns as in
its proof. Let $M$ denote the last entry of the applicable row.
For $c=0$ the endpoint comparison covers $2\le b\le M$ directly.
For $c>0$ we check $m^2>6/c$ and $L_0>0$ first, then bisect
$1/(b-c)\in[0,M]$ to depth at most eleven for \eqref{eq:leftcheck}.
\end{itemize}
Each split of an undecided interval covers both closed halves.
The leaf totals count outer boxes, including exclusions. The three
checkers in \file{proof/} implement the inner rules for their respective
trees. Any finer cover with the same enclosures and strict tests
also suffices for the proof.

\subsection{Arithmetic assumptions}\label{sec:round}
The checkers require IEEE binary64 operations with gradual underflow,
correctly rounded square root, active assertions, no reassociation and
no fused multiply-add contraction. The standard implementation widens
each endpoint by one representable number after rounding to nearest.
A second implementation sets upward rounding and computes lower
bounds by negation, with a downward adjustment for square roots.
The scalar exponential for $|x|\le128$ encloses the degree-nine
Taylor polynomial at $x/1024$, adds an interval of radius
$5\cdot10^{-16}$ and squares ten times. The Taylor remainder is at most
$e^{1/8}8^{-10}/10!$.
For $x\le-128$ it suffices to use $[0,2^{-128}]$.
Invalid operations, division by zero, overflow, unfinished trees,
unproved leaves and disjoint enclosures of the same quantity known
to exist cause failure. If necessary conditions for a contact give
disjoint ranges, they rule out that contact. Both
\file{bash rerun.sh standard} and \file{bash rerun.sh directed}
replay the three tests with the same proof and subdivision.

\section{The two curves of double critical periods}\label{sec:phase}
To classify sextics by the number and order of their critical orbits,
we vary the shape at fixed strength for $\rho\le32$. For $\rho\ge32$
and two positive roots we hold the normalized separation $H$ fixed
and move the axis. The two descriptions agree at $\rho=32$.

We write $+$ for the upper type of Section~\ref{sec:red} and $-$ for
the lower type. We list these types in order of increasing amplitude,
repeating the sign at a double zero. For example, in $+--+$ the two
middle entries are of lower type. Each sign identifies the arc that
contributes positively. In Table~\ref{tab:phase} a double zero counts
twice towards $\nu$. At the corresponding stationary point of $T$,
the derivative $T'$ does not change sign.

\begin{theorem}[Sextic classification]\label{thm:phase}
Normalize the leading coefficient of $P$ to be positive in sign and
take $\eps=1$ as in Section~\ref{sec:red}. In the chart $d_1<0$,
$d_2>0$ of \eqref{eq:oldshape} the following rules determine the count.
\begin{enumerate}
\item For each $0<\rho\le32$ there are unique thresholds
\[
 40/121<\alpha_-(\rho)<7/8<\alpha_+(\rho)<9/5.
\]
For $\alpha$ increasing, apply Table~\ref{tab:phase} with
$t=\alpha$, $t_\pm=\alpha_\pm(\rho)$. One has $\alpha_+(32)<1$.
\item For $\rho\ge32$ and $\alpha\ge1$ there is no critical period.
For $0<\alpha\le40/121$ there are four simple critical periods at
every strength. In the two-root region set
\[
 b_0(H)=\max\{H/9,B_0H^{2/5}-H/2\},\qquad
 H_\pm=\big(2B_0\sqrt{1-\alpha_\pm(32)}\big)^{5/3}.
\]
Then $0<H_+<H_-$. On $b\ge b_0(H)$ there is a unique threshold
$b_+(H)$ of upper type for $H\ge H_+$ and a unique threshold
$b_-(H)$ of lower type for $H\ge H_-$. Each starts at
$b_\pm(H_\pm)=b_0(H_\pm)$ and lies strictly above $b_0(H)$
thereafter. For $H\ge H_-$ one has $b_-(H)<b_+(H)$ and
Table~\ref{tab:phase} applies with $t=b$,
$t_\pm=b_\pm(H)$. At $H=H_-$ the second row applies at $b=b_0$.
For $H_+\le H<H_-$ replace the range in the third row by
$b_0\le b<b_+$, use the fourth row at $b=b_+$ and the last for
$b>b_+$. At $H=H_+$ the third row is empty and the fourth
applies at $b=b_0$. For $H<H_+$ there are no zeros on $b\ge b_0$.
\item All the thresholds are real analytic on their domains, with
local analytic extensions at finite included endpoints. Each is
specified by $D=D_r=0$ in the two-root chart, or by $T'=T''=0$
in the original coordinates, with the indicated type. The graphs
of each type join analytically across $\rho=32$ in the
$(\rho,\alpha)$ plane. Their inverse images determine the
corresponding loci in coefficient space.
\end{enumerate}
Outside the chart, a single positive simple root gives two simple
critical periods. In all other cases outside it there are none.
\end{theorem}

\begin{table}[htbp]
\caption{Sextic critical orbits in order of increasing amplitude.}\label{tab:phase}
\centering
\begin{tabular}{@{}lclc@{}}
\toprule
Range&Types&Critical orbits&$\nu$\\ \midrule
$t<t_-$&$+--+$&maximum, minimum, maximum, minimum&4\\
$t=t_-$&$+--+$&maximum, double zero, minimum&4\\
$t_-<t<t_+$&$++$&maximum, minimum&2\\
$t=t_+$&$++$&double zero&2\\
$t>t_+$&$\varnothing$&none&0\\ \bottomrule
\end{tabular}
\end{table}

\begin{proof}
\textbf{(1) Fixed strength.} Write $\Phi=T'(z)/\rho^2$ for the normalized
derivative extended to $\rho=0$ in Section~\ref{sec:finite}. Its two common
zeros with $\Phi_z$ at $\rho=0$ continue uniquely on their respective
sides of $\alpha=7/8$ by \eqref{eq:p3}. For $0<\rho\le32$ these account for
all multiple zeros in the chart. Simplicity at $\alpha=40/121$ and positivity
at $\alpha=9/5$ follow from Section~\ref{sec:apply}.
At $\rho=32$ positivity already holds for $\alpha\ge1$
by Section~\ref{sec:finite}.

At $\alpha=40/121$ the expansion of $\log(X_e/Y_e)$ in
Section~\ref{sec:axis} gives the list $+--+$ for small positive
strength. By simplicity and Lemma~\ref{lem:gap}, the list persists
at this shape for all positive strengths and as the shape decreases.
As $\alpha$ increases at fixed $0<\rho\le32$, a pair disappears at
each threshold by Section~\ref{sec:finite}. Since $T'$ starts
positive, $\Phi_{zz}<0$ at the first threshold identifies the
merging zeros as the middle pair. The remaining upper zeros
merge at the second threshold, where $\Phi_{zz}>0$.
Outside the chart, Section~\ref{sec:apply} covers the case of
one positive simple root. Otherwise both nonleading coefficients
are nonnegative and \eqref{eq:scale} gives $T'>0$.

\textbf{(2) Fixed separation.} Fix $H>0$. At $b=b_0(H)$ we start
either at $b=H/9$, with four simple zeros of types $+--+$, or at
$B=B_0$, with
\[
             \alpha=1-\frac{H^{6/5}}{4B_0^2}.
\]
This last expression decreases from one to $40/121$ along the
curved part of the initial edge, passing the two thresholds in
reverse order. This specifies the starting list, including the
two possible equalities.

\step{Signs at a multiple zero}
Throughout $b\ge b_0(H)$, at a multiple zero both $D_b$ and $D_{rr}$
are strictly positive for the upper type and strictly negative for
the lower type. For $H\le3^{5/3}$ we use the vertex coordinate in
Section~\ref{sec:axis}. Only the upper type is possible there, and
$x,B$ depend on $r,b$ by separate positive affine changes at fixed $H$.
For $3^{5/3}<H<48$ the signs follow from Theorem~\ref{thm:fold}.

For $H\ge48$, by Sections~\ref{sec:wleft} and~\ref{sec:match} every
upper multiple zero satisfies
$-A_2\le\lambda\le4$ with $A_2$ as in Section~\ref{sec:wide}.
At the start of Section~\ref{sec:wup} we obtain $b>20(1+r)$
and hence $D_b>0$ by Lemma~\ref{lem:remote}. At its end,
\eqref{eq:woptions}, \eqref{eq:wwerr} and \eqref{eq:wint} give
$\Sf[E]>\Sf[N_*]$, hence $D_{rr}>0$. For lower multiple zeros,
\eqref{eq:wlcv} and the inverse square root comparison at the
end of Section~\ref{sec:wlow} give $D_{rr}<0$. We need
Appendix~\ref{app:loweraxis} here for the further sign $D_b<0$.

\step{Eventual positivity}
We show that $D>0$ for all turns when $b$ is large. At fixed $H$
the turns of critical orbits remain in a compact interval as
$b\to\infty$. For $H\ge6$ this follows from Lemma~\ref{lem:endpoints}.
For $H<6$ we use the outer estimates of Section~\ref{sec:axis} in
vertex coordinates. In the short left range $L<5/2$ the sign
test applies for large $B$, since $v^2-A+4(v+B)v>0$
on $[-B,-B+5/2]$. The affine changes have fixed scale for fixed $H$.

On a compact turn interval the force $P(r-t)$ grows quadratically
with $t$. Uniformly for large $t$, $a\ge c t^3$, $f\le1$ and
$1/f\le C t^2$. For the second bound, once $P\ge2$, any value
above one decreases at speed at least one. Constant comparison
from the turn gives the third bound. Since $X(1)$ has a positive
minimum and $\int_1^\infty a^{-2}\dd t$ is uniformly bounded,
$X(t)$ has a uniformly positive lower bound for $t\ge1$. Also
$Y(t)\le C e^{-t}$ and $h(t)=X/a^2+Y/f^2\le C t^{-6}$ for large $t$.
In \eqref{eq:endmove} the last integral is then at most $2CT_0^{-5}$
by $t^{-6}\le T_0^{-4}t^{-2}$ and the integral estimate in the
proof of \eqref{eq:outside}. Choose $T_0$ large and keep it fixed.
The first integral tends uniformly to zero as $L\to\infty$ since
$K_L-1=O(t/L)$ there and $h=O(t^{-3/2})$ near zero.
This gives the required positivity.

\step{Order of the thresholds}
At finite $b$ the signs at the endpoints are positive locally
uniformly by Section~\ref{sec:ends}. By the local graph argument of
Section~\ref{sec:motion}, each multiple zero removes exactly two
adjacent entries of its own type as $b$ increases. Starting from
$+--+$ only the middle entries can therefore disappear first.
Indeed if the first and fourth turns coalesced while the
middle pair persisted up to that parameter, all four limits would
coincide by order. This would contradict Lemma~\ref{lem:gap}.
Eventual positivity now gives the existence, uniqueness and
strict order of the thresholds, including the cases where the
initial list is shorter or starts at a fold.

\textbf{(3) Analyticity.} The Jacobian determinants for $(\Phi,\Phi_z)$ in
$(\alpha,z)$ and $(D,D_r)$ in $(b,r)$ at the respective multiple
zeros are $\Phi_\alpha\Phi_{zz}>0$ and $D_bD_{rr}>0$.
The implicit function theorem gives the claimed analyticity.
At $H=H_\pm$ the two graphs locally describe the same analytic
zero set in different analytic coordinates. On the edge $\rho=32$ we differentiate
the zero equation with the turn following the fixed-$z$ parametrization.
At a multiple zero the turn term vanishes. The derivative
in $H$ there has the opposite sign
to $D_b$, by \eqref{eq:p3}, the type signs and the strictly decreasing
$\alpha$ on the edge. All normalizing factors at a zero are positive.
Consequently $b_\pm'(H_\pm)-b_0'(H_\pm)>0$. This also verifies
that the extension enters the prescribed half-line.
\end{proof}

For example, let $P(u)=\kappa(u-1)^2$ with $\kappa>0$ and $\eps=1$.
The root of $P$ remains double as $\kappa$ varies. Here $\alpha=1$
and $\rho=\sqrt2\,\kappa$. By the isolating intervals in
Section~\ref{sec:finite} and continuity, $\alpha_-(\rho)<1<\alpha_+(\rho)$
for all sufficiently small $\rho>0$. Thus $T'$ has two simple zeros
at these strengths and none for $\rho\ge32$. Since $\alpha_+(32)<1$,
there is at least one $\rho\in(0,32)$ with $\alpha_+(\rho)=1$.
At each such strength $T'$ has just one zero, of order two,
by Table~\ref{tab:phase}.

\subsection{Intervals separating successive critical orbits}
Where the direction tests overlap, we can locate critical orbits
without solving for the thresholds. We return to the original
amplitude $L$, defined as $\max x^2/2$, and state the intervals in terms of the
roots of $P$, which are unchanged by normalization of $\eps$.

\begin{corollary}[Separating intervals]\label{cor:separate}
The following signs hold for every $\eps>0$.
\begin{enumerate}
\item If $P$ is affine with a positive root $d$, then $T'<0$ on
$[16d/13,4d/3]$.
\item If $P$ is quadratic with roots $0<d<e$, $10d\le e$, put
\[
 a_*=\frac{3(d+e)-\sqrt{9(d+e)^2-32de}}{4}.
\]
Then $13d/10<a_*<4d/3$, and in order of increasing amplitude
\[
\begin{array}{c|c}
 \text{closed interval}& \sgn T'\\\hline
 {[16d/13,a_*]}&-\\
 {[\max(e/4,5d),e/2]}&+\\
 {[11e/10,16e/13]}&-
\end{array}
\]
Exactly one of the four critical orbits lies in each component
of the complement of these intervals in $(0,\infty)$.
\item If the roots of a quadratic $P$ are $e>0$ and $-e\le d\le0$,
then $T'<0$ on $[11e/10,16e/13]$.
\end{enumerate}
\end{corollary}

\begin{proof}
Scale the chosen turn to one as in Section~\ref{sec:dir}.
We keep the scaled polynomial fixed when differentiating, retaining
the positive multiplier $k$ in $P(1-t)=kp(t)$ up to a common sign.
In \eqref{eq:four}, U and R require $D'>0$ at a zero and D and L
require $D'<0$. Overlap of opposite directions thus excludes zeros.

\textbf{(1)} For an affine polynomial we take $s=1-d/L$, $h=0$. Rows U and L
overlap for $3/16\le s\le1/4$. At $L=4d/3$ we have $b_0=3/4$ in
Section~\ref{sec:quartic}, where the strict negative sign follows
from the large forcing estimates and Section~\ref{sec:qcompact}.

\textbf{(2)} We first consider $16d/13\le L\le4d/3$.
With $s_0=1-d/L$, the representation centered at the first root
has the form of U with $s=s_0$, $h=-L/(e-L)$. Normalizing instead
the coefficient of $t$ to $-1$ gives the form of L with
\[
 h_1=\frac{L}{d+e-2L}\le\frac4{25},\qquad s_1=s_0+h_1s_0^2 .
\]
Both $s_0$ and $h_1$ increase. At $L=13d/10$,
$s_1\le3/13+(4/25)(3/13)^2<1/4$, and at $4d/3$ it exceeds
$1/4$. The first equality $s_1=1/4$ is the smaller root of
$2L^2-3(d+e)L+4de=0$. This gives the first interval.
On the second interval the same U representation still applies.
Centering at the other root instead gives row D with $s=1-e/L$
and $h=L/(L-d)$, since $-3\le s\le-1$ and $h\le5/4$.

For the final interval allow $-e\le d\le e/10$. The representation
in D has $s_0=1-e/L\in[1/11,3/16]$ and $0<h=L/(L-d)\le5/4$.
Normalizing the coefficient of $t$ to $-1$ gives row R with
\[
 h_2=\frac{L}{2L-d-e}\in[1/2,1],\qquad
 5/64<10/121\le s_0-h_2s_0^2\le3/16 .
\]
Thus rows D and R exclude zeros on the last interval. For $d>0$ the signs
at $16d/13,e/2,16e/13$ are $-,+,-$ by \eqref{eq:weak} and the
connectedness argument in Section~\ref{sec:apply}. They persist on
the three intervals, respectively. The positive endpoint signs in
Section~\ref{sec:ends} and Theorem~\ref{thm:sextic}(2) give one
zero in each complementary interval.

\textbf{(3)} For $-e\le d\le0$ the same overlap of D and R applies.
Section~\ref{sec:apply} gives the negative sign at $16e/13$ by
continuation from $d=0$ in \eqref{eq:weak}.
\end{proof}

The middle interval in Corollary~\ref{cor:separate}(2) can reduce
to one amplitude.
\begin{example}
Take $P(u)=(u-1)(u-10)$, so that
$G(x)=5x^2-11x^4/8+x^6/24$. For every $\eps>0$ the four simple
critical periods occur one apiece in the amplitude intervals
\[
 \left(0,\frac{16}{13}\right),\quad
 \left(\frac{33-\sqrt{769}}4,5\right),\quad
 (5,11),\quad \left(\frac{160}{13},\infty\right).
\]
\end{example}

\section{Scope of the conclusions}\label{sec:scope}
In Theorem~\ref{thm:small} the threshold for the bound $2m$ depends
on the profile. Consider
$P(u)=\delta((u-1)^2+1/10)$ with $\delta>0$. There are no positive
roots. For each $\eps>0$ we can take $\delta/\sqrt\eps$ sufficiently
small. Then \eqref{eq:weak} with $A_1=11/10,B_1=-2$ gives
$W(1)=-2801/537600<0$. Thus the period derivative is negative
at one and positive at both ends. By Theorem~\ref{thm:sextic} there
are exactly two simple zeros. At fixed $\eps$ this family approaches
zero in coefficient space. For each fixed $\delta>0$, however, it
follows from Theorem~\ref{thm:small} that for all sufficiently small
$\eps$ the period derivative is strictly positive throughout.

The separation of the arcs and the convexity of the inverse square
root of the entrance function on its positivity set hold in arbitrary
degree. Comparing derivatives beyond a section requires more information. For example, in the proof of
\eqref{eq:ssbase} we use $P'>0$ before the section, and in
\eqref{eq:schwform} the cubic primitive of $P$ has constant third
derivative. How to control several such transitions at all strengths
remains open here for $N\ge4$.

\appendix
\section{Endpoint estimates for the sextic comparison}\label{app:support}
We derive the estimates used in Sections~\ref{sec:red}--\ref{sec:outer}
to restrict the turn and control the error at a distant section.
In the distance coordinate of \eqref{eq:finalP} we first allow
general forcing at $\eps=1$ and a moving axis. The restrictions
on $H$ enter only in the exterior estimates.

\subsection{A moving endpoint and a one-sided estimate}
Let $Z=X+Y$ and $h=-Z'=X/a^2+Y/f^2$. At fixed turn, $Z,h$ are
independent of $L=b+r$ as functions of $t$. We hold the spatial
forcing and the turn fixed, so $\partial_b=\partial_L$.
The same convention applies to the vertex coordinates with
$(x,B)$ in place of $(r,b)$. For $0<T_0<L$, changing
the order of integration in \eqref{eq:D} yields
\begin{equation}\label{eq:endmove}
 \sqrt L D= Z(T_0)-\int_0^{T_0}(K_L-1)h\dd t
                        -\int_{T_0}^L K_L h\dd t .
\end{equation}
If $(th)'\le0$ on the last interval, then at $D=0$
\begin{equation}\label{eq:endtrans}
 L\partial_b(\sqrt L D)\ge
 Z(T_0)-\int_{T_0}^L K_L h\dd t-K_L(T_0)T_0 h(T_0).
\end{equation}
Indeed $-L\partial_L(K_L-1)=tK_L'\ge K_L-1$. In the last integral
we first substitute $t=Ls$. The integral remaining after
differentiation is $-\int_{T_0}^L K_L(th)'$, so the assertion follows
from \eqref{eq:endmove}.

Suppose $P(r-t)\ge m>0$ on $[0,T_0]$, and $a\ge m_1t$ for $t\ge T_0$.
The constant-force comparison in \eqref{eq:out1} with $\lambda/2$
replaced by $m$ gives $X(T_0)\ge m$,
$X(t)/X(T_0)\le1+1/(m\sqrt{2t})$ and $Y(t)\le1/\sqrt{2t}$
for $t\le T_0$. Integrating the constant $X(T_0)$ exactly gives
\begin{equation}\label{eq:outside}
 \frac{\sqrt L D}{X(T_0)}\ge
 1-\frac{\sqrt{2T_0}}{m\sqrt{L(L-T_0)}}
 -\frac2{T_0}\left(m_1^{-2}+
       \sup_{T_0\le t\le L}\frac{t^2Y(t)}{X(T_0)f(t)^2}\right).
\end{equation}
For the last term substitute $s=T_0/t$ to obtain
\[
 \int_{T_0}^L K_L(t)t^{-2}\dd t
 =T_0^{-1}\int_{T_0/L}^1\sqrt{\frac{s}{s-T_0/L}}\,\dd s
 \le 2/T_0 .
\]

We now specialize to the quadratic in \eqref{eq:finalP}.

\begin{lemma}\label{lem:endpoints}
Suppose $H\ge6$, $b>0$ and $r>-b$.
If $r\le-4$ or $r\ge2H+8$, then $D>0$.
If $D_-\ge0$, then $b<H/2+13/H$.
\end{lemma}

\begin{proof}
\step{Left exterior}
Suppose $r\le-4$ and set $m=|r|+r^2/H$. For $L\le1$,
$P(v)+2(v+b)P'(v)\ge0$ since
$|v|+v^2/H\ge2(1+2|v|/H)$ for $v\le-4$.
The sign follows from \eqref{eq:scale}. For $L\ge1$ we take $T_0=1/2$ and $m_1=m$.
On $t\ge T_0$, $Y\le m\exp(1-m^2t)$ since $f\le1/m$.
Also $1/f\le m(1+t/4)^2+1$, using constant forcing up to $t$.
The supremum in \eqref{eq:outside} is at most
$\tfrac14e^{-7}(4(1+1/8)^2+1)^2<1/100$.
Indeed the bound $t^2e^{1-m^2t}(m(1+t/4)^2+1)^2$ decreases
separately in $m,t$ in the stated range. This proves the first sign.

\step{Right exterior}
If $r\ge2H+8$, take $T_0=1$, $m=r/2\ge10$. The polynomial on the
initial segment is at least $m$, and on the entire orbit
\[
 \frac{a(t)}t\ge\frac1t\int_0^t P(r-s)\dd s
 =\frac{(t-3r/2+3H/4)^2}{3H}
     +\frac{r(r-H)}{4H}-\frac{3H}{16}\ge4 .
\]
Use $Y(1)\le m e^{1-m^2}$ and $1/f(t)\le2(r+t)^2$ for $t\ge1$.
With $T=r+8(1+r)$, the supremum in \eqref{eq:outside} up to $T$
is at most $4T^2(r+T)^4e^{1-m^2}<10^{-3}$, by evaluation at
$r=20$ and logarithmic differentiation. Beyond $T$, $f\le1$ by
\eqref{eq:after}, so $Y$ gains a factor
$e^{-(t-T)}$ and the same upper bound applies. Equation
\eqref{eq:outside} gives $D>0$.

We prove the barrier estimate used here in a form that also applies
below. For $r>0$, $n=1+r$,
\begin{equation}\label{eq:after}
 f(r+s)\le\sqrt{2(r+s)}+r^2/2,\,\,
 f(r+s)\le1\ (s\ge4n),\,\, f(r+s)\le2/s\ (s\ge5n).
\end{equation}
For the first bound integrate only the positive part of $-P$ in
the difference with the unforced solution. If $f>1$ at $4n$ in
the $s$ coordinate, then on $[2n,4n]$ it stays above one and has
derivative at most $1-2n$. This contradicts
$2n(2n-1)\ge\sqrt{2(3n-1)}+(n-1)^2/2$.
While $f>2/s$, its derivative is at most $-s/2$, and $2/s$ is a
supersolution here. This proves \eqref{eq:after}.

\step{Lower branch}
For $r\le0$ the forced lower velocity is smaller than the unforced
one, so $D_-<0$ by dividing the single-branch functional by $Y_e$
and comparing the variation ratios. Assume $r>0$ and $b>H/2$.
We claim that $f(r+H/2)<7$. If $r\ge H$, the speed at the second
root is at most $1+\sqrt2$. Indeed, until one unit before the root
the opposing force is at least one, and on the last unit we compare
with the unforced equation. If $r<H$ we may still compare with the
solution that has speed three at the second root.
Writing $w=H-v$, this comparison solution is bounded below by
$3+w^2/2-w^3/(3H)$ up to $3H/2$. The integral of the forcing
vanishes over this full interval. Thus its final speed is at most
\[
 \begin{aligned}
 &3+\int_0^H\frac{dw}{3+w^2/6}
   +\int_H^{3H/2}\frac{dw}{3+H(3H/2-w)/3}\\
 &\le3+\frac{\pi}{\sqrt2}+\frac3H\log(1+H^2/18)<7 .
 \end{aligned}
\]
On the remaining length $d=b-H/2$ the opposing force is at least
$3H/4$. By \eqref{eq:pressure}, the integral of $1/f^2$ on that
segment is at most $\log(2+4d/H)$.
Consequently $3Hd/4<7+\sqrt{d\log(2+4d/H)}$. The right hand side
divided by $d$ decreases. At $d=13/H$ the inequality fails already
for $H=6$, and hence for all $H\ge6$.
\end{proof}

\subsection{A remote section and its error}
At a distant section both variations can be small. We estimate them
separately to avoid taking a quotient of intervals containing zero.

\begin{lemma}\label{lem:remote}
Suppose $H\ge6$, $4\le r<2H+8$, $n=1+r$, $b\ge20n$,
$T=r+8n$. At this section,
\begin{equation}\label{eq:remote}
 \begin{gathered}
 X(T)\ge e^{-6n^3},\quad Y(T)\le n e^{-32n^3},\quad
 X(T)R_{+,8n}+Y(T)R_{-,8n}\ge0.95X(T).
 \end{gathered}
\end{equation}
If $D=0$ then $D_b>0$, $b\le e^{7n^3}$ and, evaluating the
derivatives at the fixed spatial position $-8n$,
\begin{equation}\label{eq:tinyuniv}
 b\sum_{j=0}^2|\partial_r^j(Y(T)R_{-,8n})|
      \le10^{65} n^{50}e^{-25n^3}<10^{-60}.
\end{equation}
In \eqref{eq:window} and \eqref{eq:boxup} this gives \eqref{eq:tiny}.
At the section $v=0$ in that range the coefficients in
\eqref{eq:triple} satisfy $|C_1|+|B_1|+e_1\le10^{12}$ and
$|S_*|\le10^{25}$.
\end{lemma}

\begin{proof}
\step{The two variations}
On $[0,r]$, $-r\le P(r-t)\le4r$, since $r/H\le2+8/H$.
Let $\delta=1/(4n^2)$. The subsolution estimate
$a\ge\sqrt{2t}-(2/3)rt$ holds up to $\delta$, so $a(\delta)>1/(2n)$.
This last lower bound persists up to $r+1$.
Integrating $1/a^2-1/(2t)$ and using
$(1-u)^{-2}\le1+4u$ for $0\le u\le1/\sqrt8$ gives
$X(\delta)\ge e^{-3}/\sqrt{2\delta}$.
The subsequent logarithmic loss to $r+1$ is at most $4n^3$,
and from there to infinity at most $4/3$ by $a(r+s)\ge s^2/2$.
This proves the first bound, also for $X(\infty)$.
By constant comparison $Y(r)\le n$. From \eqref{eq:after},
for $s\ge8n$,
\begin{equation}\label{eq:remoteY}
 Y(r+s)\le n e^{-(s^3-(5n)^3)/12},\qquad
 1/f(r+s)\le p(s)+1/\sqrt{2s}\le2s^2.
\end{equation}
The reciprocal bound compares from $v=0$ with zero initial velocity
and the constant opposing force $p(s)$.
In particular the second estimate of \eqref{eq:remote} follows.

\step{Motion of the endpoint}
Let $c=8n$, $d=b-c$. On $s\ge c$ the two densities $X/a^2,Y/f^2$
are bounded respectively by $4 X(T)s^{-4}$ and
$4ns^4\exp(-(s^3-(5n)^3)/12)$.
The second bound has logarithmic derivative at most $-10n^2$.
Consequently
\begin{equation}\label{eq:smallloss}
 \sum_{i=+,-} Z_i(T)\big(1-R_{i,c}+T/j_i(T)^2\big)
                  < X(T)/40 .
\end{equation}
Indeed the upper contribution divided by $X(T)$ is bounded by
$8/(3c^3)+4T/c^4$. For the lower contribution use
$4nc^4 e^{-32n^3}(T+1/(5n^2))e^{6n^3}$. Here $n\ge5$.
These bounds prove the last assertion in \eqref{eq:remote}.

Both densities $h_i$ satisfy $(th_i)'<0$ from $T$ on.
For $a$ use $a\le\sqrt{2t}+4r^2+J(s)<2tp(s)$.
For $f$, $5/(4p)$ is a supersolution for $s\ge5n$ since
$25p'\le4p^3$. While $f$ is above this barrier, its derivative is
at most $-p/5$. Hence by \eqref{eq:after} it reaches the barrier
by $c$ if it starts above it. The sign now follows from
$(th_i)'/h_i=1-t(3+2\sigma_i p j_i)/j_i^2$.
As $K_L(T)\le\sqrt2$, \eqref{eq:endtrans} and
\eqref{eq:smallloss} yield $D_b>0$ at each zero.
The integral before $T$ is at most $200n^2$ by
$Z_i(t)\le4r+1/\sqrt{2t}$ up to the first unit and monotonicity
thereafter. At a zero \eqref{eq:split} gives
$b\le8n+200n^2e^{6n^3}/1.9\le e^{7n^3}$.

\step{Derivative errors}
For any fixed section from $v=0$ through $-c$ we have
$t\le9n$, $|P|\le20n^2$, $|P'|\le4n$ on the way to it.
By comparison with constant opposing forcing, the reciprocal speeds
at the section are at most $21n^2$. There $Z_i\le5n$ and
$j_i\le200 n^3$. Formula \eqref{eq:schwform} gives
\[
       |\beta[Z_i]|\le2000n^3,\qquad |\Sf[Z_i]|\le10^7n^8 .
\]
For the integral of $j_i Z_i^2$ use
$j_i\le\sqrt{2t}+4nt$, $Z_i\le4n+1/\sqrt{2t}$ up to the first unit,
then $j_i\le200n^3$ and $Z_i\le5n$. The first unit has
$|P|\le4n$ since $r<2H+8$. In \eqref{eq:window} one has $n\le105$.
At $v=0$, $a\ge1/(2n)$, so these bounds also imply the coefficient
estimates for \eqref{eq:triple}.

On the remaining tail, $\int_0^d K_d\en_- f^{-k}$ for $k=2,3,4$
is bounded by
\[
              2(2c^2)^k/((c/2)^2-2k/c)<10^8 n^6 .
\]
Indeed $1/f\le2(c+s)^2$ from \eqref{eq:remoteY} and $f\le2/c$ on
the tail, where $s$ is distance from $-c$. Thus $|g|\le2\cdot10^8n^6$
and $|g_y|\le(2\cdot10^8n^6)^2+6\cdot10^8n^6$.
The absolute values of $R_{-,c}$ and its first two entrance
derivatives are less than $10^{35} n^{24}$ by the identities
for $h_y,h_{yy}$ in the proof of Lemma~\ref{lem:plusR}, with
$y$ in place of $a$ and the tail bounds just obtained. Differentiating $Y(T)R_{-,c}$
twice at fixed spatial $-c$ uses $f(T)'=Y(T)$ and
$Y(T)''=Y(T)(\Sf[Y(T)]+3\beta[Y(T)]^2/2)$.
Substituting $b\le e^{7n^3}$ and $Y(T)\le n e^{-32n^3}$ proves
\eqref{eq:tinyuniv}. The factor $2\sqrt{b/(b-c)}<3$ in
\eqref{eq:EY} gives the indicated special case.
\end{proof}

\section{Proof of the boundary estimates}\label{app:legacy}
We prove Proposition~\ref{prop:boundary}. In Sections~\ref{sec:dir}--\ref{sec:finite}
we combine crossing directions, separating signs and continuation of
double zeros to prove (1). For (2) we treat close roots in
Section~\ref{sec:axis}. The argument for widely separated roots needs
(3), which we prove in Section~\ref{sec:int} before completing (2)
in Sections~\ref{sec:wide}--\ref{sec:match}.

We denote the companion collections \file{prior/sextic-round}
and \file{prior/analytic-round} by S and A, respectively.
The tests from S use its own \file{verify.sh}. For the material
from A the proofs below use \file{boundary.sh}, the checkers
in \file{proof/boundary} and the section trees specified below.

\subsection{One-turn direction tests}\label{sec:dir}
\noindent\textbf{(1)} We rescale the turn under
consideration to $L=1$, holding the resulting polynomial fixed
during differentiation. Write $P(1-t)=k p(t)$, $k>0$, allowing
an overall change of sign. For each of the closed sets U, D, L, R,
the last column gives the sign of $D'$ at \emph{every} zero of $D$.
\begin{equation}\label{eq:four}
\begin{array}{ccccc}
 &p(t)&s&h&\sgn D'\\ \hline
 {\rm U}&(s-t)(1-ht)&[3/16,1]&[-1,9/8]&+\\
 {\rm D}&(s-t)(1-ht)&[-3,3/16]&[-5/32,5/4]&-\\
 {\rm L}&s-t-ht^2&[-2,1/4]&[0,1/2]&-\\
 {\rm R}&s-t+ht^2&[5/64,1/2]&[1/2,1]&+
\end{array}
\end{equation}
The finite tests below cover $0\le\sqrt2 k\le 1024,65536,65536,4096$,
respectively. We first prove the estimates at the unbounded ends.

\step{Fixed-section identities}
At $0<c<1$ put $\tau=1-c$, $W(t)=1/(2(1-t)^{3/2})$.
Use $Z=X,Y$ with $j=a,f$. For the associated entrance function
$\mathcal L$ in \eqref{eq:entr}, if $1/j\le M$ along the remaining
interval, then
\begin{align}
 &-2M\le\mathcal L\le K(c),\qquad
 g(0)\le2M,\qquad g(0)\mathcal L\le\mathcal L'\le4M^2,\notag\\
 &\mathcal L\ge K(c)-2\sqrt c\,M^2,\qquad
 \mathcal L'\le4\sqrt c\,M^3.\label{eq:lrough}
\end{align}
Here $g=(\log j_y)_y$ in the spatial coordinate. The density
$(j_y)_u=j_y/j^2$ has mass at most one and is bounded by $M^2$.
Against $K$ its integral is at most $M^2\int_0^{1/M^2}K=2M$.
For the upper bounds we differentiate the integral and use $g\ge0$.
The lower derivative bound follows from the proof of
Lemma~\ref{lem:convex} even when $\mathcal L\le0$.
In addition, by \eqref{eq:holder}, for $0<l=\sqrt c\,\mathcal L<1$,
\begin{equation}\label{eq:holderold}
                  c\mathcal L'\ge\sqrt2 l^{5/8}(1-l)^{3/2}.
\end{equation}
Let $q=\partial_L j|_t$, $U_Z=\partial_L\log Z|_t$. In this subsection
a subscript $c$ denotes evaluation at $\tau$.
Then $q_t=\sigma P'(1-t)-q/j^2$, $q(0)=0$, and
$U_Z=\int_0^t 2q/j^3$. Define
\[
 N_Z=\int_0^\tau W Z,\quad N=N_X+N_Y,\quad
 \beta_Z=U_Z(\tau)-1/j_c^2 .
\]
By differentiating \eqref{eq:shortD} with $c$ fixed we obtain
\begin{align}
 D&=X_c\mathcal L_+ +Y_c\mathcal L_- -N,\notag\\
 N'&=W(\tau)(X_c+Y_c)+
        \sum_Z\int_0^\tau W Z\left(U_Z-\frac3{2(1-t)}\right).\label{eq:oldN}
\end{align}
At $D=0$, choosing $H_1$ equal to one variation and $O$ to the other,
\begin{equation}\label{eq:odir}
 D'=H_{1,c}^2\mathcal L_{H_1}'+O_c^2\mathcal L_O'
    +(\beta_O-\beta_{H_1})O_c\mathcal L_O+\beta_{H_1}N-N'.
\end{equation}
If $P'(1-t)\ge0$ up to $\tau$, $U_X$ increases from zero
and $U_Y$ decreases from zero. Therefore
\[
 \beta_X N-N'\ge-W(\tau)(X_c+Y_c)+(3/2-1/a_c^2)N .
\]
In each row $|P|,|P'|\le8k$. For $k\ge512$ we have $|q|\le8kt$
and $j\ge\min(\sqrt t/2,1/(16k))$ by comparison.
Hence $|U_Z|\le4\cdot10^4 k^4$ and $|\beta_Z|\le5\cdot10^4 k^4$
at the sections used below. If $O_c\le k^{-24}$, the explicit terms
containing this factor in $D$ and \eqref{eq:odir} together have
absolute value less than $k^{-10}$ by \eqref{eq:lrough} with $M=16k$.
We retain both variations inside $N,N'$.

\step{Upward directions}
For U and R choose respectively
\[
 (k_{\min},\tau,m)=(512,1/16,.11),\qquad (2048,1/32,3/64).
\]
On $[0,\tau]$, $s\ge p\ge .6s\ge m$ and $P'\ge0$. Hence
$f\le1/(mk)$ and integrating the variation from $(mk)^{-2}$
gives
\[
 Y_c\le k\exp(1-m^2 k^2\tau)<k^{-24},\quad
 a_c\ge mk\tau,\quad X_c=a_t(\tau)+q_+(\tau)\ge .6ks .
\]
By monotonicity and comparison with constant forcing,
\[
 (K(c)-1)X_c\le N\le W(\tau)(ks\tau+2\sqrt{2\tau}).
\]
At a zero it follows that $\sqrt c\,\mathcal L_+$ belongs to
$(.03,.08)$ in U and $(.014,.05)$ in R.
Equation~\eqref{eq:holderold} gives $\mathcal L_+'>.12,.08$,
respectively, and $D'\ge X_c^2\mathcal L_+'-W(\tau)(X_c+Y_c)-k^{-10}>0$.

\step{Downward directions for $s\le0$}
For D and L take $k\ge32768$, $\tau=3/5$, $\delta=k^{-2/3}\le1/1024$
and $m=-s$. On $[0,\tau]$, $-p\ge(m+t)/4$, so
$Y\ge1/\sqrt{2t}$ and $f\ge kt^2/8$. On $[\tau,1]$,
\[
 f(t)\ge k\int_0^t(m+v)(1-5v/4)\dd v\ge k/25
\]
by the two endpoints. On $[1/4,1/2]$, $p\le-3/32$ and
$a(1/4)\le1$, so $a\le32/k$ by $t=.3$ and up to $\tau$.
This gives $X_c\le2e^{-.2k^2/1024}<k^{-24}$ and
$N_X\le W(\tau)\sqrt{2\tau}<2.2$.
At $d=4\delta$ we compare $Y$ with the variation for constant forcing
$km/4$. The integral of $1/f^2$ from $d$ to $\tau$ is at most
$64/(3k^2 d^3)=1/3$. Thus $Y_c\ge\max(.17km,.24k^{1/3})$.
In
\[
 N_Y=(K(c)-1)Y_c+\int_0^\tau(K(1-t)-1)(-Y_t)\dd t
\]
use $K(1-t)-1\le t$. Up to $d$ the error is at most
$\int_0^d Y\le1.16k(m+d)d+\sqrt{2d}<.3Y_c$,
since $-p\le1.16(m+t)$ there. From $d$ on it is at most
$e^{1/3}Y_c\,32/(k^2d^2)<.01Y_c$. Equations~\eqref{eq:lrough}
and~\eqref{eq:oldN} give $D>.6Y_c-2.2-k^{-10}>0$.

\step{Downward directions for $s>0$}
We retain $k,\tau,\delta$ and let $r$ be the first root of $p$.
It equals $s$ in D and satisfies $r+hr^2=s$ in L.
We take $t_0=2/5+s/2$ in D and $.55$ in L, with $t_1=t_0-1/40$.
Then $P'(1-t)\ge0$ up to $t_0$ and $\int_0^{t_1}p<0$.
In D the last expression is
$st_1-(1+hs)t_1^2/2+ht_1^3/3$. At both endpoints of the $h$
interval it increases with $s$ and is negative even at $3/16$.
In L use $t_1/4-t_1^2/2$. As $p$ changes sign only once up to $t_1$,
$a(t_1)\le\sqrt{2t_1}$. Indeed $\sqrt{2t}+k\max_{0\le v\le t}
\int_v^t p$ is a supersolution. On $[t_1,\tau]$ one has $-p\ge.07$.
While $a\ge32/k$, $a_t\le-.038 k$. By $t_1+.005$ we obtain
$a\le32/k$, whence $X\le9k\exp(-.02 k^2/1024)< k^{-24}$ from
$t_0$ to $\tau$. In particular $\int_0^\tau W X U_X\ge-k^{-10}$.

We have $f\ge .01k$ on $[t_0,1]$. In D the minimum of
$k\int_s^t (v-s)(1-5v/4)\dd v$ occurs at an endpoint.
In L we use $k(t-r)^2/2$. Consequently the oscillation of $U_Y$
from $t_0$ to $\tau$ is at most $16\cdot10^6/k^2<.2$. Before that
it decreases. For $v=-q_-$, $v'=P'(1-t)-v/f^2$. Up to $\delta$ we have
$f\le\sqrt{2t}+.58kt^2\le2\sqrt t$. There $P'/k$ has minimum
$m_0\ge.96$ and oscillation at most $2.5\delta$. It follows that
$v(\delta)\le.8(m_0+2.5\delta)k\delta$ by the coefficient $1/(4t)$,
and $\int_0^\delta v/f^2\ge.18k\delta$. Multiplying the integrand by
$2/f\ge1/\sqrt\delta$ proves
\[
 U_Y(t)\ge U_Y(\tau)-.2\quad(0\le t\le\tau),\qquad
 U_Y(\tau)\le-.17 k^{2/3}.
\]

\step{Comparison at a zero}
At $D=0$ we claim $N\le30N_X$. First, $N_X\ge\sqrt{2r}/2$ by
positivity of $p$ up to its first root. We also have $N_X\ge .38 k^{-1/3}$. Indeed for
$t\le\delta/2$ we have $a\ge\sqrt{2t}-.58kt^2$ by subtracting the
unforced solution. Use $(1-x)^{-2}\le1+4x$ for
$x=.58kt^{3/2}/\sqrt2<.15$. The integral of
$(1/a^2-1/(2t))_+$ there is less than $.2$, so $X\ge.8/\sqrt{2t}$.

Split $N_Y$ at $d=r+4\delta$. If $r\ge\delta$,
$\int_0^d Y\le\sqrt{2r}+4\delta/\sqrt{2r}$ and $W(d)<.8$,
giving at most $4.8N_X$ up to $d$. Otherwise use
$Y\le1/\sqrt{2t}+1.16k(t-r)_+$ up to $r+\delta$, then
$Y\le1.87 k^{1/3}$. This gives at most
$.51(2+.58+3\cdot1.87)k^{-1/3}\le11 N_X$.
For $d\le t\le\tau$ we have $f\ge k(t-r)^2/8$, so
$Y\le e^{1/3}Y_c$. At a zero,
\[
 Y_c\le\frac{N+k^{-10}}{K(c)-2\sqrt c/(.01k)^2}<.64N .
\]
The last part thus contributes at most $(K(c)-1)e^{1/3}Y_c<.53N$.
This proves the claim. Finally
\[
 \beta_Y N-N'\le3.75N+.2N_Y-.17 k^{2/3}N_X+k^{-10},
\]
\[
 Y_c^2\mathcal L_-'\le .64N\cdot9k\cdot4/(.01k)^3<.03N .
\]
Equation~\eqref{eq:odir} with $H_1=Y$ gives $D'<0$, completing the
unbounded parts of \eqref{eq:four}.

\subsection{Proofs on the finite intervals in the four rows}\label{sec:rows}
To complete \eqref{eq:four} we use the regularization
\eqref{eq:Icompact}--\eqref{eq:qpair}, now taking
\[
 C p=\sqrt{2L}P(L(1-r^2)),\quad
 Cq=\dot{(Cp)},\qquad Cq_2=\ddot{(Cp)} .
\]
The factor $C$ outside the differentiated expressions is frozen at
the test point. In the four rows $C=\sqrt2 k$ and the argument of
the tabulated $p$ is $r^2$. Then $q=p/2-(1-r^2)p'(r^2)$,
where $p'$ denotes differentiation in the table argument.
The formula for $\mathcal I=LT'(L)$ and its divided version apply
unchanged. We use the sharper bound on the partial integral containing
$\dot g$ only after checking $P'\ge0$ throughout the preceding
interval. In S the mesh uses
$r=1-x^2$, where $x=1-2\xi^2$ on $0\le\xi\le1/2$ and
$x=1-\xi$ on $1/2\le\xi\le1$, $\xi=i/(64\cdot2^j)$, $0\le j\le6$.
Sections~\ref{sec:steps} and~\ref{sec:round} give the scalar
enclosures and arithmetic assumptions. The cap
$\log g\le24$ used in S follows from $g\le1+8\cdot65536$ by
constant comparison. The same cap applies in the subsequent
finite strength tests since $C\le8192$, $|p|\le10$.
For stability, some boxes away from zero are evaluated with the
divided formulas as well. Either representation gives the same
strict tests after multiplication by a positive constant.

There is also an early stopping test at any interior mesh value $R$.
Let $c=1-R^2$, $\widehat Z=g(R)/R=\sqrt2 Z_c$ and
$A_\Sigma=\sum\int_0^R (1-r^2)^{-3/2}g\dd r$.
The chain rule at $L=1$ gives
\begin{align*}
 \beta_Z&=\dot{(\log g)}(R)-\tfrac12-c/(2R^2 F(R)^2),\\
 \sqrt2(\beta_{H_1}N-N')&=(1+\beta_{H_1})A_\Sigma-\dot A_\Sigma
                  -\tfrac12 K(c)(\widehat X+\widehat Y).
\end{align*}
Indeed, for variable $L$ the integral $N$ equals $A_\Sigma/(\sqrt2 L)$
with upper endpoint $\sqrt{1-c/L}$. At a zero we solve
$A_\Sigma=\widehat H_1\mathcal L_{H_1}+\widehat O\mathcal L_O$
for the first entrance function subject to \eqref{eq:lrough}.

For an upward test we take $H_1=X$ and apply \eqref{eq:holderold}
when admissible. We combine the other two terms in \eqref{eq:odir}
using $\mathcal L_O'\ge g_O(0)\mathcal L_O$ in entrance notation.
For a downward test we take $H_1=Y$ and require $c\le1-s$.
In D, on the remaining interval
\[
 f\ge f_c-k(1-s)(h-1)^2/(2h)
\]
if $h>1$, by integrating the possible loss from $1/h$ to one.
For $h\le1$ or in L use $f\ge f_c$. A positive lower bound supplies
the second line of \eqref{eq:lrough}. These tests can exclude a zero
by the value or prove the required direction at any zero.

The following table reports the finite cover. Value and slope refer
to the full integral. The section column uses the stopping test just
described. The files in S are \file{direction.gz} for the first two
rows and \file{left.gz}, \file{right.gz} for the others.
\[
\begin{array}{crrrr}
 &\max C&\text{value}&\text{slope}&\text{section}\\ \hline
 {\rm U}&1024&42275&20635&37279\\
 {\rm D}&65536&93638&26956&10708\\
 {\rm L}&65536&28759&15605&4454\\
 {\rm R}&4096&40159&19121&14439
\end{array}
\]
The cover checker in S rescales the dyadic coordinates to integers
and recovers midpoint subdivisions of each initial rectangular box.
The replay uses the differential equations on the full box. In
particular the domain extends down to zero in the divided formulas.
This completes \eqref{eq:four}.

\subsection{Applications of the four rows}\label{sec:apply}
To prove Proposition~\ref{prop:boundary}(1) we first find the crossing
directions and then the signs between successive ranges. Suppose
$P=\kappa(u-d)(u+q)$, $d>0$, $q\ge0$, with turn $z$.
Then $1-s=d/z$, $h=z/(z+q)$. For $1-s\ge4$,
\eqref{eq:scale} is positive since for the scaled polynomial
$P(v)=k(v-b_1)(1-h+hv)$, $b_1=1-s$, we have
\[
 (P+2vP')/k=(3v-b_1)(1-h+hv)+2hv(v-b_1)\le0 .
\]
The other amplitudes lie first in D and then in U, with overlap at
$z=16d/13$. No zero occurs on the overlap. Thus there are at most two.

\step{Two separated roots}
Suppose $P=\kappa(u-d_-)(u-d_+)$ with $0<d_-\le d_+/10$. For
$z\le d_+/2$ we reverse the sign and take $b_1=d_-/z$,
$h=-z/(d_+-z)$. For $b_1\ge4$ we have $|h|\le1/39$ and the
polynomial $(P+2vP')/k$ is bounded above by $3-b_1+2b_1/39<0$.
In the D range $|h|\le1/(10b_1-1)\le8/57$ and in the U range
$h\ge-1$. For $z\ge d_+/2$ keep the sign and take $b_1=d_+/z$,
$h=1/(1-d_-/z)$. Then $b_1\le2$ and $h\le5/4$, with
$h\le160/147$ in U. The four successive directions are
$-,+,-,+$, with overlaps at $16d_-/13,d_+/2,16d_+/13$.
Thus each open interval has at most one zero.

\step{Separating signs}
To compute the signs let $P=\kappa(A_1+B_1u+u^2)$. For bounded
amplitudes the limit as $\kappa\to0$ is
\begin{equation}\label{eq:weak}
 \begin{aligned}
 W(z)&=\lim T'(z)/(4\pi\kappa^2)\\
 &=A_1^2/24+A_1B_1z/12+(21B_1^2/640+5A_1/64)z^2\\
 &{}+9B_1z^3/160+165z^4/7168 .
 \end{aligned}
\end{equation}
To derive this limit we set $\psi=xP(x^2/2)$,
$J=x^{-2}\int_0^x s\psi(s)\dd s$, $V=\dot x+xJ$.
From $xJ'=\psi-2J$ we get $\dot V=-x(1-J^2)-VJ$.
The clockwise angular speed in $(x,V)$ is $1-J^2\cos^2\theta$.
At second order substitute $x=\sqrt{2z}\cos\theta$ on the circle,
using the average $4^{-j}\binom{2j}{j}$ of $\cos^{2j}\theta$.
Differentiating the resulting polynomial gives \eqref{eq:weak}.
Analytic flow and evenness in $\kappa$ justify this limit also
with fixed-order derivatives on compact subintervals of $z>0$.
With $d=1,q=0$ the separating value of $W$ is negative.
With $d_+=1,d_-=1/10$ its three signs are $-,+,-$.
The separating signs persist by connectedness, since any zero
on an overlap would have opposite strict directions. Together with
the endpoint signs of Section~\ref{sec:ends} this gives exactly two
simple zeros for a unique positive simple root, and four simple
zeros for $0<d_-\le d_+/10$. When both nonleading
coefficients of $P$ are nonnegative, use \eqref{eq:scale} directly.

It remains to consider $P=(\rho/\sqrt2)(u^2-2u+\alpha)$, $\alpha>0$.
For $0<\alpha<1$ we have $d_\pm=1\pm\sqrt{1-\alpha}$, so
$d_-/d_+\le1/10$ is equivalent to $\alpha\le40/121$.
For $\alpha\ge9/5$, $5u^2-6u+\alpha\ge0$ and $T'>0$.
We work on the slightly larger closed range $21/64\le\alpha\le29/16$.
When $z\le1/2$ we reverse the sign and divide by the positive factor
$(\rho/\sqrt2)\sqrt z\,2z(1-z)$. This gives row L with
\[
       s=(2z-z^2-\alpha)/(2z(1-z)),\qquad h=z/(2(1-z)).
\]
If $s<-2$, use $p+2(1-t)(1+2ht)\le s+2<0$ and \eqref{eq:scale}.
If $s>1/4$, there are two positive roots with $d_-<z<1<d_+$ and
$r=1-d_-/z$ solves $r+hr^2=s$. Hence $r>3/16$ and row U applies
with $h$ replaced by $-z/(d_+-z)\ge-1$. For $z\ge2$ keep the sign
and remove $(\rho/\sqrt2)\sqrt z\,2z(z-1)$. We get row R with
\[
 s=(z^2-2z+\alpha)/(2z(z-1)),\qquad h=z/(2(z-1)).
\]
Here $21/256\le s<1/2$ by minimizing at $\alpha=21/64,z=2$.
We have proved $1/2<z<2$ at every multiple zero.

\subsection{The finite strength interval and nonnegative quadratics}\label{sec:finite}
We locate all double zeros for $0<\rho\le32$ by continuing them
from zero strength. Write $\mathcal I=zT'(z)$ and use dots for
$z\partial_z$ at fixed $\rho,\alpha$. With $C^2=\rho^2z$ let
$\Phi=\mathcal I/C^2$. By \eqref{eq:weak} and evenness, $\Phi$
extends analytically to $\rho=0$, where $\Phi=2\pi W(z)$ for
$A_1=\alpha$, $B_1=-2$. The four normalized tests are
\[
 \frac{(\mathcal I,\dot{\mathcal I},\mathcal I_\alpha,
               \ddot{\mathcal I})}{C^2}
 =\big(\Phi,\ \Phi+z\Phi_z,\ \Phi_\alpha,\
             \Phi+3z\Phi_z+z^2\Phi_{zz}\big).
\]
The right side defines the tests on the zero face. In particular,
at $\Phi=\Phi_z=0$ the last two entries are $\Phi_\alpha$ and
$z^2\Phi_{zz}$.

On $[21/64,29/16]\times[1/2,2]$ in $(\alpha,z)$ the certificates
give, for $0\le\rho\le32$,
\begin{equation}\label{eq:p3}
 \Phi=\Phi_z=0\Longrightarrow
 \begin{cases}
 \Phi_\alpha<0,\ \Phi_{zz}<0,\ \alpha<7/8,\quad\text{or}\\
 \Phi_\alpha>0,\ \Phi_{zz}>0,\ \alpha>7/8 .
 \end{cases}
\end{equation}
For $\rho>0$ these are precisely the signs of $\mathcal I_\alpha$
and $\ddot{\mathcal I}$ at $\mathcal I=\dot{\mathcal I}=0$.
For $32\le\rho\le4096$, $1\le\alpha\le29/16$, $1/2\le z\le2$,
the tests exclude $\mathcal I=\dot{\mathcal I}=0$.

\step{Equations for the finite tests}
We set $x=z(1-r^2)$, $B_1=\sigma C$ in \eqref{eq:qvars}.
The sources for the equation and its first two derivatives
with respect to log amplitude are
\[
 p=(x-1)^2+\alpha-1,\quad q=\alpha/2+5x^2/2-3x,\quad
 q_2=\alpha/4+25x^2/4-9x/2.
\]
As before, we hold the numerical normalization $C$ fixed and
differentiate the full forcing. Let
$v_2=\ddot F/(B_1r)$, $v_\alpha=F_\alpha/(B_1r)$,
$n_2=\ddot{(\log g)}/B_1$, $n_\alpha=(\log g)_\alpha/B_1$.
Twice differentiating the equations gives
\begin{align*}
 r(v_2)_r&=q_2+2B_1rv^2/F^3-(2+1/F^2)v_2,&
 (n_2)_r&=2v_2/F^3-6B_1rv^2/F^4,\\
 r(v_\alpha)_r&=1-(2+1/F^2)v_\alpha,&
 (n_\alpha)_r&=2v_\alpha/F^3 .
\end{align*}
The initial values are $q_2(0)/3,1/3,0,0$ in the order of definition.
With all outside divisors frozen, take
$E_2=\dot E_1$, $E_\alpha=\partial_\alpha E$ in \eqref{eq:qpair}.
They satisfy
\[
 r(E_2)_r+4E_2=\tfrac12\sum(v_2m_r+v n_r),\qquad
 r(E_\alpha)_r+4E_\alpha=\tfrac12\sum v_\alpha m_r .
\]
For $\ddot{\mathcal I}/C^2$, apply the product rule to the
second integrand of \eqref{eq:qpair} using
\[
 (\dot u,\dot v,\dot m,\dot n,\dot G,\dot g)
      =(v,v_2,n,n_2,gn,B_1gn).
\]
For $\mathcal I_\alpha/C^2$ use that same integrand with
$v,n,E_1$ replaced by $v_\alpha,n_\alpha,E_\alpha$.
As in Section~\ref{sec:rows}, away from $C=0$ one may equivalently
use the undivided tests.

The files \file{core.gz} and \file{mid.gz} in S cover respectively
$\rho\in[0,4]$, $z\in[1/32,4]$ and $\rho\in[4,32]$,
$z\in[1/2,2]$. Their counts by strict test are
\[
 \begin{array}{crrrr}
 &\Phi\ne0&\Phi+z\Phi_z\ne0&
   \text{first row of \eqref{eq:p3}}&\text{second row}\\ \hline
{[0,4]}&150456&108691&2039&40355\\
{[4,32]}&289836&204610&14917&9746
 \end{array}
\]
On all 11,973 boxes meeting $\rho=0$ the checker uses the divided
formulas. The four counts on these boxes are $5272,4421,188,2092$.
It tests the two derivative signs together only when neither of the
first two exclusions succeeds. Thus the strict signs at a common
zero on this face are checked on closed boxes containing it.
The file \file{high.gz} gives 362 value and four derivative
exclusions for $32\le\rho\le4096$.
In S see \file{src/folds.cpp} and \file{src/core_replay.cpp}.

\step{Count for $0<\rho\le32$}
For $A_1=\alpha,B_1=-2$ in \eqref{eq:weak}, after removing a
positive constant and $\alpha^2$ the discriminant in $z$ is
\[
 2178515625\alpha^4-8334725000\alpha^3+11654725320\alpha^2
       -7110966240\alpha+1604597904 .
\]
There are exactly two real roots in $\alpha$. For each one,
$W=W_z=0$ determines a unique $z$. The isolating intervals are
\[
\begin{array}{cc}
\alpha&z\\ \hline
(.767747,.767748)&(1.34,1.35)\\
(1.419122,1.419123)&(.97,.98)
\end{array}
\]
The script \file{src/algebra.py} in S verifies the Sturm counts
and the nonvanishing of the leading coefficient of the linear
subresultant. Substitution of the root of this subresultant into
$W_\alpha,W_{zz}$ gives signs $-,-$ at the first point and $+,+$ at
the second. The script \file{proof/zero_face.py} also checks these signs.

Thus no common zero is on the rectangle boundary at $\rho=0$.
At positive strength Section~\ref{sec:apply} excludes multiple
zeros at $z=1/2,2$ and at $\alpha=21/64,29/16$.
The Jacobian determinant of $(\Phi,\Phi_z)$ in $(\alpha,z)$ is
$\Phi_\alpha\Phi_{zz}>0$ at every common zero by \eqref{eq:p3}.
By the implicit function theorem and compactness the number of
common zeros is constant over $[0,32]$. Indeed, any sequence of
additional zeros outside the implicit neighborhoods would have a
subsequence converging to another common zero. There is one on
each side of $\alpha=7/8$.
Denote their shapes in increasing order by $\alpha_-(\rho)$ and
$\alpha_+(\rho)$.

For fixed positive $\rho\le32$ the signs at both ends of the annulus
are uniformly positive on the shape interval by Section~\ref{sec:ends}.
At each threshold $\alpha'(z)=0$ and
$\alpha''(z)=-\Phi_{zz}/\Phi_\alpha<0$ on the zero curve.
Thus, starting with four simple zeros at $\alpha=21/64$, we lose
a pair at each threshold, still counting the double zero twice
at equality. The negative curvature $\Phi_{zz}$ at the first
identifies the middle pair. In particular the count is at most
two for $\alpha\ge1$.

For fixed $32\le\rho\le4096$ we decrease $\alpha$ from $29/16$ to
one. Strict positivity persists by the sign at the starting shape,
the endpoint signs and the exclusion of $\mathcal I=\dot{\mathcal I}=0$.

\step{Higher strength for $\alpha\ge1$}
By \eqref{eq:scale} we need only $1\le\alpha\le29/16$.
For $\rho\ge4096$ and $1/2\le z\le2$ the scaled forcing is
\[
 k[(t-\beta)^2+\mu],\qquad k=\rho z^{5/2}/\sqrt2\ge512,\quad
 \beta=1-1/z,\quad \mu=(\alpha-1)/z^2 .
\]
Since $|\beta|\le1$ and $0\le\mu\le13/4$, the forcing lies
between zero and $8k$ for $0\le t\le1$. Its integral is at least $kl^3/12$
on every interval of length $l$. Take $\tau=c=1/2$, $\delta=17/64$.
Then $a\ge\max(\sqrt{2t},kt^3/12)$ and
$\int_\delta^\infty144/(k^2t^6)\dd t<1/10$.
Thus $X_c\ge e^{-1/10}/\sqrt{2\delta}>1$,
$X/X_c\le(10/9)\max(1,\sqrt{\delta/t})$ and
$Y/X_c\le(10/9)\sqrt{\delta/t}$ up to $\tau$.
Integrating these bounds gives
\[
 N/X_c\le(10/9)
 \left[\sqrt\delta\left(\sqrt{\delta/(1-\delta)}+1\right)
               +\sqrt2-1/\sqrt{1-\delta}\right]<1.2.
\]
Since $a\ge k/96$ afterwards,
$\mathcal L_+\ge\sqrt2(1-(96/k)^2)>1.36$.
From $t_1=.01$ to $\tau$, integrate the equation for $f$ and use
Cauchy--Schwarz to obtain
\[
 \int_{t_1}^\tau f^{-2}\dd t
 \ge(k(.49)^3/12-\sqrt{2t_1})^2/.49>45(k/512)^2 .
\]
Consequently $Y_c<8\exp(-45(k/512)^2)$ and
$|Y_c\mathcal L_-|<.01$ by \eqref{eq:lrough}. This gives $D>0$
on the central amplitudes and excludes all multiple zeros by
localization. Continuing from $\alpha=29/16$ as before proves
positivity. This completes Proposition~\ref{prop:boundary}(1).

\subsection{Close roots in the vertex coordinate}\label{sec:axis}
\noindent\textbf{(2)} Consider $P(v)=v^2-A$,
$B\ge B_0$, $0\le A\le9/4$ with axis $-B$, turn $x$ and $L=B+x$.
By localization, a multiple zero must satisfy $-B/2<x<B$. We claim
that $X_e>Y_e$ at every zero. For $x<-B/2$ the forcing is positive,
so $D_-<0$. Otherwise, if $D_-\ge0$, \eqref{eq:pressure} would give
\[
 \int_0^L P(x-t)\dd t
 =L\big[(x-B/2)^2/3+B^2/4-A\big]<\sqrt{3L}.
\]
This is impossible. With $q=x/B\ge-1/2$ and $b_0=87/25<B_0$,
\[
 b_0(1+q)\big[b_0^2((q-1/2)^2/3+1/4)-9/4\big]^2>3 .
\]
The polynomial difference is positive at $-1/2$ and has no root
to its right by the Sturm test in A, \file{src/algebra.py}.

To bound the initial count at $B=B_0$ we exclude $\alpha\le\alpha_-(32)$
in this vertex range by determining the types of the four zeros.
At $\alpha=40/121$ and small $\xi=\rho/\sqrt2$, the first variation
of $j_\pm$ about $\sqrt{2t}$ is
\[
 \pm t^{-1/2}\int_0^t\sqrt s\,[(z-s)^2-2(z-s)+\alpha]\dd s
\]
in the original $z$ coordinate. Integrating
$(\log(X/Y))'=f^{-2}-a^{-2}$ gives
\[
 \log(X_e/Y_e)=\xi\sqrt2\,\frac{4\sqrt z}3
       \big(\alpha-8z/5+24z^2/35\big)+O(\xi^2).
\]
The expansion is uniform near each of the four positive roots of
$W$ by regularization at the turn. The bracket has signs
$+,-,-,+$ there by rational isolation in A, \file{src/algebra.py}.
By Lemma~\ref{lem:gap} the middle pair keeps its lower type while
$\rho$ goes to 32 at this shape and then $\alpha$ increases to the
first threshold $\alpha_-(32)$. Its double zero there has the
same type. Simplicity for $0<\alpha\le40/121$ also preserves the
types towards smaller shapes. Since the vertex range admits only
upper contacts, the initial count is at most two.

\step{Exclusion of the two outer ranges}
Take $T_0=1$, and use $(m,m_1)=(x^2-9/4,x^2-9/4)$ if
$x\le-5/2$, $L\ge5/2$, and $((x-1)^2-9/4,7/4)$ if $x\ge4$.
The force is at least $m$ initially up to one, and $a(t)\ge m_1t$
throughout. In the right range this follows by averaging the quadratic
to get $(t-3x/2)^2/3+x^2/4-A$.
The variation for constant forcing $m$ is the speed derivative.
Comparison gives $X_1=X(1)\ge m$ and, up to one,
$X(t)/X_1\le1+1/(m\sqrt{2t})$, $Y(t)\le1/\sqrt{2t}$.
On the rest,
\[
 t^2Y/(f^2 X_1)<1/1000 .
\]
Indeed $f\le1/m$ initially, so $Y(1)\le m e^{1-m^2}$.
For $t\ge1$ we have $1/f\le(|x|+t)^2+2$ by constant comparison.
On the left the exponential gains $e^{-m^2(t-1)}$ throughout,
giving the upper bound $[(|x|+1)^2+2]^2e^{1-m^2}$.
On the right use $f\le\sqrt{2t}+4(3/2)^3/3$ by bounding the
negative area of $P$. While $f\ge1$ on $[4x,5x]$ its derivative
is at most $1+9/4-9x^2$, so $f\le1$ by $K_0=5x+2$ and thereafter.
Extend the trajectory if necessary. The bound is now
$K_0^2[(x+K_0)^2+2]^2e^{1-m^2}$ since $6/K_0<1$.
Both bounds decrease with $|x|$ and suffice at the stated endpoints.

Using $\int_1^L K_L(t)t^{-2}\dd t
=q+(1-q^2)\operatorname{arctanh} q<2$, $q=\sqrt{1-1/L}$,
the section formula gives
\[
 \sqrt L D/X_1\ge1-\sqrt2/(m\sqrt{L(L-1)})
                          -2(m_1^{-2}+10^{-3})>0 .
\]
On the right $L>7$. The first two terms follow by integrating the
constant and inverse square root bounds up to one.

\step{Finite tests for the vertex}
The file \file{proof/boundary/axis.tree} covers the following sets. All rows
use $-5/2\le x\le4$, with a split at $5/2$ in the penultimate row.
\[
 \begin{array}{ccc}
 A&c&B\\ \hline
{[0,1]}&3&[111/32,\infty)\\
{[1,7/4]}&13/4&[111/32,\infty)\\
{[7/4,2]}&27/8&[111/32,\infty)\\
{[2,9/4]}&55/16&[111/32,8]\\
{[2,9/4]}&5&[8,\infty)
 \end{array}
\]
For the section $-c$, put $\tau=x+c$, $d=B-c$, $\nu=1/d$.
Use \eqref{eq:prefix}--\eqref{eq:split} with $T_0=\tau$.
The first test is $(c^2-A)f_c\le83/64$, $(c^2+6)f_c\ge1$.
It implies on the remaining interval, at $v=-c-s$,
\begin{equation}\label{eq:axbar}
 \frac{1}{v^2+6}\le f\le\frac{1.3}{v^2-A},\qquad
 a\ge a_c+(c^2-A)s.
\end{equation}
The upper barrier requires $2.6|v|\le(3/13)(v^2-A)^3$, valid for
$|v|\ge3$. For $h_i=Z_i/j_i^2$,
$(t h_i)'=h_i[1-t(3+2\sigma_i P j_i)/j_i^2]$.
This is negative for the lower branch by \eqref{eq:axbar} and
$t\ge1/2$. For the upper branch use $a\le\sqrt{2t}+t v^2<2t P(v)$,
since $v\le x\le-2v$ bounds the average of the square on $[v,x]$
by $v^2$ and $\sqrt{2/t}\le2<v^2-2A$.

Let $m=c^2-A$, $h=(10m/13)^2$, $q=c^2+6$. Upper bounds for
$\int_0^d K_d\en_i j_i^{-k}$, $k=2,3,4$, are
\begin{equation*}\tag{B.8a}\label{eq:axmom}
 J_{+,k}=\frac{2}{(k-1)m a_c^{k-1}},\qquad
 J_{-,k}=\frac{2q^k}{h-2k/c}.
\end{equation*}
These follow by \eqref{eq:decrease} applied to the majorants from
\eqref{eq:axbar}, $\en_-\le e^{-hs}$ and $v^2+6\le q e^{2s/c}$.
For each branch take $C=2J_3$, $E=C^2+6J_4$.
The bounds $g\le C$ and $|g_y|\le E$ imply
\begin{equation*}\tag{B.8b}\label{eq:axjets}
 \begin{aligned}
 &1-J_2\le R\le1,\qquad -CJ_2\le R_y\le C,\\
 &|R_{yy}|\le(C^2+E)J_2+6CJ_3+6J_4
 \end{aligned}
\end{equation*}
by differentiating the integral for $R$ twice.

Write $z_i=Z_i(\tau)$, $G_*=\sqrt d\,D$. The remaining tests
either exclude $G_*=0$ or $(G_*)_x=0$, or verify both
\[
 (G_*)_{xx}>0,\qquad
 \sqrt{1+\nu\tau}\sum_i z_i(J_{i,2}+\tau/j_{i,c}^2)<\sum_i z_i .
\]
The last inequality implies $D_B>0$ by \eqref{eq:endtrans}.
In this last case the checker also requires the computed upper
endpoint for $(G_*)_A$ at fixed $x,B$ to be negative. Since we vary
$B$ at fixed $A$, only the signs of $D_{xx}$ and $D_B$ at a multiple
zero enter the count.
The differentiation uses \eqref{eq:field} with $p=(x-t)^2-A$,
$P'=2(x-t)$ and $h=1$ in the second derivative source,
then \eqref{eq:fixed} and \eqref{eq:schwform}. On these intervals
$|p|\le25$, $\tau\le9$ and $m$ in \eqref{eq:field} is less than six.
The second derivative of $z_iR_i$ is
\[
 z_i\big[R_i(\beta_i^2+\dot\beta_i)+3z_i\beta_i(R_i)_y+
                                      z_i^2(R_i)_{yy}\big].
\]

In \eqref{eq:prefix} the checker subtracts a constant on the segment
$t\ge t_*=\tau/4$. Let $\widetilde U$ use $Z_i-z_i$ there, and let
$\Delta=3\tau/4$ at the point of evaluation. Then
\begin{equation*}\tag{B.8c}\label{eq:axsplit}
 G_*=\sum_i z_i[(R_i-1)+(1+\nu\Delta)^{-1/2}]
                                     -\nu\widetilde U/2 .
\end{equation*}
Since the splitting position in space is fixed during differentiation,
$\Delta$ is constant. We differentiate as in Section~\ref{sec:cert}.
On each cell we use the pointwise factor $2\tau q$ for $dt/dq$,
with $t=\tau q^2$. In particular, we subtract the constant times
this factor using its range over the cell before weighting.
The additional enclosure uses $Z_i(t)-z_i=\int_t^\tau h_i$ with
first and second derivative factors
$\beta_i-2Z_i/j_i$ and
$\beta_i^2+\dot\beta_i-6\beta_i Z_i/j_i+6(Z_i/j_i)^2$
at fixed position. Both representations are intersected.
The tree bisects $x,A$ and specifies $64\cdot2^j$ steps at each
leaf. The inner test bisects the interval of $\nu$ including zero,
intersecting it at a possible zero with the equation for $\nu$ from
\eqref{eq:axsplit} with $G_*=0$, since $\widetilde U>0$.
The checker for all six pieces is \file{proof/boundary/axis.cpp}.

Thus at a multiple zero $D_{xx},D_B>0$. On compact $B$ intervals
no new zeros can enter through the ends, by $B^2>A$ and the estimate
on the right. At fixed $A$ the argument in
Section~\ref{sec:motion} applies to $(D,D_x)$ in $(B,x)$,
since $D_BD_{xx}>0$ at a multiple zero. Thus the count cannot
increase with $B$. This proves the first assertion of
Proposition~\ref{prop:boundary}(2).

\subsection{The interval between the two roots}\label{sec:int}
\noindent\textbf{(3)} We return to $P(v)=v(v/H-1)$
with $H\ge6$, $b\ge1$, $0\le r\le H$.
Let $Q=q(r)=r(1-r/H)$, $n=1+r$, $m=1+Q$. We prove
\begin{equation}\label{eq:inside}
 \begin{array}{ll}
 D_r<0 &\text{at an upper contact if } Q\ge4,\\
 D_r>0 &\text{at a lower contact if } Q\ge8 .
 \end{array}
\end{equation}
At a section $T$, write $d=L-T$, $z_i=Z_i(T)$, $U$ as in
\eqref{eq:prefix} with $T_0=T$, and
$n_i=\partial_r\log Z_i|_t$, $\beta_i=n_i(T)-1/j_i(T)^2$.
We hold the section fixed in space during differentiation.
At a zero of $D$ we subtract the multiple $\beta_i\sqrt d\,D$ from
the differentiated identity. For the other index $j$ this gives
\begin{equation}\label{eq:both}
 \sqrt d\,D_r=\sum_k z_k^2 (R_k)_y+
    (\beta_j-\beta_i)z_jR_j-(U_r-\beta_i U)/(2d).
\end{equation}
Here and in the appendix $y$ in $(R_k)_y$ denotes that branch's
own entrance value.

\step{Position of the upper contacts}
Take $T=r+8n$. If $D_+\ge0$ and $(Q\ge4\ \text{or}\ r\ge10)$, then
$L>2T$. In fact for $\delta=1/(2m^2)$,
$a(\delta)\le1/m$ and \eqref{eq:pressure} yields
\[
             4m^2 L\ge X(\delta)/X_e\ge
                    \exp\left(\int_\delta^r a^{-2}\dd t\right).
\]
For $r\ge10$ the exponent is at least
$(r^2/6-3/2)^2/r>r^3/44$ by Cauchy--Schwarz applied to
$1/a=a'+q(r-t)$, and $e^{r^3/44}>72(1+r)^3$.
For $4\le Q\le r\le10$ we have $q(r-t)\ge Q-t$ on $[0,Q]$.
Integrating $a^{-2}\ge2(Q-t)(a'+q(r-t))-(Q-t)^2$ from $\delta$ to
$Q$ by parts gives the required lower bound $Q^3/3-1/2-2$. In
particular $b>17r$.

For $L\ge2T$ and $r\ge4$ we can use part of the proof of
Lemma~\ref{lem:remote} without assuming $b\ge20n$. Indeed, $|P|\le r$
up to $r$, $r/H\le1$, $n\ge5$, and $d\ge T$ suffices for
$K_L(T)\le\sqrt2$. We use only
$X(T)\ge e^{-6n^3}$, \eqref{eq:remoteY} and \eqref{eq:smallloss}.

\step{Upper direction}
Assume $Q\ge4$. For $t\le Q/2$, $a\le1/(Q-t)\le2/Q$ by comparison
and $X(t)\le t^{-1/2}e^{-Q^2t/8}$ by integrating from $t/2$ to $t$.
From $1/(4Q^2)$ to $Q/2$ integrate $(Q-t)^2$ to obtain
$X(Q/2)\le\sqrt2 Qe^{1/2-7Q^3/24}<10^{-6}$.
Up to $r$ we have $a\le5$. To see this, $q(v)\ge\min(v,H-v)/2$,
so the parts with $q<2$ have total length at most eight. On
$q\ge2$ the constant three is an upper barrier and before this
interval $a^2\le8$ by $(a^2)'\le2$. Thus
$\int_0^r X\le\sqrt{8\pi}/Q+25\cdot10^{-6}<1.3$.
The last unit has $q\le1$, so $a(r)\ge1/2$. By \eqref{eq:schwform}
at $t=r$ and $\partial_t\beta[X]=2X/a^3$ from there to $T$,
\[
                -Q^2-2\le\beta_+\le -Q^2+2\le-14 .
\]
Here the increment is at most $2X(r)/a(r)$ by $a'\ge1/a$.

On $[0,T]$, $n_+\ge\beta_+$, $n_-\ge-3/Q$.
Indeed $v_i=\partial_r j_i|_t$ satisfies
$v_i'=\sigma_i P'(r-t)-v_i/j_i^2$, $n_i'=2v_i/j_i^3$.
Since $P'(r-t)$ decreases, $n_+$ is minimal at an endpoint.
For $r\le H/2$, $n_-\ge0$. Otherwise put $t_2=2r-H$.
Up to $t_2$, $q(r-t)\ge Q$ and $-P'(r-t)$ is increasing with
integral zero. Since the integrating factor is positive and
increasing, the weighted integral is nonnegative. Hence $v_-(t_2)\ge0$
and it stays nonnegative thereafter. The possible earlier loss is bounded by
$\int_0^{t_2}2t/\max(\sqrt{2t},Qt)^3\dd t\le3/Q$.

We have $Y(1)\ge m/5$ by comparison with $Q-1$.
On $[0,r]$, $f\ge\max(\sqrt{2t},t^2/6)$ by the integral of $q$.
Thus $\int_1^r f^{-2}\le\log(5)/2+12/125<1$ by splitting at five,
so $Y\ge m/15$ up to $r$. It follows that
$U_-\ge mr/45$, $U_+\le1.3+9n\cdot10^{-6}$, hence $U_-\ge U/6$.
Differentiating at fixed $t$ and bounding the positive endpoint term
from below by zero, we obtain
\[
              U_r-\beta_+U\ge(14-3/Q)U_--3U/(2d)>2U .
\]
At a zero, \eqref{eq:split} and \eqref{eq:smallloss} give
$U/(2d)\ge .95X(T)$. Thus in \eqref{eq:both} the last term
is less than $-1.9X(T)$.

For the other terms use $c=8n$ and $(R_i)_y\le2J_{i,3}$ with
$J_{i,k}$ bounding the weighted integral of $\en_i/j_i^k$.
We may take $J_{+,3}=16/(5c^5)$ since $a(r+s)\ge s^2/2$.
For the lower branch use
\[
 J_{-,k}=2(2c^2)^k/(c^2/4-2k/c),\qquad k=2,3,
\]
by $f\le2/c$, \eqref{eq:remoteY} and \eqref{eq:decrease}.
Also $|\beta_-|\le10^4 n^5$ by \eqref{eq:schwform}, since
$|P'|\le4n$, $p(c)\le20n^2$ and $\int_0^T Y\le60mn$
by comparison on the first unit and monotonicity.
Using $X(T)\le1$, the errors involving $Y(T)$ divided by $X(T)$
are bounded by $10^{12}n^{14}e^{-26n^3}<.01$.
This proves the first row of \eqref{eq:inside}.

\step{Lower direction}
When $r\ge8$ and $D_-\ge0$, \eqref{eq:yarea} gives
$(b-r)L/2<\sqrt{3L}$ and hence $b<r+2\sqrt{3/L}<6r/5$.
In particular this holds for a lower contact with $Q\ge8$.
Here we take $T=r/2$, so $T\le d\le17r/10$, and set
$z=Y(T)$, $U_0=TQ^2\ge256$. By concavity $Q/2\le q(r-t)\le Q+t$
up to $T$. Comparison with constant forcing gives
\[
 z\ge Q/2,\quad f\ge\max(\sqrt{2t},Qt/2),\quad
 Y\le2Q+1/\sqrt{2t},\quad Y\le2Q\quad(t\ge Q^{-2}).
\]
For the last bound compare with $Q+Q^{-2}$ up to $Q^{-2}$.
Since $a\le2/Q$, $X(T)\le2Q e^{-Q^2 r/8}$ and
$\int_0^T X\le 5/Q$ by integration from $Q^{-2}$.
The section remainder has $|P|\le10r$, $1/a(T)\le2r$,
so $1/a\le10r$ from then on. Therefore
\[
 |R_+|\le1+2d(10r)^2,\qquad
 (R_+)_y\ge-4d(10r)^3\cdot2d(10r)^2 .
\]
From \eqref{eq:schwform}, $|\beta_+|\le10r^2$. The bound
$|v_-|\le t$ gives $|n_-|\le6/Q$, $|\beta_-|\le7/Q$.
Consequently $|X(T)R_+|/z<.001$ and the terms of
\eqref{eq:both} involving $X(T)$ after multiplication by $2d/z$
exceed $-.001$, using $10^7r^8e^{-8r}<.001$.

From $Y(t)-z=\int_t^T Y/f^2$,
\[
 \int_0^T(Y-z)\le\int_0^T tY/f^2\le(5/4+8\log U_0)/Q .
\]
Use $Y\le Q+Q^{-2}+1/\sqrt{2t}$ before $Q^{-2}$ and $2Q$
thereafter. It follows that
\[
 0\le U/(2dz)-(1-\sqrt{d/L})
           \le(25/4+8\log U_0)/(Q^2d)\le .20 .
\]
Since $5/22\le T/L\le1/2$, at a zero $.11\le R_-\le.51$.
Hence $(R_-)_y\ge.27/\sqrt d$ by \eqref{eq:holder}.

We detail the bound $\int_0^T X|n_+|\le150/Q^2$ to account for
the large inverse speed. In $u=Q^2t$ one has $Q|n_+|\le F_0(u)$,
where
\[
 F_0(u)=
 \begin{cases}
 22\sqrt u,&u\le1,\\
 22+\displaystyle\sum_{j=0}^3
 \frac{2\binom3j(1.71)^{3-j}u^{j+2}}{(j+2)512^j},&u>1 .
 \end{cases}
\]
Integrate $2u(1+u/512+1/\sqrt{2u})^3$ using $|v_+|\le t$
and $1/a\le Q+t+1/\sqrt{2t}$. For $u\le1$ the bracket is at most
$1.71/\sqrt u$. There $X/Q\le1/\sqrt{2u}$, and for $u\ge1$,
\[
 X/Q\le .71(e^{-(u-1)/2}+.001e^{-(u-1)/4}).
\]
Up to $Q^3/2$ the integrated rate is at least
$\int_1^u(1-v/Q^3)^2\dd v\ge(u-1)/2$ by $a\le1/(Q-t)$.
After that point the rate is at least $1/4$, with a surplus larger
than seven at the join. The integral of the product of the stated
bounds is less than 150 by factorial moments, verified in A,
\file{src/algebra.py}.

Finally, using $f\ge\max(\sqrt{2t},Qt/2)$ with a split at $8/Q^2$,
\begin{align*}
 \int_0^T Y(t)|n_-(t)-n_-(T)|\dd t
 &\le\int_0^T \frac{2t}{f(t)^3}(2Qt+\sqrt{2t})\dd t\\
 &\le(30+40\log(U_0/8))/Q^2 .
\end{align*}
Also $\int_0^T Y/(zf(T)^2)\le20/U_0$. The moving endpoint
contributes $1+X(T)/z$ and the weight derivative is negative. Combining
the estimates gives
\[
 \frac{U_r-\beta_- U}{z}\le1.001+
 \frac{2(215+40\log(U_0/8))}{Q^3}+\frac{20}{U_0}
 <.27Q\sqrt d-.001 .
\]
The last inequality holds at $U_0=256$ and follows thereafter by
differentiation using $Q\ge8$, $Q\sqrt d\ge\sqrt{U_0}$. Applying
\eqref{eq:both} with $i=-$ proves the second row of \eqref{eq:inside}.
The last assertion of Proposition~\ref{prop:boundary}(3) follows
from row U as explained after the proposition.

\subsection{Large separations and the section inequalities}\label{sec:wide}
\noindent\textbf{(2), continued.} It remains to prove the count for
$H\ge48$. We use a common argument for the ranges
\[
 \text{I}:\ 48\le H\le128,\qquad
 \text{II}:\ H\ge128 .
\]
A pair of constants separated by a comma in a column labelled I, II
will be used in this order. Define
\[
\begin{array}{c|cccccc}
 &A_1&A_2&J&\Lambda&k_0&c_0\\ \hline
 {\rm I}&21/2&9/2&12&4&24&10\\
 {\rm II}&9&17/4&H/3&H/16&64&12
\end{array}
\]
Write $w=H-v$ and $\lambda=r-H$. We need four short transitions.
On the right we use the coordinate $v-H$, turn $x=\lambda$ and
section $-c$ in that coordinate. On the left we use $v$ with
$x=r$. In both cases $h=1/H$, $\tau=x+c$, and $P$ in local
coordinates is $\eta v_{\rm loc}+hv_{\rm loc}^2$ with $\eta=1,-1$,
respectively. We use $U,V,W$ from \eqref{eq:prefix} with $T_0=\tau$
and $\nu=1/d$, allowing $\nu=0$. Let
\begin{gather*}
 a_s=a(\tau),\quad f_s=f(\tau),\quad X_s=X(\tau),\quad Z=Y(\tau),\\
 B=\beta[X_s],\quad C=\beta[Z],\quad\Delta=B-C,\quad
 S=\Sf[X_s],\quad S_-=\Sf[Z],\quad \delta=1/1024 .
\end{gather*}
These letters refer to the indicated section only.

For the four finite tests in I we use the full $h$ interval
$[1/128,\allowbreak 43/2048]$, which contains $[1/128,1/48]$.
In II we use $[0,1/128]$. Each interval of $\nu$ starts at zero.
In the table $\mu=1/32,1/64$ in I and II, respectively.
\begin{equation*}\tag{B.10a}\label{eq:widejobs}
\begin{array}{cclccc}
 \text{row}&\text{root}&x&c&\max\nu&\text{leaves I, II}\\ \hline
 0&\text{right}&[-A_1,-1]&12&\mu&360,\ 65\\
 1&\text{right}&[-1,4]&3&\mu&82,\ 37\\
 2&\text{right}&[-A_2,4]&12&\mu&110,\ 44\\
 3&\text{left}&[-4,A_2]&c_0&3/2,\ 1/16&411,\ 26
\end{array}
\end{equation*}
In Sections~\ref{sec:wide}--\ref{sec:match}, row numbers refer to
\eqref{eq:widejobs}. Row 0 gives the left part of the lower-contact
comparison and row 1 gives its curvature estimate in
Section~\ref{sec:wlow}. Row 2 controls the transfer in
Section~\ref{sec:wtransfer} and the upper contacts in
Section~\ref{sec:wup}. Row 3 treats the left end in
Section~\ref{sec:wleft}. Each row is checked throughout its own box,
including overlaps.

Rows 0--2 satisfy $1/2<U<100$, strengthened to $1<U<100$ in II.
In I they have $|V|\le4096$. Rows 0 and 2 satisfy
\begin{equation}\label{eq:wcommon}
 X_s\le2^{-96},\quad 1/16\le a_s\le a_*,
 \quad |B|,|C|\le128,\quad |S|,|S_-|\le8192,
\end{equation}
where $a_*=3/16,1/8$. The other tests are as follows.
\begin{enumerate}
\item[(0)] $.75<Z<12$, $U<32Z$, $V-CU<\theta Z^2$ with
$\theta=17/8,3$.
\item[(1)] $\Sf[U]>S_-+1/16$.
\item[(2)] $Z\le6$ and at least one row of
\begin{equation}\label{eq:woptions}
 \begin{array}{ll}
 \Delta<-1/64,&V-(B+\delta)U+k_0(-\Delta-\delta)Z>1/8,\\
 \Delta>\theta_1,&V-(B-\delta)U-k_0(\Delta-\theta_2)Z<-1/8,\\
 Z<\theta_3,\ S-S_->\theta_4,&
             \Qf_{C,S-\delta}[U]-k_0 Z/4<-1/8
 \end{array}
\end{equation}
holds. Here $(\theta_1,\theta_2,\theta_3,\theta_4)$ equals
$(1/8,1/16,9/4,11/8)$ in I and $(1/64,4\delta,2,3/4)$ in II.
\item[(3)] $X_s\le8$, $Z\le2^{-96}$, $1/16\le f_s\le1/8$,
$|B|,|C|\le256$. In I, $X_s\ge2^{-64}$, $a_s\ge38$ and
either $.98 X_s>\nu U/2$ or $V>(B+1/64)U$.
In II, $X_s\ge2^{-70}$, $a_s\ge60$ and either $.98 X_s>U/32$
or $V>(B+1/64)U$.
\end{enumerate}
{\raggedright The finite proofs are \file{intermediate.tree}, \file{section.tree}
in A and the checkers \file{intermediate.cpp},
\file{section.cpp} in \file{proof/boundary}. They use precisely \eqref{eq:field},
\eqref{eq:fixed}, \eqref{eq:schwform} and the splitting rule of
Section~\ref{sec:cert}, with $|P|\le14$, $\tau\le17$ and thus
$m<6$ in \eqref{eq:field}. They bisect $x$ in both intervals and
$h=1/H$ in I. In II the quadratic evaluation uses the full
interval $[0,1/128]$ for $h$ without division by $h$. A digit $j$
specifies $64\cdot2^j$ steps. We apply the weight separately at
each step. In I we cover the $\nu$ interval by eight equal closed
pieces for rows 0 and 1, by 96 pieces of length $1/64$ for row 3,
and in one piece for row 2. In II the whole
interval is used. The machine constant for $.98$ is rounded below
the stated number, giving the stronger test.
\par}

\subsection{Localization and the left end for large separations}\label{sec:wleft}
We first assume $b\ge2H/9$ and later extend the count down to $H/9$.
The two outer ranges follow from Lemma~\ref{lem:endpoints}.
For $r\le A_1$ there can be no lower contact. For $r\le0$ this follows
by comparison. For $0\le r\le A_1$ the inequality
\[
          (1/2+2/27)b^2-r^2/2>\sqrt{3(b+r)}
\]
holds even at $b=32/3,r=21/2$ and contradicts \eqref{eq:yarea}.
On $[A_1,H-A_1]$ one has $Q\ge8$. On $[A_2,H-A_2]$ one has
$Q\ge4$. Hence \eqref{eq:inside} gives the interior directions.
All upper contacts with $\lambda\ge4$ are upward by
Lemma~\ref{lem:outer}.

On $[-4,A_2]$ use row 3. The distance $d=b-c_0$ is at least
$2/3$ in I and exceeds 16 in II. With $a_0=38,60$ respectively,
comparison from the section gives
\[
 a\ge a_0+c_0 u,\qquad
       1/[16(1+u/c_0)^2]\le f\le1/8
\]
for distance $u\ge0$ from it. In fact $8\le P(-c_0-u)\le
16(1+u/c_0)^2$. As in \eqref{eq:axmom}, use
\[
 J_{+,k}=\frac2{c_0(k-1)a_0^{k-1}},\qquad
 J_{-,k}=\frac{2\cdot16^k}{64-2k/c_0},\quad k=2,3.
\]
Then $X_s R_++ZR_->.99X_s$ since $Z/X_s\le2^{-26}$.
At a zero, $U/(2d)>.99X_s$ and row 3 gives $V-BU>U/64$.
In \eqref{eq:both} divide by $X_s$. The upper entrance term is at
most $16J_{+,3}<.002$, and the two lower terms have combined
absolute value below $.001$ using $|C-B|\le512$,
$|R_-|\le1+J_{-,2}$ and $|(R_-)_y|\le2J_{-,3}(1+J_{-,2})$.
Thus each such contact is strictly downward.

\subsection{Transfer to a common section near the right root}\label{sec:wtransfer}
For lower contacts we now allow $b\ge H/9$. By
Lemma~\ref{lem:endpoints}, $b<H/2+13/H$ and $r<2H+8$, so $L<5H$.
For $\lambda\ge4$ we can use the supersolution estimate in the proof
of Lemma~\ref{lem:window}, which needs only $D_-\ge0$ and $\lambda\ge3$.
It gives $e^{\lambda^3/3-1}\le2L\lambda^2<10H\lambda^2$.
This is impossible for $\lambda\ge\Lambda$
in either interval, by testing at 4 with $H\le128$ in I and at
$H/16$ with $H\ge128$ in II, then differentiating. We shall use
the same section $w=J$ on the entire range $-A_1\le\lambda\le\Lambda$.
Put
\[
 T_c=J+\lambda,\quad d=b+H-J,\quad X_c=X(T_c),\quad Y_c=Y(T_c).
\]
Let $N_0$ denote the integral in \eqref{eq:prefix} up to $T_c$
with this $d$. Write
\begin{equation}\label{eq:wlower}
 N=N_0-2d X_c R_+,\qquad M=N/(2d Y_c),\qquad
 \sqrt d\,D=Y_c(R_- -M).
\end{equation}
The entrance functions here start at $w=J$.

In I, $124/3\le d\le181$ and $N_0=U$ at $c=12$.
In II, $7H/9\le d\le7H/6+13/H$.
For both intervals
\begin{equation}\label{eq:werror}
 \sum_{i=0}^2|\partial_r^i(N-N_0)|<
 \begin{cases}10^{-13}&\text{in I},\\ H^{-130}&\text{in II}.\end{cases}
\end{equation}
\step{Error in I}
We use rows 0 and 2. On the rest of the upper branch $1/a\le128$
by comparison since the opposing force is at most
$H/4$. With $J_{+,k}=362\cdot128^k$ the bounds in
\eqref{eq:axjets} give $|R_+|\le7\cdot10^6$,
$|(R_+)_y|\le2\cdot10^{16}$ and
$|(R_+)_{yy}|\le5\cdot10^{25}$. Substitute \eqref{eq:wcommon}
and $a_c'=X_c$ in the product derivatives of \eqref{eq:wlower}.

\step{Error in II}
We first show that
\begin{equation}\label{eq:wx}
                         X_c\le H^{-200}.
\end{equation}
At $w=H/8$, $a\le\sqrt{3H/8}+(1/2+1/48)H^2/256<3H^2/1024$.
On $[H/8,H/3]$ while $a>16/H$ its derivative is below $-3H/64$,
so on the last $7H/48$ we have $a\le16/H$. By constant comparison
up to the first unit and monotonicity $X\le3H$ from there.
Hence $X_c\le3H\exp(-7H^3/12288)\le H^{-200}$.
The bounds are strict at $128$ and improve by logarithmic
differentiation. These estimates do not use $b$.

For the error in II the following coarse polynomial bounds suffice.
Up to $T_c\le2H$ we have $|P|\le2H$, $|P'|\le2$.
The fixed-time derivatives $v_1=j_r$, $v_2=j_{rr}$ satisfy
\[
 v_1'=\sigma P'-v_1/j^2,\qquad
 v_2'=2\sigma/H-v_2/j^2+2v_1^2/j^3
\]
in the distance variable. Thus $|v_1|\le2t$ and
$|v_2|\le2t/H+\int_0^t 8s^2/j^3\dd s$.
Using $1/j\le2H+1/\sqrt{2t}$,
$\partial_t(\log Z)_r=2v_1/j^3$ and
$\partial_t(\log Z)_{rr}=2v_2/j^3-6v_1^2/j^4$ gives
$|(\log Z)_r|\le H^{10}$, $|(\log Z)_{rr}|\le H^{15}$.
For example on $[0,(8H)^{-2}]$ use $1/j\le1/\sqrt t$,
$|v_2|\le2t/H+6t^{3/2}$ and afterwards $1/j\le8H$.
The same estimates, or \eqref{eq:schwform} with
$Z\le2H+1/\sqrt{2t}$, give $|\beta|,|\Sf|\le H^{20}$ at $T_c$.
The bound for $N_0$ and its first two derivatives is $H^{30}$,
by the fixed-time formula with the moving endpoint. On the remainder
$1/a\le8H$, so use $J_{+,k}=4H(8H)^k$ in \eqref{eq:axjets} to bound $R_+$ and both
entrance derivatives by $H^{20}$. Equations~\eqref{eq:wx} and
\eqref{eq:wlower} now yield \eqref{eq:werror}.

In II, rows 0 and 2 give additional estimates between $w=12$ and $J$.
We have $1/(2w)\le a\le1/8$ by comparison since $w(1-w/H)>8$.
Thus
\begin{equation}\label{eq:wcarry}
 \begin{gathered}
 X\le2^{-96}e^{-64(w-12)},\\
 |\beta[X]-B|+|\Sf[X]-S|<10^{-18}.
 \end{gathered}
\end{equation}
For the second bound use the exact formulas
\begin{equation}\label{eq:wdiff}
      \partial_t\beta[Z_i]=2Z_i/j_i^3,\qquad
      \partial_t\Sf[Z_i]=-6Z_i^2/j_i^4
\end{equation}
from \eqref{eq:fixed}. The integral of
$2(2w)^3 X+6(2w)^4 X^2$ from 12 to infinity with the displayed
majorant is less than $10^{-18}$. The integral of $X$ and its first
two turn derivatives over these fixed spatial positions with any
fixed weight of modulus at most one is likewise less than $10^{-18}$
by \eqref{eq:wcommon}. In row 0,
$f\ge w^2/2-w^3/(3H)-81/2\ge w^2/10$ on $[12,J]$.
Thus $Y_c\ge Z\exp(-100/(3\cdot12^3))>.98Z$ and
$0\le\beta[Y_c]-C\le2000Z/(5\cdot12^5)<.02$.

\subsection{Lower contacts near the right root}\label{sec:wlow}
We first prove strict upward crossing on $[-A_1,-1]$ in $\lambda$.
In I use row 0 directly. In II the part of $N_0$ to $w=12$ is
$\alpha_* U$ with $\alpha_*=(d/(d+J-12))^{3/2}>1/2$,
$\nu=1/(d+J-12)$. In either interval the bound on $\nu$ holds
already at $b=H/9$. In II the part from there to $J$ for $Y$ has
logarithmic derivative at most $\beta[Y_c]$, by \eqref{eq:wdiff}
and the fixed spatial weight. The part for $X$ is bounded by
\eqref{eq:wcarry}. Hence $N>0$ and
\begin{equation}\label{eq:rowzero}
 0<M<.40,\qquad
 N'-\beta[Y_c]N<
 \begin{cases}2.13 Z^2&\text{in I},\\3.01 Z^2&\text{in II}.\end{cases}
\end{equation}
For the first inequality we use
$(32Z+10^{-10})/(2dZ)$ in I and
$(32Z+(H/3)Z+10^{-10})/(2d\cdot.98Z)$ in II.
For the second we use $V-CU$ or $\alpha_*(V-CU)$, respectively,
with errors less than $10^{-10}$ by \eqref{eq:werror} and \eqref{eq:wcarry}.

At a zero write $y=f(T_c)$ and $l=R_-=M$. Then
\[
                    (R_-)_y>\gamma/\sqrt d,\qquad
                 \gamma=.17,\ .18\quad\text{in I, II}.
\]
If $l\ge.1$, the minimum of $l^{5/8}(1-l)^{3/2}$ on $[.1,.4]$
occurs at an endpoint, since the only interior critical point
$5/17$ is a maximum. The bound then follows from \eqref{eq:holder}.

Otherwise write $K=K_d$, $\en=\en_-$. In I the initial speed at
$w=12$ exceeds
$(12^2-10.5^2)/2-(12^3-10.5^3)/(3H)>12$ (with the first comparison
strict by the positive reciprocal term). On the first half of the
remaining interval $w\le3H/4+6+13/(2H)$, hence $q(H-w)\ge5$
by the two endpoints and $f\ge12+5u$ for distance $u$ from $J$.
In II the first half stays in $[H/3,H]$ in $w$ and $f\ge w^2/16$
by the bound
$f\ge w^2/2-w^3/(3H)-81/2$ used after \eqref{eq:wdiff}. Therefore
\[
 \int_0^{d/2} K\en/f^2\le e_0,\qquad
 e_0=.024,\ .01
\]
by $\sqrt2/(5\cdot12)$ and $\sqrt2\,256/(3J^3)$ respectively.
On the second half the weighted mass exceeds $.9-e_0$ and
$\en\ge1-e_0-1/\sqrt2$ since $K\ge\sqrt2$ there.
By \eqref{eq:order}, reversing the order for $g$ as in
\eqref{eq:holder}, and H\"older's inequality,
\begin{align*}
 (R_-)_y&\ge2\int_{d/2}^d(K-1)\en^2/f^3\\
 &\ge2(1-1/\sqrt2)\sqrt{1-e_0-1/\sqrt2}\,
                       (.9-e_0)^{3/2}/\sqrt{2d}.
\end{align*}
This proves the claimed lower bounds. The two final comparisons are
\[
 .34\sqrt{124/3}>2.13,\qquad .36\sqrt{7\cdot128/9}\cdot.98^2>3.01.
\]
Thus \eqref{eq:rowzero} implies $2dY_c^2(R_-)_y>N'-\beta[Y_c]N$
and $D_r>0$.

\step{Curvature on the remaining interval}
For $-1\le\lambda\le\Lambda$ we claim
\begin{equation}\label{eq:wlcv}
                     N>0,\qquad \Sf[N]>\Sf[Y_c].
\end{equation}
For a positive sum or integral with fixed positive measure we use
the identity
\begin{equation*}\tag{B.19a}\label{eq:meanS}
 \Sf\left[\int Z_\theta\dd\mu\right]
       =\mathbb E\Sf[Z_\theta]+\tfrac32\operatorname{Var}(\beta[Z_\theta]).
\end{equation*}
We take the expectation with respect to the probability measure
proportional to $Z_\theta\dd\mu$. The identity follows by expanding
the definition whenever we can differentiate twice under the integral.

In the next comparison each $\Sf$ uses derivatives in $r$ at
fixed spatial position $w=t-\lambda$. We have
\begin{equation}\label{eq:ssbase}
 \Sf[Y_c]\le S_0=-P(r)^4/2-3P(r)P'(r),\qquad
 \Sf[X(t)]\ge S_0\quad(0<t\le T_c).
\end{equation}
The upper correction to $S_0$ in \eqref{eq:schwform} is positive,
since $P'>0$ before the section. For the lower correction at $w=3$,
\[
 \Theta=P^2/2+P/f+3/(2f^2)-f P'(H-3)<0 .
\]
Indeed, starting at $w_0=\max(-\lambda,0)$, we compare with the
solution $j_0$ of initial speed zero. For $0<u=w-w_0\le1$,
\[
 j_0(u)\le\sqrt{2u}+2u,\qquad
 \int_0^1\frac{\dd u}{j_0(u)}\ge\frac1{\sqrt2+2}.
\]
Integrating $w-w^2/H$ from $w_0$ to $3$ therefore gives
$f\ge9/2-9/H-1/2+1/(\sqrt2+2)>4.10$.
For $f\ge4.10$ the expression $\Theta$ decreases. At $4.10$ the
first and last terms sum to $.4-2.4/H+40.5/H^2\le.4$ and
the others sum to less than $-.59$. The integral term in
\eqref{eq:schwform} is nonpositive for this sign. Now apply
\eqref{eq:wdiff}.

On $-1\le\lambda\le4$ split $N_0$ at $w=3$. The initial part is
the row 1 integral multiplied by the fixed factor
$(d/(d+J-3))^{3/2}>1/2$. Row 1 and \eqref{eq:wdiff} give an excess
of more than $1/16$ in its Schwarzian over $\Sf[Y_c]$. Both
remaining integrands at each fixed spatial position have
Schwarzian at least $\Sf[Y_c]$ by \eqref{eq:ssbase} and
\eqref{eq:wdiff}. Thus
\[
 N_0(\Sf[N_0]-\Sf[Y_c])>1/64\ \text{in I},\qquad
 N_0(\Sf[N_0]-\Sf[Y_c])>1/32\ \text{in II}.
\]
In I we have $N_0=U>1/2$ by row 2. In II $N_0>1/2$ by row 1.

\step{Extension beyond four in II}
At a test point $4\le\lambda_0\le H/16$ choose the section
$w_*=-\lambda_0/2$ and keep it fixed. The upper limit of the
initial integral $U_1$ with weight $\omega=(1+(T_c-t)/d)^{-3/2}$ is
\[
 t_1(\lambda)=\lambda+w_*,\qquad
 t_1(\lambda_0)=\lambda_0/2,\qquad t_1'=1 .
\]
Here $P\in[\lambda/2,13\lambda/12]$,
$0<P'\le m=6/5$, and both speeds increase (for $f$ use $1/P$
as increasing upper barrier). The smallest weight on the initial
part exceeds $.51$ and is at least $.9$ times its maximum by
$t_1/d\le3/56$. Since $X\ge\lambda/2$ there, $U_1>2$.

Let $v_1,v_2$ denote the first two turn derivatives of $j_i$ at
fixed $t$ and $n_1,n_2$ those of $\log Z_i$. Since the speeds
increase, the variational equations give
\[
 |v_1|\le m\min(t,j^2),\qquad v_2\ge-2j^2/H,
\]
\[
 n_2\ge-(4/H)\int_0^t j^{-1}\dd s-6m^2t\ge-6\lambda.
\]
Use $\int_0^{t_1}1/a\le\sqrt\lambda$,
$\int_0^{t_1}1/f\le2/\lambda+13\lambda^2/24$.
For $X$, $0\le n_1\le6m/\lambda$ by integrating
$2mt/\max(\sqrt{2t},\lambda t/2)^3$, splitting at $8/\lambda^2$.
For $Y$, $-2m\int_0^t1/f\le n_1\le0$.
By $(fY)'=-PY$, reversal of integrals gives
$\int_0^{t_1} Y|n_1|\le(4m/\lambda)\int_0^{t_1}Y$.
The weighted average of $|n_1|$ is at most $8/\lambda$.
The weight logarithmic derivative is bounded by $2/H$ in modulus
and the endpoint term divided by $U_1$ by $1/(.9t_1)$.
Hence $|\beta[U_1]|\le12/\lambda$.

In the second derivative, the interior multiplier
$n_2+n_1^2+2(\omega_r/\omega)n_1+\omega_{rr}/\omega$
is at least $n_2$. The endpoint terms at $t_1$ are
\[
 \omega Z_i\left(2n_1-1/j_i^2-3/[2(d+T_c-t_1)]\right).
\]
For $X$ the bracket is at least $-16/\lambda^4-2/H$. For $Y$
use $|n_1|\le2\lambda^2$, $1/f\le2\lambda$ by constant comparison
and $Y/X\le4e^{-\lambda^3/8}$ by \eqref{eq:out1}. Together these
terms divided by $U_1$ exceed
\[
 -(16/\lambda^4+2/H+36\lambda^2 e^{-\lambda^3/8})/(.9t_1)>-1 .
\]
Thus $\Sf[U_1]\ge-6\lambda-1-216/\lambda^2>-\lambda^4/4$.
By \eqref{eq:ssbase}, $\Sf[Y_c]\le-\lambda^4/2$ here.
We apply \eqref{eq:meanS} to $U_1$ and the two remaining integrals
over $[w_*,J]$. There $\omega=(1+(J-w)/d)^{-3/2}$, so the measure
$\omega\dd w$ is fixed for both integrals. By \eqref{eq:ssbase} and
\eqref{eq:wdiff} we obtain $N_0(\Sf[N_0]-\Sf[Y_c])>1/2$.

To pass from $N_0$ to $N$ in all cases, evaluate
$N''-3(N')^2/(2N)-N\Sf[Y_c]$. By \eqref{eq:werror} the change
in I is below $.001$ using $N_0>1/2$, $|V|\le4096$,
$|S_-|\le8192$ in row 2. In II it is at most $H^{-60}$ by the
polynomial bounds above. This proves \eqref{eq:wlcv}.

\step{Counting the lower contacts}
At fixed $w=J$, $y'=Y_c>0$. By \eqref{eq:chain} applied to
$N=2dY_c M$, \eqref{eq:wlcv} gives $(M^{-1/2})_{yy}<0$.
On the upper interval where $R_->0$, Lemma~\ref{lem:convex} gives
$(R_-^{-1/2})_{yy}>0$. Thus $M^{-1/2}-R_-^{-1/2}$ has negative
second derivative and has exactly the sign and multiplicity of
$D$ at its zeros. Outside that positivity interval $D<0$.
At a multiple zero, $D_{rr}<0$ since $y'=Y_c>0$ and the change
from $R_--M$ to $M^{-1/2}-R_-^{-1/2}$ has a positive factor at
equality. There is at most one downward crossing here, counting
a double maximum of $D$ once in each direction. All earlier lower
contacts for $b\ge2H/9$ cross upward. The proof also applies on
$[-A_1,\Lambda]$ for $H/9\le b\le2H/9$.

\subsection{Upper contacts near the right root}\label{sec:wup}
We consider $-A_2\le\lambda\le4$ and $b\ge H/9$. An upper contact
requires $L>10^{24}$ in I and $L>H^{100}$ in II. In I we take
$t=1/100$ in \eqref{eq:pressure}. We have $X_e\le2^{-96}$ by row 2
and $X(t)\ge5e^{-3}$ by comparison with forcing $-5$.
Indeed $|P|\le5$ initially and $a\ge\sqrt{2t}-5t$ there.
In II take $t=(8H)^{-2}$ and use $X_e\le H^{-200}$
by \eqref{eq:wx}, $X(t)\ge e^{-3}/\sqrt{2t}$ by
$a\ge\sqrt{2t}-2Ht$. These variation estimates follow by the
integration in Lemma~\ref{lem:remote}. Hence $b>20n$,
$n=1+r$, and Lemma~\ref{lem:remote} gives $D_b>0$ at all
these contacts.

We choose $T=r+8n$ at the test point and then hold the section $r-T$
fixed. Let $D_0=L-T$, $\omega_*=(1+(T-t)/D_0)^{-3/2}$.
With entrance functions at $T$ we have
\[
 \begin{gathered}
 \sqrt{D_0}D=E-N_* /(2D_0),\quad E=X(T)R_+,\\
 N_*=\int_0^T\omega_*(X+Y)-2D_0 Y(T)R_- .
 \end{gathered}
\]
Use row 2 at $w=12$, $\tau=\lambda+12$, and set
\[
 \alpha_*=\left(\frac{D_0}{D_0+T-\tau}\right)^{3/2},\qquad
 I=\int_\tau^T\omega_*\en,\qquad \en=Y/Z .
\]
Here $\nu=1/(D_0+T-\tau)$, $\alpha_*>.99$ and both quantities
are independent of the turn in the differentiation. We have
\begin{align}
 |\beta[E]-B|+|\Sf[E]-S|&<10^{-8},\notag\\
 N_*=\alpha_* U+ZI+\xi,\qquad
 |\xi|+|\xi'|+|\xi''|&<10^{-10} .\label{eq:wwerr}
\end{align}

To check this, from $w=12$ to $T$ we have $T\le20H$ and
$1/j\le10^3H$ by constant comparison on the whole preceding
interval ($|v|\le9H$). In I, \eqref{eq:wdiff} bounds the added
logarithmic derivative for $X$ by
$40H(10^3 H)^3 2^{-96}<5\cdot10^{-9}$ and the added Schwarzian
in modulus by $120H(10^3H)^4 2^{-192}$. The integral of $X$
and the absolute values of its first two derivatives with weight
$\omega_*$ have sum at most $20H\cdot2^{-96}\cdot10^5$ by
\eqref{eq:wcommon}. In II first apply \eqref{eq:wcarry} to $J$,
then the same estimates with $H^{-200}$ in place of $2^{-96}$.
For $R_+$ from $T$, $a(r+s)\ge s^2/2$ for $s\ge8n$, giving
$J_{+,k}\le2^{k+1}/((2k-1)(8n)^{2k-1})$. Thus $R_+\ge.9$ and
its first two entrance derivatives have absolute values at most one.
By \eqref{eq:chain} the resulting changes contain the factor
$X(T)$ or its square. The contribution of the lower endpoint term
and its first two derivatives follows from \eqref{eq:tinyuniv}.
This proves \eqref{eq:wwerr}.

\step{An integral bound on the lower branch}
With $y=f_s$ and $g=(\log\en)_y$,
\begin{equation}\label{eq:wint}
 \begin{gathered}
 I>H/2\ge k_0,\quad
 \int_\tau^T\omega_*\en g\le e_1 I+16/(5H),\\
 \int_\tau^T\omega_*\en g^2\le2e_1^2 I+8/3 ,
 \qquad e_1=.0066,\ .00016\quad\text{in I, II}.
 \end{gathered}
\end{equation}
Indeed on $12\le w\le5H/4$,
$f\ge w^2/2-w^3/(3H)-A_2^2/2\ge w^2/16$ by checking
$w^2(7/16-w/(3H))$ at the two ends. In II up to $H/4$ we can
use $f\ge w^2/4$. Thus $\en\ge\exp(-256/(3\cdot12^3))>.95$,
and the weight exceeds $.99$. These give $I>H/2$. Also
$g\le8192/(5\cdot12^5)<.0066$ in I and
$g\le128/(5\cdot12^5)+8192/(5\cdot32^5)<.00016$ in II on that part.

Thereafter $p=P(v)\ge5H/16$ increases with distance and $1/f\le p$
by comparison from the starting point. On this segment alone we
use $\en,g$ for the new entrance data. For the variation measured
from this entrance, \eqref{eq:restart} gives $\int\en g\le16/(5H)$. Moreover
$g(s)\le2p(s)(1-\en(s))$ since $\en'=-\en/f^2$ and $p$ is
nondecreasing. From $(f\en)'=-p\en$ we have
$\int_s^{s_{\rm end}}\en\le f(s)\en(s)/p(s)$.
Reversing the order after writing $g^2$ as the integral of its
derivative gives
\[
 \int\en g^2\le\int4g\en^2/(pf^2)
         \le8\int\en^2(1-\en)/f^2\le4/3 .
\]
Transferring back to the original entrance multiplies $\en$ and the
new increment in $g$ by factors at most one. Use
$(a+b)^2\le2(a^2+b^2)$ to obtain \eqref{eq:wint}.

\step{Direction of a multiple zero}
If $D=D_r=0$, then $N_*=2D_0E>0$ and $N_*'-\beta[E]N_*=0$.
At each fixed spatial point of the long segment
$\beta[Y]=C+Zg$ and $\Sf[Y]\le S_-$ by \eqref{eq:wdiff}.
Under the first alternative of \eqref{eq:woptions},
\begin{align*}
 N_*'-\beta[E]N_*
 &\ge\alpha_*[V-(B+\delta)U]+(-\Delta-\delta)ZI-10^{-6}>0 .
\end{align*}
In the second alternative, $6(e_1+32/(5H^2))+10^{-8}<\theta_2$
in both cases, so \eqref{eq:wint} gives
\[
 N_*'-\beta[E]N_*
 \le\alpha_*[V-(B-\delta)U]-(\Delta-\theta_2)ZI+10^{-6}<0 .
\]
These exclusions of the first two rows of \eqref{eq:woptions}
use $I>k_0$ and $.99<\alpha_*\le1$. Thus the third row holds.
By linearity of \eqref{eq:Q},
\begin{align*}
 \Qf_{C,S-\delta}[ZI]
 &\le Z\left[(-\theta_4+\delta)I+
             \tfrac32\theta_3^2(2e_1^2 I+8/3)\right]\\
 &<-ZI/4.
\end{align*}
The error from $\xi$ is below $10^{-5}$ by \eqref{eq:wcommon}
and \eqref{eq:wwerr}. It follows that
\[
 \Qf_{C,S-\delta}[N_*]
       \le\alpha_*(k_0 Z/4-1/8)-ZI/4+10^{-5}<0 .
\]
Thus $\Sf[N_*]<S-\delta<\Sf[E]$. Since $D_0$ is fixed when
differentiating, \eqref{eq:diffscale} with $c=1/(2D_0)$ gives
$\sqrt{D_0}D_{rr}=E(\Sf[E]-\Sf[N_*])>0$.

\subsection{Matching and counting for large separations}\label{sec:match}
To connect the two counts, fix $H$ and take $H/9\le b\le2H/9$.
If a multiple zero satisfies $r\le(H-b)/2$, then
$r>H/4-b/2\ge3b/13$ by $z>1/2$ in Proposition~\ref{prop:boundary}(1),
contrary to row U in \eqref{eq:four}. Otherwise $r>H/3>A_1$.
We apply \eqref{eq:inside}
up to the respective right neighborhoods and Lemma~\ref{lem:outer}
beyond them for the upper type. In $-A_2\le\lambda\le4$ upper
contacts require $L>10^{24}$ in I or $L>H^{100}$ in II, impossible
here. The lower type is covered on $[-A_1,\Lambda]$ by
\eqref{eq:rowzero} and \eqref{eq:wlcv}, with no possible contacts
farther right. To exclude even its double maximum, evaluate at
$\lambda=-1$. From $J$ to the axis, $w\le4H/3$ and
\[
            f\ge w^2/2-w^3/(3H)-1/2\ge w^2/20 .
\]
Thus $R_-\ge1-800/(3J^3)>.84$ by \eqref{eq:decrease}.
But $M<.40$ by \eqref{eq:rowzero}, which did not require a zero.
The strictly concave comparison starts positive there and can only
have a simple downward zero to the right. Hence there are no
multiple zeros in this parameter strip. The four simple zeros at
$b=H/9$ persist to $2H/9$ by the endpoint signs and compactness.

\step{Counting beyond the strip}
For $b\ge2H/9$ we count downward crossings, counting a double extremum
of $D$ once in each direction. The lower type contributes at most
one downward crossing. At $b=2H/9$ the upper type can also contribute
at most one. Indeed, all its possible
downward crossings are to the left of $H-A_2$ and there are no
upward crossings of this type there. There is no lower contact for
$r\le A_1$. For $A_1\le r\le H-A_2$ an upper contact requires
$b>17r$ by the upper-contact estimate in Section~\ref{sec:int}
($Q\ge4$). A lower contact requires $b<6r/5$ by \eqref{eq:yarea}
since $r\ge A_1>8$.
Consequently a lower contact cannot intervene between two upper
downward crossings.

As $b$ increases, every multiple zero of upper type satisfies
$D_{rr}>0,D_b>0$, so this count can only decrease. The upper
type is separate from the lower type at every zero by
Lemma~\ref{lem:gap}. On compact $b$ intervals the upper contacts
therefore form a compact subset of the zero set, using endpoint
positivity. The local continuation and finiteness argument of
Section~\ref{sec:motion} applies to this subset regardless of changes in
the lower contacts. At each parameter the two directions have equal
total counts, because both endpoint signs are positive. All zeros
are simple or double. Hence the total multiplicity is at most four.
This proves the large-separation assertion of Proposition~\ref{prop:boundary}(2)
and completes the proof of Theorem~\ref{thm:sextic}.

\section{Motion of the axis at a lower contact for widely separated roots}
\label{app:loweraxis}
To complete the classification in Theorem~\ref{thm:phase} we need one
further transversality estimate. With $H\ge48$, $b\ge H/9$ and the
notation of \eqref{eq:wlower}, we prove $D_b<0$ at every multiple
zero of lower type.

Lemma~\ref{lem:endpoints} gives $b<H/2+13/H$.
Sections~\ref{sec:wleft} and~\ref{sec:match} exclude a lower
multiple zero away from the right root. The exponential bound
in Section~\ref{sec:wtransfer} gives $\lambda<\Lambda$ and
Section~\ref{sec:wlow} gives $\lambda>-1$.
We also have $b>H/3$. Indeed, the comparison at $\lambda=-1$ in
Section~\ref{sec:match} holds whenever $b\le H/3$, since then
$H+b\le4H/3$. It gives $D(-1)>0$, which by strict concavity excludes
a later double zero. Here $D(-1)$ means evaluation at $\lambda=-1$
with the same $H,b$. In particular, at the parameters under consideration
\begin{equation}\label{eq:atminusone}
                     R_-(-1)\le M(-1)<.40 .
\end{equation}

\step{Terminal speed}
From the section $w=J$ put $s=w-J$, $d=H+b-J$, and use
\[
 \en=Y/Y_c,\quad h=\en/f^2,\quad K=K_d,\quad
 s_*=5H/4-J,\quad l=d-s_*=b-H/4.
\]
Thus $H\le d\le3H/2$, $s_*\ge11H/12$, $H/12\le l<.26H$.
On the last length $l$ the forcing satisfies
$5H/16\le P\le M_0=.77H$. For any $\lambda\ge-1$ under
consideration,
\[
 f\ge w^2/2-w^3/(3H)-1/2\ge
 \begin{cases}
 w^2/7,&J\le w\le H,\\
 w^2/16,&H\le w\le5H/4 .
 \end{cases}
\]
These bounds use only the integrated forcing on the left of the
right root. On the two intervals $K\le\sqrt{4.5},\sqrt{18}$,
respectively. Since $h'=(2P/f-3/f^2)h$, $s\le w$, $|P|\le w$,
we have $s|h'|\le15h,33h$, respectively. It follows that
\begin{equation}\label{eq:earlyh}
 \int_0^{s_*} h<.011,\qquad
 \int_0^{s_*} K h<.025,\qquad
 \int_0^{s_*} Ks |h'|<.42 .
\end{equation}
For these inequalities use the unweighted upper bounds
$49/(3\cdot12^3)$ and $256/(3\cdot48^3)$ on the two parts.

Let $f_e(\lambda)$ be the terminal lower speed. We claim
$f_e(-1)<4$. Otherwise backward comparison on the last length
gives $f\ge4+.30H(d-s)$, since $P-1/4\ge .30H$. Thus
\[
 \int_{s_*}^d Kh\le\sqrt d\int_0^\infty
 \frac{du}{\sqrt u\,(4+.30Hu)^2}
 =\frac{\pi}{16}\sqrt{\frac d{.30H}}<.45 .
\]
By \eqref{eq:earlyh}, $R_-(-1)>.525$, contrary to
\eqref{eq:atminusone}. At $w=1$ the solution with $\lambda=-1$
starts at zero, whereas the speed for $\lambda>-1$ is at most
$\sqrt{(1+\sqrt2)^2+2}+1/2<3.4$ by the right-root comparison
in Lemma~\ref{lem:endpoints}. The positive speed difference
decreases thereafter. Hence $f_e(\lambda)<7.4$.

At the multiple zero $R_-=M>0$, so
$1-\en(d)=\int_0^d h<.011+\sqrt{l/d}<.55$, by
$K\ge\sqrt{d/l}$ on the last part. If $f_e(\lambda)\le1/4$ then
$f\le1/2$ on the final length $1/(4M_0)$, using $f'\ge-M_0$.
That segment alone contributes at least $.45\cdot4\sqrt{d/M_0}>1$
to $\int_0^d Kh$, a contradiction. We have proved
\[
                        1/4<f_e(\lambda)<7.4 .
\]

\step{The derivative in $b$}
By backward comparison $f\ge1/4$ on the last part. Thus
$Pf\ge15/4$, $h'\ge1.2Ph/f$ and
$f\le7.4+M_0(d-s)$. Consequently
\[
\begin{aligned}
 \int_{s_*}^d Ks h'\dd s
 &\ge \frac{11H}{12}\,1.2\cdot .45\,\frac{5H}{16}
           \sqrt d\int_0^l\frac{du}{\sqrt u\,(7.4+M_0 u)^3}\\
 &\ge \frac{11H}{12}\,1.2\cdot .45\,\frac{5H}{16}
                 \frac{\sqrt{d/M_0}}{7.4^{5/2}}>2.5 .
\end{aligned}
\]
For the second inequality we use $M_0l/7.4>1$ and
$\int_0^1 x^{-1/2}(1+x)^{-3}\dd x=1/2+3\pi/16>1$.
The numerical comparison holds already at $H=48$.

At fixed $H,r$ the density as a function of $s$ is independent of
$b$. Substituting $s=dv$ before differentiation and applying
\eqref{eq:earlyh}, we obtain
\[
 d(R_-)_b=-(1-R_-)-\int_0^d Ks h'\dd s<-2.08.
\]
The weight in $N_0$ is nondecreasing in $d$, so
\[
 d M_b\ge-M-(X_c/Y_c)(R_++d(R_+)_b).
\]
By Section~\ref{sec:wlow}, $N_0>1/2$ on $[-1,4]$ and
$N_0\ge U_1>2$ on $[4,\Lambda]$ in II. Thus $N>1/8$ by
\eqref{eq:werror}, and $M<1$ gives $1/Y_c<16d$. On the upper branch beyond $w=J$
we have $1/a\le8H$, $|P|\le H$. Its density satisfies
$h_+\le64H^2$, $|h_+'|\le208H^2h_+$. Thus
\[
 |R_++d(R_+)_b|\le1+(2+208dH^2)2d\cdot64H^2
                  \le10^6H^6 .
\]
With the corresponding choice of section we have $X_c\le2^{-96}$
for $H\le128$ or $X_c\le H^{-200}$ for $H\ge128$. Hence $dM_b>-1.001$
and $D_b<0$ by \eqref{eq:wlower}. This proves the last direction
needed in Theorem~\ref{thm:phase}.

\section*{Reproducibility}
The source archive \file{lienard-g3-r1.zip} includes
\file{CHECKS.md} with commands for each test and
\file{MANIFEST.sha256} identifying this PDF, the sources and the
subdivision data. From the directory containing the manifest,
\file{bash reproduce.sh full} verifies the files and runs all
certificate checks. The certificates consist of covers and strict
inequalities. A successful replay checks coverage and the inequalities
on every retained closed box. The two replays use different
rounding procedures to cross-check the arithmetic. They share the
same mathematical reductions. The computations have not been
verified by a formal proof assistant.

\newpage
\section*{Declaration of AI use}
OpenAI GPT-6.3 Astra, accessed through Codex, was used to assist in
developing mathematical arguments, checking symbolic calculations,
drafting and revising the manuscript, and reviewing the proofs and
reproducibility materials. The author takes responsibility for the
mathematical conclusions and the final content of the manuscript.

\end{document}